\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=155mm,height=235mm,headsep=6mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs}
\usepackage{microtype,flafter}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{xurl}
\usepackage[pdfencoding=auto,psdextra,bookmarksnumbered,hidelinks]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={The sharp edge ratio for tetrahedral tilings of space},
  pdfauthor={Lan Light},pdfsubject={Discrete geometry},
  pdfkeywords={tetrahedral tiling, edge ratio, body-centred cubic lattice, rigidity}}
\definecolor{axisink}{HTML}{184860}
\definecolor{cueink}{HTML}{A33F1E}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\bookmarksetup{depth=2}
\DisableLigatures{encoding=T1,family=lmtt}
\title[The sharp edge ratio for tetrahedral tilings]{The sharp edge ratio for tetrahedral tilings of space}
\author{Lan Light}
\date{1 January 2027, version 1.0.0}
\subjclass[2020]{Primary 52C22. Secondary 52B10, 65G30}
\keywords{Tetrahedral tiling, edge ratio, body-centred cubic lattice, rigidity}
\pdftrailerid{}
\begin{document}
\begin{abstract}
How nearly regular can all the tetrahedra in a tiling of space be?
Measure each tile by the ratio of its longest to its shortest edge.
We prove that the least possible supremum of these ratios is
\(2/\sqrt3\), confirming Conway and Torquato's proposed optimum,
the body-centred cubic (BCC) tiling. In fact, in every locally finite
tetrahedral tiling of \(\mathbb R^3\) and outside every prescribed
compact set, some tile exceeds this ratio or has the shape of a BCC
Delaunay tetrahedron. No matching condition or uniform size bound
is required.

For face-to-face tilings the optimal bound determines the entire
tiling up to similarity. The BCC combinatorial type persists up to
squared edge ratio \(4/(3-10^{-6})\). In every acute tiling,
infinitely many tiles have squared edge ratio greater than
\(1603/1200\).

We analyze spherical partitions at unmatched contacts and
construct weighted inequalities on vertex stars. A volume estimate
for contracted tiles permits summation across arbitrary scales.
The proof uses interval arithmetic. A Lean formalization reduces
the sharp lower bound to explicit finite tests on six squared
edge lengths.
\end{abstract}
\maketitle
\tableofcontents
\raggedbottom

\section{Introduction}\label{sec:intro}

How close can the tetrahedra in a tiling of space be to regular?
Conway and Torquato \cite[question~(i)]{ConwayTorquato} considered
several measures of regularity. For the ratio of the longest edge to the shortest,
they proposed the \emph{Scottish irregulars}, the Delaunay tetrahedra
of the body-centred cubic lattice. Their six edge lengths, in a
suitable scale, are \(2,2,\sqrt3,\sqrt3,\sqrt3,\sqrt3\), with the two
long edges opposite. We call a tetrahedron of this shape a
\emph{BCC tetrahedron}. The BCC tiling is also the affine Coxeter
triangulation of type \(\widetilde A_3\) \cite[p.~143]{CKW}.
It serves, for example, as a background grid for tetrahedral
mesh generation \cite[Fig.~2]{LabelleShewchuk}.

We consider a locally finite family \(\mathcal T\) of closed,
nondegenerate, straight-edged tetrahedra with pairwise disjoint
interiors and union \(\mathbb R^3\). Local finiteness means that
each compact set meets only finitely many tiles. The tiles may vary
in size, shape and orientation. Write
\[
 r(T)=\frac{\max_{e\subset T}|e|}{\min_{e\subset T}|e|},
 \qquad k(T)=r(T)^2 ,
\]
where both extrema are over the six edges of \(T\).
We take the ratio \emph{within} each tile before taking the
supremum over the tiling. We allow this supremum to be infinite.
Even in a bounded fan, the longest and the shortest edges of
the fan may belong to different tiles.
The tiling is \emph{face-to-face} if the intersection of two distinct
tiles, when nonempty, is a common vertex, a whole common edge or a
whole common triangular face.

\begin{theorem}\label{thm:main}
For every compact set \(K\subset\mathbb R^3\), some tile \(T\) disjoint
from \(K\) satisfies one of the following conditions.
\begin{enumerate}
\item \(r(T)>2/\sqrt3\).
\item \(T\) is a BCC tetrahedron.
\end{enumerate}
The least real number \(R\) for which some tiling satisfies
\(r(T)\le R\) for every tile is \(2/\sqrt3\). Equivalently,
\[
             \min_{\mathcal T}\ \sup_{T\in\mathcal T} r(T)
                    = \frac{2}{\sqrt3}.
\]
If \(r(T)\le2/\sqrt3\) throughout a face-to-face tiling, the tiling is
the BCC Delaunay tiling up to one similarity of \(\mathbb R^3\).
\end{theorem}

Thus one cannot approach the optimum only at infinity while
keeping every single tile strictly below it. Every optimal tiling
contains infinitely many BCC tetrahedra. If its tiles are all
similar to one another, their common shape must therefore be BCC.
The numerical equality \(k(T)=4/3\) alone does not determine a tile.
For example, \((4,3,3,3,3,3)\) is a nondegenerate list of squared
edge lengths by Lemma~\ref{lem:angles}, with only one longest edge.
As for the arrangement, a single plane of unmatched faces already
destroys uniqueness. Section~\ref{sec:model} also gives
examples in which edge lengths have infimum zero and no finite upper
bound, although all tiles have the optimal shape.

A quantitative form of the obstruction separates the sharp ratio
from what can be attained using only acute dihedral angles. All
dihedral angles in this paper are interior angles.

\begin{theorem}\label{thm:gap}
Let \(0\le\eta\le9/1603\). For every tiling and every compact
set \(K\subset\mathbb R^3\) there is a tile \(T\) with
\(T\cap K=\varnothing\) and
\[
       k(T)>\frac{4}{3-\eta}
       \qquad\text{or}\qquad
       \max_{e\subset T}\theta_{T,e}\ge90^\circ ,
\]
where \(\theta_{T,e}\) denotes the dihedral angle at \(e\).
In the second case, if \(k(T)\le4/(3-\eta)\), scale the longest edge
to length \(2\). The squared lengths of the edge at this angle
and of its opposite are at least \(4-4\eta\) and \(4-2\eta\),
respectively. The other four squared lengths lie in
\([3-\eta,3+3\eta]\) and have sum at most
\[
                    12+4(1-\sqrt{1-\eta})^2 .
\]
\end{theorem}

Each coordinate bound and the sum bound can be attained separately
by a tetrahedron with a right dihedral angle at the specified edge. In particular, the possible excess
over \(12\) in the last estimate is only of order \(\eta^2\).

Every tiling by acute tetrahedra contains infinitely
many tiles with squared edge ratio greater than \(1603/1200\).
This is the endpoint \(4/(3-9/1603)=4/3+1/400\). The same
constant enters a local assertion. At a tile vertex, if all incident tiles have \(k(T)\le1603/1200\)
and all dihedral angles along edges containing that point are
acute, the point is a vertex of every incident tile
(Theorem~\ref{thm:auto}).

The rigidity statement has two extensions. First, a finite set of
exceptions affects only a finite part of the tiling. A tile outside
the exceptional set must meet \emph{every} other tile face-to-face,
including any exceptions that it touches. Second, under a global
face-to-face hypothesis, a small increase in the edge ratio preserves
the entire combinatorial structure.

\begin{theorem}\label{thm:finite}
Suppose all but finitely many tiles have \(k(T)\le4/3\) and meet
every other tile face-to-face. Then the symmetric difference of
\(\mathcal T\) and a similar copy of the BCC Delaunay tiling is finite.
\end{theorem}

\begin{samepage}
\begin{theorem}\label{thm:stable}
Let \(0\le\eta\le10^{-6}\). Every face-to-face tiling with
\(k(T)\le4/(3-\eta)\) for every tile is
simplicially isomorphic to the BCC Delaunay tiling. The isomorphism
can be realized by a piecewise affine homeomorphism from the model.
On each tile the ratio of the largest to the smallest singular value
of its linear part is at most
\[
                    \sqrt{\frac{1+60\eta}{1-60\eta}} .
\]
\end{theorem}
\end{samepage}

Compactness suffices to give a positive stability radius.
Appendix~\ref{sec:four-radius} gives the explicit value by tracking
the errors in six local fans. No optimality is claimed for this
radius. Even arbitrarily close to the minimum, the local scales of
the affine maps can be unbounded, or can tend to zero.

\subsection{Counting obstructions}
How frequently does the gap in Theorem~\ref{thm:gap} force a tile
of larger ratio? Fix a centre and let \(N(r)\) count the tiles
meeting the closed ball of radius \(r\). In an acute face-to-face
tiling, let \(D(r)\) count those among them with \(k(T)>1603/1200\).
For every fixed \(\lambda>1\), Section~\ref{sec:density} proves
\[
 \liminf_{r\to\infty}\frac{D(\lambda r)}{N(r)}
          \ge\frac1{710\,197}.
\]
For each \(b>0\) the same bound holds with \(\lambda=1\) along
radii outside a measurable set \(E\subset[1,\infty)\) with
\(\int_E dr/r\le b\). If instead every tile of a face-to-face tiling
satisfies \(k(T)\le1603/1200\), the bound holds with \(D\) counting
tiles having a nonacute angle at a four-valent edge. Counting
distinct four-valent edges \emph{contained in} the larger ball
gives a lower bound of \(\frac{1}{2\,840\,788}\) after division by \(N(r)\)
and passage to the lower limit.

\subsection{Related results}
Liu and Du \cite[Definition~1, Lemma~8 and Theorem~2]{LiuDu}
obtained the same optimal edge ratio for subdivision invariant
tetrahedra. They consider bisection or red refinement into eight
smaller copies of the original shape, allowing reflection. Here we
impose no subdivision rule and allow different shapes in one tiling.
Bongiovanni, Diaz, Kakkar and Sothanaphan \cite[Theorem~1.1]{Bongiovanni}
proved that the BCC shape uniquely minimizes surface area at unit
volume among tetrahedra whose congruent copies tile space face-to-face.
They call this shape Sommerville No.~1, whereas Liu and Du call it
the second Sommerville tetrahedron. This shape also belongs to the
first of Goldberg's three families of space-fillers
\cite{Goldberg,Bongiovanni}.

Kedlaya, Kolpakov, Poonen and Rubinstein \cite[Theorem~1.8]{KKPR}
classify tetrahedra with all dihedral angles rational multiples of
\(\pi\) into two one-parameter families and \(59\) sporadic cases.
Chentouf and Sun \cite{ChentoufSun} study which of these tile space.
Their general obstruction for congruent copies of a single shape
\cite[\S2.3]{ChentoufSun} uses linear programming duality to test
whether the total lengths of edge segments carrying each angular
combination can balance. With variable shapes and no diameter bound,
we instead combine angle and log-length data at vertex stars.

A related minimax problem concerns the closure of five tetrahedra
about one edge. \mbox{Kahramanlar} \cite[Definition~2 and Theorem~5]{Kahramanlar}
obtains the sharp ratio for that configuration, comparing the longest
and shortest edges of the entire fan. The upper bound on a single
dihedral angle in \cite[Lemma~4]{Kahramanlar} also gives the
right-angle threshold and its equality case in
Lemma~\ref{lem:angles} below. Here the two lengths in each ratio
belong to the same tile. The obstruction comes from requiring the
fans to fit together throughout space.

Eppstein, Sullivan and {\"U}ng{\"o}r \cite{ESU} constructed tilings
by acute tetrahedra and asked whether a single acute shape can tile
space by congruent copies. Kiernan, as reported by Edmonds
\cite[p.~288]{Edmonds}, ruled this out for face-to-face tilings by
orientation-preserving copies. Theorem~\ref{thm:gap} excludes the
range \(k\le1603/1200\) even with reflections, changes of shape
and unrestricted contacts. The existence of a congruent
acute tiling at larger ratios is beyond the scope of this result.

Sullivan \cite[\S7, p.~395]{Sullivan} asked what metric conditions
on nearly regular tetrahedra might force the four types of dual cell
seen in tetrahedrally close-packed (TCP) structures. He noted an
obstacle to using edge spread alone. The BCC tiling has \emph{less}
spread than the TCP structure A15. In the combinatorial description
of TCP triangulations \cite[\S5.1]{ESU}, edge valences are five or
six and no triangle has two edges of valence six. We derive these
restrictions from the metric bound in the absence of a four-valent
edge and then exclude the simultaneous occurrence of the required
local inequalities. The
small spherical graphs that arise have fullerene duals. Before the
two metric exclusions, the unrooted counts for $20,22,24,26,28$
triangles are $1,0,1,1,2$, in agreement with the all-fullerene
column of Goedgebeur and McKay \cite[Table~3]{Fullerenes}.
We give a separate proof of the list. Each of the three surviving
links occurs in an isolated star. The obstruction is to assembling
such stars into a tiling.

\subsection{Plan of the proof}
For a face-to-face tiling at the threshold, the possible edge
valences are four, five and six. At a four-valent edge all four
angles are right angles. Section~\ref{four:section} proves that this
forces the neighbouring tetrahedra to propagate a single BCC pattern.
To find such an edge, we consider the alternative of valences five
and six only. Angular estimates in Section~\ref{arc:section} give a
short list of spherical links in Section~\ref{sec:links}. We then
assign real numbers to incidences of tiles with vertices. The sum
on every tile is nonnegative, while the sum at every vertex is
uniformly negative. Each of the three remaining links can be realized by itself
(Appendix~\ref{sec:local-examples}). The key to the contradiction
is the compatibility of adjacent stars. Section~\ref{sec:stars}
explains how this constraint leads to the weights.
To verify the inequalities, we interpolate
between corners of boxes in the logarithms of the squared lengths.
An upper bound for a pure second derivative controls the loss at
each interpolation step. Section~\ref{sec:flow} proves
that such numbers cannot exist, even with finitely many exceptional
vertices and arbitrary changes of scale. Its proof uses a cubed
cutoff. The third power matches the volume of a contracted tile,
so one can control the cost of the cutoff without counting the
tiles near the boundary.

With unrestricted contacts, a sphere about a tile vertex can also
meet tiles in lunes and hemispheres. Section~\ref{sec:seams} excludes
these configurations under an acuteness hypothesis. The proof
must allow two distinct subdivisions of the same great-circle arc.
Section~\ref{sec:exterior} puts the arguments together away from a
compact set and estimates the effect of a small change in edge ratio.
Section~\ref{sec:stability} gives the stability argument.
Section~\ref{sec:density} quantifies the obstruction by counting
exceptional tiles and four-valent edges. Section~\ref{sec:verification}
describes the computations, the scope of the formal proofs and the
accompanying data. Section~\ref{sec:questions} shows that the infimum for acute
tilings is strictly greater than \(1603/1200\) in squared ratio
and poses several questions.

In addition to the local examples, Appendix~\ref{sec:local} bounds
the distance to an obstruction in terms of the diameter of a single
tile and Appendix~\ref{sec:four-radius} proves the explicit stability
estimate. Appendix~\ref{sec:subdivision} gives an independent subdivision
test on the smaller box needed for the sharp ratio. It uses signs
and magnitudes of first derivatives. Appendix~\ref{sec:radial}
reduces each face test to a family of tests on four free
squared lengths. This last argument works for arbitrary real
coefficients satisfying the balance condition.

\section{The model and the role of the contact condition}\label{sec:model}

\begin{proposition}\label{prop:model}
The Delaunay tiling of
\[
  \Lambda=2\mathbb Z^3\ \cup\ \bigl((1,1,1)+2\mathbb Z^3\bigr)
\]
is face-to-face. Its tiles are congruent to the convex hull of
\begin{equation}\label{eq:model}
 A=(0,0,0),\quad B=(2,0,0),\quad C=(1,1,1),\quad D=(1,1,-1).
\end{equation}
\end{proposition}

\begin{proof}
Cut each cube of the grid \(2\mathbb Z^3\) into the six pyramids
joining its centre to its faces. Across each square face there is a
bipyramid with apices the two cube centres \(C,D\). Subdivide it into
four tetrahedra by joining \(CD\) to the four sides of the square
(Figure~\ref{fig:model}). This preserves the triangular faces of the
bipyramid, so all contacts match. Signed coordinate permutations
and translations by \(2\mathbb Z^3\) carry each resulting cell to
\eqref{eq:model}. Its circumcentre \((1,1/2,0)\) has exactly the
four displayed points of \(\Lambda\) at squared distance \(5/4\),
with all others farther away. Indeed, the closest even coordinates
are \(0\) or \(2\), \(0\), \(0\), respectively, and the closest odd
ones are \(1\), \(1\), \(\pm1\). Thus these are Delaunay simplices
and already fill space. Only finitely many grid
cubes meet a compact set, giving local finiteness.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line cap=round,line join=round,font=\small]
\begin{scope}[shift={(0,0)}]
\coordinate (A) at (0,0);
\coordinate (B) at (3.8,.36);
\coordinate (U) at (5.1,1.8);
\coordinate (V) at (1.3,1.44);
\coordinate (C) at (2.55,3.0);
\coordinate (D) at (2.55,-1.2);
\fill[axisink!6] (A)--(B)--(U)--(C)--cycle;
\fill[axisink!12] (A)--(D)--(B)--cycle;
\fill[axisink!15] (A)--(B)--(C)--cycle;
\draw[black!55] (A)--(C)--(U)--(B)--(D)--(U);
\draw[black!42,dashed] (A)--(V)--(U) (D)--(V)--(C);
\draw[axisink,thick] (D)--(A)--(C)--(B)--(D);
\draw[cueink,line width=1.2pt] (A)--(B);
\draw[cueink,densely dashed,line width=1.1pt] (C)--(D);
\foreach \p/\dir in {A/left,B/right,C/above,D/below}
  {\fill[axisink] (\p) circle (1.65pt) node[\dir,black] {$\p$};}
\end{scope}
\begin{scope}[shift={(7.9,-1.02)},x=1.42cm,y=1cm]
\clip (-.57,-.41) rectangle (3.55,4.23);
\begin{scope}
\clip (-.35,0) rectangle (3.25,3.85);
\foreach \y/\col/\typ in {0/axisink/solid,0.333333/cueink/dashed}{
\begin{scope}[yshift=\y cm]
\foreach \i in {0,1,2,3}{
  \draw[\col,\typ,semithick] (\i,-2)--(\i,5);
}
\foreach \z in {-2,0,2,4}{
  \draw[\col,\typ,semithick]
    (-1,\z+1)--(0,\z)--(1,\z+1)--(2,\z)--(3,\z+1)--(4,\z)
    (-1,\z-1)--(0,\z)--(1,\z-1)--(2,\z)--(3,\z-1)--(4,\z);
  \foreach \i in {0,1,2,3}{
    \fill[\col] (\i,{\z+mod(\i,2)}) circle[radius=1.48pt];
  }
}
\end{scope}}
\end{scope}
\filldraw[fill=white,draw=axisink] (2,2) circle[radius=2.15pt];
\filldraw[draw=white,fill=cueink,line width=.5pt] (2,2.333333) circle[radius=3pt];
\draw[black!60,thin] (2.07,2)--(2.42,2) (2.07,2.333333)--(2.42,2.333333);
\draw[black,{Stealth[length=1.2mm]}-{Stealth[length=1.2mm]}] (2.37,2)--(2.37,2.333333);
\node[fill=white,inner sep=1.5pt] at (2.67,2.167) {\normalsize $1/3$};
\end{scope}
\end{tikzpicture}
\caption{On the left, the long edges \(AB,CD\) in one of the four
tetrahedra of a square bipyramid. On the right, the two face nets
on \(x=y\) after translating one half-space by \(1/3\) along
the vertical \(z\)-axis. The marked solid point is the image of
the hollow one.}\label{fig:model}
\end{figure}

Here is a second way to check the construction, used in the formal
proof. Translate by an even lattice vector, then change signs and
permute coordinates to send any point to
\(1\ge x\ge y\ge z\ge0\). It lies in \eqref{eq:model} with
barycentric coordinates
\[
 \tfrac12(2-x-y,\ x-y,\ y+z,\ y-z).
\]
Take the images of the model simplex under lattice isometries.
For any two such images with centres \(u,v\), the affine function
\(|p-v|^2-|p-u|^2\) is nonnegative on all vertices of the first
and nonpositive on all vertices of the second. It vanishes at a
vertex of either precisely when that vertex is common, by the
empty sphere calculation. Thus the two hulls intersect in the
convex hull of their common vertices. This also proves disjointness
of interiors for distinct cells.

To exclude any extra three-dimensional Delaunay cells, argue as follows. Suppose
the convex hull of the sites on an empty sphere with centre \(v\)
and radius \(r\) has interior. It overlaps some model cell with
centre \(u\) in an open set, by local finiteness and coverage.
The affine function
\[
  (|p-v|^2-r^2)-(|p-u|^2-5/4)
\]
is nonnegative on the model cell and nonpositive on the other hull.
It vanishes on their open overlap and hence everywhere. The spheres
therefore coincide, so their sets of sites agree.
\end{proof}

The planes \(x-y=2n\), \(n\in\mathbb Z\), are unions of complete
triangular faces. At each lattice point \(x-y\) is even and its change
along any edge is at most two. No tetrahedron can straddle such a
plane. Away from the locally finite union of edges, every point
of the plane is therefore in the relative interior of a triangular
face in the plane. These closed faces cover the plane by local
finiteness. In the two closed half-spaces cut out by \(x=y\), keep the
tiles on one side and translate those on the other by \((0,0,1/3)\).
The union is still a tiling. It fails to be face-to-face, since the
shifted origin lies strictly inside the unshifted vertical edge of
length two.

For a second example, take the consecutive closed slabs
\(2n\le x-y\le2n+2\) of the model. Choose \(s_n>0\), and choose
\(h_n\) with \(h_0=0\) and \(h_{n+1}-h_n=2s_n\).
Map each slab by a similarity of scale \(s_n\), followed by a
translation so that its new bounding planes have levels
\(h_n,h_{n+1}\) of \(x-y\). If the levels tend to the two respective
infinities, every compact set meets only finitely many slabs. Each
slab is locally finite, so the resulting family is a tiling. Taking
\(s_{2m}=1+|m|\) and \(s_{2m+1}=1/(1+|m|)\) gives both extremes of
scale in a single example. At the interface of slabs \(2m\) and
\(2m+1\), choose a point in the relative interior of a face on each
side, which is possible off the two edge sets. The two incident
tiles have diameters \(2(1+|m|)\) and \(2/(1+|m|)\), so even the
ratio of diameters across a contact is unbounded.

The \emph{valence} of a tile edge is the number of tiles having both
endpoints as vertices. In a general tiling this count alone gives
no angle sum. We speak of a \emph{complete fan} when every tile
meeting the relative interior of the edge has it as a whole edge.

\begin{lemma}\label{lem:fans}
In a face-to-face tiling every face has exactly two incident
tetrahedra. At each edge the incident tiles form a cyclic fan with
dihedral angles summing to \(360^\circ\). At each vertex the link
is a triangulated sphere. Any two tiles can be joined by a finite
sequence of steps across common triangular faces.
\end{lemma}
\begin{proof}
A sufficiently small ball at a point meets only the tiles containing
it, by local finiteness. At an interior point of a triangular face
the two sides must each be filled once. A normal disk at an interior
point of an edge is divided into sectors, whose successive rays
correspond to whole faces containing that edge. A small sphere at
a vertex is tiled by spherical triangles meeting in common sides
or vertices. In each case the face-to-face condition ensures that
every tile encountered contains the indicated face, edge or vertex
as its own. Finally join interior points of the two prescribed
tiles in a ball. Only finitely many tiles meet the ball. Perturbing
the two points inside their tiles, the segment can avoid all edges
and cross all intervening faces transversely. Its successive tiles
give the desired sequence.
\end{proof}

\section{Six squared lengths and their angles}\label{sec:geometry}

Unless indicated otherwise, angles in numerical inequalities are in
degrees, and logarithms are natural. For the dihedral angle on \(AB\)
write
\[
 (a,b,c,p,q,d)=(AB^2,AC^2,BC^2,AD^2,BD^2,CD^2),
\]
using a pair of letters also for the distance between the corresponding
points. The order here puts \(BC^2\) before \(AD^2\) to group
the edges of \(ABC\). Table~\ref{tab:edgeorder} compares it with
the certificate order. Define
\begin{align}
 \mathcal R_a(b,c)&=\frac{b+c}{2}-\frac a4-\frac{(b-c)^2}{4a},
     &R&=\mathcal R_a(b,c),\qquad U=\mathcal R_a(p,q),\notag\\
 G&=\frac{b+c+p+q-a}{2}-d-\frac{(b-c)(p-q)}{2a},
     &C_{AB}&=\frac{G}{2\sqrt{RU}} .\label{geo:parameters}
\end{align}
The projections of \(C,D\) onto the plane normal to \(AB\) through
its midpoint have squared radii \(R,U\) and twice their scalar product
is \(G\). In particular the dihedral angle is
\(\Theta(a,b,c,p,q,d)=\arccos C_{AB}\), and
\begin{equation}\label{geo:gram}
 36\operatorname{vol}(T)^2=a(RU-G^2/4).
\end{equation}
These formulas follow by taking \(AB\) as the first coordinate axis.
The axial coordinates relative to its midpoint are
\((b-c)/(2\sqrt a)\) and \((p-q)/(2\sqrt a)\).
Conversely, \(a,R,U>0\) and \(RU>G^2/4\) suffice to construct the
tetrahedron, by first constructing the two projected vectors.

\begin{lemma}\label{lem:angles}
On the full box \([3,4]^6\) the tetrahedron exists and is nondegenerate.
The angle \(\Theta\) is nondecreasing in \(a,d\) and nonincreasing
in \(b,c,p,q\), separately. For any tile with \(k(T)\le4/3\),
\[
 57.4^\circ<\theta_0:=\arccos(7/13)\le\Theta\le90^\circ,\qquad
 \operatorname{vol}(T)\ge\frac{\operatorname{diam}(T)^3}{20}.
\]
After scaling into this box, the right-angle case is exactly
\(a=d=4,\ b=c=p=q=3\). In that case the dihedral angles at
the short edges are \(60^\circ\).
\end{lemma}

\begin{proof}
For \(x,y\in[3,4]\), the square \((x-y)^2\) is at most each of
\((x-3)+(y-3)\) and \((4-x)+(4-y)\). It follows that
\(2\le R,U\le13/4\). Put \(S=\{b,c,p,q\}\), with repetitions
retained in sums. Bounding twice the absolute product of the two
differences in \(G\) by the sum of their squares gives
\begin{equation}\label{geo:cost}
\begin{aligned}
 G&\ge (4-a)/2+(4-d)+\tfrac5{12}\sum_{x\in S}(x-3),\\
 G&\le 7/2-(a-3)/2-(d-3)-\tfrac5{12}\sum_{x\in S}(4-x).
\end{aligned}
\end{equation}
Thus \(RU-G^2/4\ge4-49/16>0\). The first inequality and direct
substitution settle the right-angle case. Substitution of
\((3,4,3,3,4,3)\) gives the short-edge angle.

For the lateral variable \(b\) one has the identity
\begin{equation}\label{geo:pivot}
       2R\,\partial_bG-G\,\partial_bR=\frac ca\,G_{BC},
\end{equation}
where \(G_{BC}\) is \(G\) evaluated at \((c,a,b,q,d,p)\), the
data for the axis \(BC\). Indeed the two derivatives are
\((a+q-p)/(2a)\) and \((a+c-b)/(2a)\). Thus
\(\partial_b C_{AB}\ge0\) by \eqref{geo:cost} for the other axis.
Symmetry handles \(c,p,q\). Dependence on \(d\) is immediate.
Finally,
\[
  2\sqrt{RU}\,\partial_a C_{AB}
   =\partial_aG-\frac G2
       \left(\frac{\partial_a R}{R}+\frac{\partial_a U}{U}\right)
   \le -\frac49+\frac7{16}<0,
\]
since \(\partial_aG\le-1/2+1/18\) and
\(\partial_a R,\partial_a U\ge-1/4\).
The largest cosine is therefore at \((3,4,4,4,4,3)\), where it is
\(7/13\). By \eqref{geo:gram},
\(36\operatorname{vol}(T)^2\ge12(1-(7/13)^2)=1440/169\).
The diameter in this normalization is at most \(2\), proving the
volume bound.
\end{proof}

We will need an estimate beyond the range of the lateral monotonicity.
The following argument compares two radii and their axial displacements
directly.

\begin{lemma}\label{lem:wide}
Suppose all squared lengths are in \([1,k]\) with \(k\le27/20\).
For every dihedral angle \(\theta\) and every triangular face angle
\(\phi\),
\begin{equation}\label{geo:wide}
   \cos\theta\le\frac{4k-3}{4k-1},
   \qquad 1-\frac k2\le\cos\phi\le1-\frac1{2k}.
\end{equation}
In particular \(k(T)\le1603/1200\) gives
\[
  \theta>57.34^\circ,\qquad
  51.26^\circ<\phi<70.61^\circ,\qquad 0.33<\cos\phi<0.63.
\]
For \(k(T)\le4/3\) one has \(51.30^\circ<\phi<70.54^\circ\).
\end{lemma}

\begin{proof}
Set \(H=k-1/4\), \(X=2H-R-U\), and let
\(L=((b-c)-(p-q))^2/(4a)\) be the square of the axial separation.
Then \(G=R+U-d+L\).
For two numbers in \([1,k]\), their squared difference is bounded
by \(7/20\) times the sum of their distances to either endpoint.
Thus \(33/50\le R,U\le H\le 11/10\) and
\[
 \frac{(b-c)^2}{4a}\le\frac{3}{20}(H-R).
\]
For the last inequality the left side is at most
\((7/80)((k-b)+(k-c))\), while \(H-R\) contains that left side
and at least half the sum of deficits. It follows that
\(L\le3X/10\). Also
\[
 E=(\sqrt R-\sqrt U)^2
   =\frac{(R-U)^2}{(\sqrt R+\sqrt U)^2}
   \le\frac{(11/25)X}{66/25}=\frac X6 .
\]
Using \(2\sqrt{RU}=R+U-E\) we obtain
\begin{align*}
 (4k-3)2\sqrt{RU}-(4k-1)G
  &=(4k-1)(d-1)+2X-(4k-3)E-(4k-1)L\\
  &\ge (4k-1)(d-1)+X/4 .
\end{align*}
This proves the first bound, including a quantitative remainder.

For the other two use
\(\cos\phi=(x+y-z)/(2\sqrt{xy})\), with \(x,y\) the squared
adjacent lengths. The expression is increasing in \(x,y\), since
\(x-y+z\) and \(y-x+z\) are positive, and decreasing in \(z\).
Its two extremal values are the ones stated.

For clarity, all degree comparisons here and in Lemma~\ref{lem:angles}
can be checked with
\(3.141592<\pi<3.141593\). Bound the cosine on the resulting radian
interval by evaluating the alternating cosine series through the
terms of degrees \(10\) and \(12\) at the appropriate endpoints.
The arguments lie in \([0,1.24]\), where the terms decrease in
absolute value. The comparisons are also checked by the procedure
in Section~\ref{arc:section}.
\end{proof}

\begin{lemma}\label{lem:enlarged}
Every point of \([2.99,4.01]^6\) is the squared edge vector of
a nondegenerate tetrahedron. On this box the Gram determinant
\(W=36\operatorname{vol}(T)^2\) exceeds \(12\), and every dihedral
angle is smaller than \(91^\circ\). In particular a tile with
\(k(T)\le1603/1200\) has volume at least
\(\operatorname{diam}(T)^3/20\).
\end{lemma}

\begin{proof}
One has \(R\ge\min(b,c)-a/4>1.98\) since \(|b-c|\le 2a\),
and likewise for \(U\). Each of \(b,c,p,q\) increases \(G\), since
the two differences \(b-c,p-q\) have absolute value less than \(a\).
Thus \(G\ge 2\cdot2.99-3\cdot4.01/2=-.035\).
Consider the determinant as the polynomial obtained from the
three edge vectors at a vertex. Before assuming realizability,
\eqref{geo:gram} gives \(W=a(RU-G^2/4)\) by elimination.
In particular \(\partial_d W=aG/2>-.071\). Relabelling gives
this lower bound for every partial derivative. Starting from the
all-\(2.99\) corner yields
\[
 W\ \ge\ 2.99^3/2-6\cdot1.02\cdot.071>12 .
\]
The first two leading principal minors are \(a\) and \(aR\).
Positive definiteness now gives a tetrahedron. Its dihedral cosines
are at least \(-.035/(2\cdot1.98)>-\sin(1^\circ)\).
For the last assertion scale the shortest edge to \(\sqrt3\).
The largest squared length is at most \(1603/400\), and
\(\sqrt{12}/6>4.01^{3/2}/20\).
\end{proof}

A single fan already distinguishes upper and lower constraints on
the angles. For a dihedral angle of at most \(60^\circ\),
\cite[Lemma~7]{Kahramanlar} gives the necessary condition
\(k(T)\ge(1+\sqrt2)/2\). The remainder in the proof of
Lemma~\ref{lem:wide} gives the exact threshold.

\begin{corollary}\label{cor:six}
For a face-to-face fan of at least six tetrahedra filling a full
turn about a common edge, the minimum of \(\max_T k(T)\) is
\(5/4\). Equality requires exactly six tiles. With the common
edge then scaled to length one, the six remaining vertices
form a regular hexagon of circumradius one in its perpendicular
bisector plane, centred at its midpoint.
\end{corollary}
\begin{proof}
If the maximum is at most \(5/4\), the first bound in
\eqref{geo:wide} gives \(\cos\theta\le1/2\) for every incident
angle, with equality possible only at \(k=5/4\). A full turn
allows exactly six sectors, each of angle \(60^\circ\).
On each tile separately normalize the shortest edge to one.
Equality requires \(d=1\) and \(X=0\) in the proof of
Lemma~\ref{lem:wide}, hence \(a=1\) and \(b=c=p=q=5/4\).
The normalization is therefore common to the six tiles. The
off-axis vertices have height zero relative to the midpoint and
squared radius \(5/4-1/4=1\), as claimed. Conversely the hexagon
with this axis gives six such tiles.
\end{proof}

\section{A four-valent edge determines the tiling}\label{four:section}

\begin{proposition}\label{prop:four}
Suppose that \(\mathcal T\) is face-to-face and \(k(T)\le 4/3\) for every
\(T\in\mathcal T\). If some edge has valence four, then \(\mathcal T\) is
similar to the body-centred cubic tiling of Proposition~\ref{prop:model}.
\end{proposition}

The key question is why the \emph{opposite} edge of such a tile must
also have valence four. It has one right angle, which still leaves
room for four further sectors. To rule out this possibility we first
control the four short edges. Their valences will impose a strict
linear inequality on the squared lengths in the neighbouring tiles.

\subsection{Four elementary comparisons}

We use \(\Theta\) and the monotonicity in Lemma~\ref{lem:angles}.
For compactness, letters in Table~\ref{four:table} denote particular
values of \(\Theta\). All finite decimals here are exact rationals.

\begin{table}[htbp]
\centering
\caption{Angles used to propagate a four-valent edge.
The last two columns give lower endpoints in units of \(10^{-5}\),
each with an error less than one unit.}\label{four:table}
\begin{tabular}{@{}ccrrr@{}}
\toprule
\(\gamma\) & \((a,b,c,p,q,d)\) & \(\cos^2\gamma\) &
\(\lfloor 10^5\cos\gamma\rfloor\) & \(\lfloor 10^5\sin\gamma\rfloor\)\\
\midrule
\(A\)        & \((3,3,4,3,3,4)\)    & \(1/24\)         & 20412 & 97894\\
\(A'\)       & \((3,3,4,3,3,3.98)\) & \(867/20000\)    & 20820 & 97808\\
\(B\)        & \((3,3,3,3,3,4)\)    & \(1/81\)         & 11111 & 99380\\
\(B'\)       & \((3,3.02,3,3,3,4)\) & \(867/67799\)    & 11308 & 99358\\
\(F\)        & \((3,3,4,4,4,3)\)    & \(27/104\)       & 50952 & 86045\\
\(\theta_0\) & \((3,4,4,4,4,3)\)    & \(49/169\)       & 53846 & 84265\\
\(J\)        & \((3,3,4,3.02,4,3)\) & \(1408/7309\)    & 43890 & 89853\\
\(K\)        & \((3,3.04,4,4,4,3)\) & \(22801/87529\)  & 51038 & 85994\\
\(E\)        & \((3,3,4,3,3,3)\)    & \(1/6\)          & 40824 & 91287\\
\bottomrule
\end{tabular}
\end{table}

We need
\begin{equation}\label{four:tests}
\begin{aligned}
 2A+B'&<240^\circ, & A+A'+B&<240^\circ,\\
 J+K+F+\theta_0&>240^\circ, & E+F+2\theta_0&>240^\circ .
\end{aligned}
\end{equation}
Here is an arithmetic check. The third column follows by substitution,
and squaring verifies the last two. For \(x,y,z\) put
\[
 H(x,y,z)=\cos x\cos y-\sin x\sin y+
                 \tfrac12(\cos z+\sqrt3\sin z).
\]
This is \(\cos(x+y)-\cos(240^\circ-z)\). For the following four triples
the angles compared belong to \([0,180^\circ]\), as seen from the table.
Using \(1.73205<\sqrt3<1.73206\) and the addition formulas for the last
argument gives
\[
\begin{aligned}
 H(A,A,B')&>0.00032, & H(A,A',B)&>0.0012,\\
 H(J,K,F+\theta_0)&<-0.00091, & H(E,\theta_0,F+\theta_0)&<-0.00164.
\end{aligned}
\]
For example, a lower bound in the first case is
\[
 (.20412)^2-(.97895)^2+
             \tfrac12(.11308+1.73205\cdot .99358)=.0003269914.
\]
Thus \eqref{four:tests} follows by the strict decrease of the cosine.
In fact each angular margin exceeds \(.0008\) radians. For the
last three comparisons use that cosine is \(1\)-Lipschitz in radians.
For the first, both angles lie between \(\pi/2\) and \(\pi\),
and on the interval from \(2A\) to \(240^\circ-B'\) the sine is
at most \(\sin(2A)=\sqrt{23}/12<.4\). Thus the angular margin is
greater than \(.00032/.4\).

\subsection{The short edges}

Let \(PQ\) have valence four and normalize \(PQ^2=4\). Number the
vertices around \(PQ\) in cyclic order \(W,T,V,S\). The four angles
at \(PQ\) must all be right, by Lemmas~\ref{lem:angles}
and~\ref{lem:fans}. Thus the consecutive pairs in the cyclic list
have squared distance \(4\), and the edges joining its vertices to
\(P\) or \(Q\) have squared length \(3\). We call these last edges spokes.
Consider the four spokes of \(PQWT\). Each already receives two angles
of \(60^\circ\) from the fan at \(PQ\), so its valence is five or six.

Write \(Z\) for the fourth vertex across \(PWT\) from \(Q\), and set
\[
              p=PZ^2,\qquad q=WZ^2,\qquad r=TZ^2 .
\]
All three numbers lie in \([3,4]\) since \(PWTZ\) contains squared
lengths \(3\) and \(4\). Figure~\ref{four:cycles} records the cyclic
orders used below. In particular the two spoke fans share the same
vertex \(Z\), by uniqueness of the neighbour across \(PWT\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line join=round]
\begin{scope}
  \fill[axisink!13] (0,0)--(30:1.5) arc (30:150:1.5)--cycle;
  \fill[cueink!17] (0,0)--(-50:1.5) arc (-50:30:1.5)--cycle;
  \draw[axisink] (0,0) circle (1.5);
  \foreach \a/\v in {90/Q,30/T,-50/Z,-130/X,150/S}{
    \draw[axisink] (0,0)--(\a:1.5);
    \fill[axisink] (\a:1.5) circle (1.4pt);
    \node at (\a:1.81) {\(\v\)};
  }
  \foreach \a/\v in {60/60^\circ,-10/{\le A},-90/{\le B},-170/{\le A},120/60^\circ}
    \node[font=\footnotesize] at (\a:1.02) {\(\v\)};
  \filldraw[fill=white,draw=axisink] (0,0) circle (.44);
  \node at (0,0) {\(PW\)};
\end{scope}
\begin{scope}[xshift=4.75cm]
  \fill[axisink!13] (0,0)--(30:1.5) arc (30:150:1.5)--cycle;
  \fill[cueink!17] (0,0)--(-30:1.5) arc (-30:30:1.5)--cycle;
  \draw[axisink] (0,0) circle (1.5);
  \foreach \a/\v in {90/Q,30/W,-30/Z,-90/X_1,-150/X_2,150/V}{
    \draw[axisink] (0,0)--(\a:1.5);
    \fill[axisink] (\a:1.5) circle (1.4pt);
    \node at (\a:1.81) {\(\v\)};
  }
  \foreach \a/\v in {60/60^\circ,0/{\ge J},-60/{\ge K},-120/{\ge\theta_0},
                     180/{\ge F},120/60^\circ}
    \node[font=\footnotesize] at (\a:1.02) {\(\v\)};
  \filldraw[fill=white,draw=axisink] (0,0) circle (.44);
  \node at (0,0) {\(PT\)};
\end{scope}
\begin{scope}[xshift=9.5cm]
  \fill[axisink!13] (0,0)--(45:1.5) arc (45:135:1.5)--cycle;
  \fill[cueink!17] (0,0)--(-22.5:1.5) arc (-22.5:45:1.5)--cycle;
  \draw[axisink] (0,0) circle (1.5);
  \foreach \a/\v in {45/P,135/Q,202.5/Z',270/Y,-22.5/Z}{
    \draw[axisink] (0,0)--(\a:1.5);
    \fill[axisink] (\a:1.5) circle (1.4pt);
    \node at (\a:1.81) {\(\v\)};
  }
  \foreach \a/\v in {90/90^\circ,11.25/\alpha,-56.25/\beta,-123.75/\beta',168.75/\alpha'}
    \node at (\a:1.02) {\(\v\)};
  \filldraw[fill=white,draw=axisink] (0,0) circle (.44);
  \node at (0,0) {\(WT\)};
\end{scope}
\end{tikzpicture}
\caption{Cyclic orders, with \(PWTZ\) shaded in orange in each fan.
Left and centre, bounds under the assumption that \(PW\) has valence
five and \(PT\) has valence six. Right, the separate case of a
five-valent \(WT\). Sector widths are schematic.}\label{four:cycles}
\end{figure}

Suppose \(PW\) has valence five. The vertices around \(PW\) occur in the
order \(Q,T,Z,X,S\), since \(PWQS\) is the other tile at \(PWQ\).
Define \((p',q',r')\) as above with \((X,S)\) in place
of \((Z,T)\). Again the triple lies in \([3,4]^3\). The length opposite
\(PW\) in \(PWZX\) satisfies \(ZX^2\le4\) because \(PW^2=3\). Increasing that square to \(4\)
can only increase the angle, directly by the formula for \(\Theta\),
even if the original square was below \(3\). Thus
\begin{equation}\label{four:three}
 240^\circ\le \Theta(3,3,4,p,q,r)+\Theta(3,3,4,p',q',r')
                   +\Theta(3,p,q,p',q',4).
\end{equation}
The first two terms are at most \(A\) and the third at most \(B\).
If \(p\) or \(q\) were at least \(3.02\), the third term would be at most
\(B'\) by monotonicity and symmetry of the two ends of the axis. If
\(r\le3.98\), the first term would be at most \(A'\). Both alternatives
violate \eqref{four:tests}. Hence
\begin{equation}\label{four:pin}
 p,q<3.02,\qquad r>3.98 .
\end{equation}

If \(PT\) also had valence five, the same argument, with \(W\) and \(T\)
exchanged, would give \(r<3.02\). Thus \(PT\) has valence six. Outside the original four tetrahedra, the four angles at \(PT\)
sum to \(240^\circ\). The contribution of \(PWTZ\) is at least \(J\)
by \eqref{four:pin}. In the next tetrahedron across \(PTZ\), the
smallest squared length \(m\) satisfies \(m\ge 3r/4\). Rescale its squares
by \(3/m\) to put them in \([3,4]\). The rescaled square corresponding to
\(PZ\) satisfies
\[
 3p/m\le 4p/r < 4(3.02)/3.98 < 3.04.
\]
So this next angle is at least \(K\). At the far end of the four
sectors, the face \(PTV\) has squared lengths \(3,3,4\).
The exterior cell there contributes at least \(F\). The remaining
angle is at least \(\theta_0\). The third comparison in \eqref{four:tests}
is a contradiction. Thus \(PW\) has valence six. Interchanging \(W,T\)
and \(P,Q\) gives the result for the other three spokes of \(PQWT\).

\subsection{The opposite edge}

Write \(p=3+u\), \(q=3+v\), \(r=3+w\), so \(u,v,w\in[0,1]\). In the fan
at \(PW\) the three exterior angles other than that of \(PWTZ\) contribute
at least \(F+2\theta_0\), by the same shared-face argument. The last
comparison in \eqref{four:tests} gives
\[
 \Theta(3,3,4,p,q,r)<E=\arccos(1/\sqrt6).
\]
For this angle the first squared distance to the axis is \(8/3\) and the
second is
\[
 U=\frac94+\frac{u+v}2-\frac{(u-v)^2}{12}
        \ \ge\ \left(\frac32+\frac{u+v}{8}\right)^2 .
\]
Indeed \((u-v)^2\le u+v\) and \((u+v)^2\le2(u+v)\). Comparing cosines gives
\[
 2+\tfrac23 u+\tfrac13 v-w
    >\tfrac43\sqrt U\ge 2+\tfrac16(u+v).
\]
Thus \(6w<3u+v\). Applying the result at \(PT\) gives \(6v<3u+w\), whence
\begin{equation}\label{four:linear}
              \max(v,w)<3u/5 .
\end{equation}

The edge \(WT\) receives a right angle from \(PQWT\). Since
\(90^\circ+5\theta_0>360^\circ\), its only possible valences are four
and five. Suppose its cyclic list were \(P,Q,Z',Y,Z\). Write
\(\alpha,\beta\) for the angles at \(WT\) in \(WTPZ\) and \(WTZY\),
respectively. Both squared distances to this axis in \(WTPZ\) are at
least \(2\). Consequently
\[
  \cos\alpha\le\frac{1+(v+w)/2-u}{4}
                   \le\frac{1-2u/5}{4}.
\]
If \(u\le1/2\), then \(q,r\le3.3\). All squared lengths of \(WTZY\)
are at least \(3\) since it contains the square \(4\). Upon scaling the
smallest to \(3\), both \(q\) and \(r\) are still at most \(3.3\). Thus
\(\beta\ge\Theta(3,3.3,3.3,4,4,3)\), whose squared cosine is
\(784/3315<1/4\). If \(u\ge1/2\), use just \(\beta\ge\theta_0\). In summary,
\[
 (\cos\alpha,\cos\beta)\le
 \begin{cases}
 (1/4,1/2),&u\le 1/2,\\
 (1/5,7/13),&u\ge 1/2
 \end{cases}
 \qquad\text{coordinatewise}.
\]
For either pair \((x,y)\) on the right,
\(x^2+y^2+\sqrt2\,xy<1/2\), as follows already from \(\sqrt2<1.42\).
Equivalently \(\sqrt{(1-x^2)(1-y^2)}>xy+1/\sqrt2\).
Hence \(\alpha+\beta>135^\circ\). The angles \(\alpha',\beta'\) on the side of \(Q\)
satisfy the same bound. Together with the right angle they exceed a
full turn, proving that \(WT\) is four-valent.

\subsection{Propagation}

Every face of a tetrahedron incident to a four-valent edge now contains
a four-valent edge, one of its two opposite long edges. Crossing the
face gives another tetrahedron of the same shape and scale. By
Lemma~\ref{lem:fans}, all tetrahedra of \(\mathcal T\) have this shape
and scale.

Let a model cell and an actual cell coincide after a similarity.
For a face \(XYZ\) with long edge \(XY\), put \(M=(X+Y)/2\).
If \(D\) is the fourth vertex, then \(Z-M\) and \(D-M\) are perpendicular
to \(Y-X\), have equal length \(|XY|/\sqrt2\) and are perpendicular to
one another, since \(|ZD|=|XY|\). The only other possible fourth
vertex is therefore
\begin{equation}\label{four:move}
                       D'=X+Y-D .
\end{equation}
Thus the sets of ordered cells in both tilings are generated from
the common cell by relabelling vertices and by the same move
\eqref{four:move}. This proves Proposition~\ref{prop:four}.\qed

\begin{remark}\label{four:local}
To determine the six valences in \(PQWT\), it suffices to know
the fans at its six edges. We require that they be complete, that
consecutive sectors meet in whole triangular faces and that all
their cells satisfy the ratio bound. The local argument through the
determination of the valence of \(WT\) depends only on the cyclic
incidences, the uniqueness of each neighbour across a face, the
squared lengths and the six angle sums. It therefore works also for
abstract fans with consistent lengths on identified edges, without
a simultaneous embedding in space. We use precisely this local
form in the compactness argument of Section~\ref{sec:stability}.
\end{remark}

\section{Angular inequalities from a three-coordinate reduction}
\label{arc:section}

The estimates in this section concern a single tetrahedron.  They will
serve both for complete vertex links and for links with an interface.
We prove them on the slightly larger range
\[
             k(T)\leq \frac{1603}{1200}=\frac43+\frac1{400}.
\]
At a vertex \(O\), number the remaining vertices \(A_1,A_2,A_3\) in any
order.  Write \(\theta_i\) for the dihedral angle along \(OA_i\) and
\(\phi_i\) for the angle \(A_jOA_k\), where \(\{i,j,k\}=\{1,2,3\}\).
Thus \(\phi_i\) is the side opposite \(\theta_i\) in the spherical link
triangle.  In the statements and Table~\ref{arc:table} these quantities
are in degrees.

\begin{lemma}\label{lem:arcs}
For every row of Table~\ref{arc:table} one has
\[
                     u\cdot\theta+w\cdot\phi>h .
\]
\end{lemma}

\begin{table}[htbp]
\centering
\caption{Local angular inequalities. Rows \(1\)--\(11\) apply to the ordered
triangles of \eqref{seam:application}. Rows \(12\)--\(15\) give
Lemma~\ref{lem:weights}. The last two columns give the
number of boxes tested and the maximum number of bisections along a
branch.  Row \(13\) uses three initial boxes.}
\label{arc:table}
\begin{tabular}{r@{\qquad}rrr@{\qquad}rrr@{\qquad}rrr}
\toprule
Row & \(u_1\)&\(u_2\)&\(u_3\)&\(w_1\)&\(w_2\)&\(w_3\)&\(h\)& Boxes & Depth\\
\midrule
 1 &0&2&1& 1& 0&-1& 190&101&8\\
 2 &0&1&1& 1& 0& 0& 183&33&7\\
 3 &1&2&2& 1&-1&-1& 284&193&10\\
 4 &2&2&2&-1&-1&-1& 238&607&10\\
 5 &1&2&2& 0& 0& 1& 379&67&9\\
 6 &1&1&2& 0& 0&-1& 214&229&10\\
 7 &0&6&2& 3& 0&-1& 616&67&7\\
 8 &2&6&5& 3&-3&-3& 711&167&9\\
 9 &5&6&6&-1&-3&-3& 762&271&9\\
10 &5&2&5& 3&-1& 3&1025&65&9\\
11 &5&2&5& 3& 1& 3&1145&45&9\\
\midrule
12 &1&1&1& 0& 0& 0& 202&97&15\\
13 &5&5&9& 0& 0& 0&1272&2211&24\\
14 &5&9&9& 0& 0& 0&1520&189&13\\
15 &9&9&9& 0& 0& 0&1818&97&15\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{lem:weights}
Mark any \(s\) corners of the link triangle.  Write \(I\) for their index
set.  Then
\[
 Z=\sum_{i\notin I}(\theta_i-72)
       +\frac95\sum_{i\in I}(\theta_i-60)
      \ \geq\ z_s\ \geq\ -14+15s,
 \qquad (z_0,z_1,z_2,z_3)=(-14,2.4,16,39.6).
\]
\end{lemma}
\begin{proof}
Put the marked indices last.  Apply rows \(12\)--\(15\), respectively,
dividing the last three inequalities by five and subtracting the
corresponding constants.
\end{proof}

\subsection{Support in cosine coordinates}
\label{arc:support}
Scale the squared edge lengths into \([a,b]=[1200,1603]\).
Let \(x_i=|OA_i|^2,\ y_i=|A_jA_k|^2\), and let \(c_i\) be the cosine of
\(\phi_i\).  In particular,
\[
                c_i=\frac{x_j+x_k-y_i}{2\sqrt{x_jx_k}}.
\]
Fix closed subintervals \(X_i\subseteq[a,b]\) for the \(x_i\), keeping
the full range \([a,b]\) for each \(y_i\).  For \(z\in\mathbb R^3\)
let \(H(z)\) denote the minimum of \(z\cdot c\) at the corners of this
six-dimensional box.

\begin{lemma}\label{arc:corner}
Every admissible triple \(c\) satisfies \(z\cdot c\ge H(z)\) for all \(z\).
\end{lemma}
\begin{proof}
To minimize \(z\cdot c\), take \(y_i=b\) when \(z_i\ge0\) and \(y_i=a\)
otherwise.  Put \(r_i=\sqrt{x_i}\).  Holding \(r_k\) fixed, the term
involving \(z_i\) is
\[
       \frac{z_i}{2r_k}\left(r_j+\frac{r_k^2-y_i}{r_j}\right).
\]
The coefficient of \(1/r_j\) is nonpositive.  This term is concave in
\(r_j\), and by symmetry also in \(r_k\).  The sum is therefore separately
concave in the three radii.  Moving each in turn to one of its endpoints
can only decrease the sum if the better endpoint is chosen.
\end{proof}

In particular, only eight choices of radial endpoints are needed to
evaluate \(H(z)\).  Taking \(z\) to be a signed coordinate vector bounds
each \(c_i\), giving a rectangular box for \(c\).  The other directions
will retain information about the common radii when we estimate a
weighted sum of angles.

\subsection{A lower bound on a box}
In this proof of Lemma~\ref{lem:arcs} we use radians for differentiation.
Put
\[
 U_i=1-c_i^2,\qquad d_i=c_i-c_jc_k,\qquad
 D=1+2c_1c_2c_3-\sum_i c_i^2=U_jU_k-d_i^2 .
\]
Here \(D\) is the Gram determinant of the three unit rays at \(O\).
On a box \(B\subset(0,1)^3\) with \(D>0\), define
\[
 \begin{aligned}
 T_i(c)&=\frac\pi2-\arctan\frac{d_i}{\sqrt D},&
 P_i(c)&=\frac\pi2-\arctan\frac{c_i}{\sqrt{U_i}},\\
 f(c)&=u\cdot T(c)+w\cdot P(c)-\frac{\pi h}{180}.
 \end{aligned}
\]
Projecting the other two rays orthogonally to the \(i\)-th ray gives
\(\cos T_i=d_i/\sqrt{U_jU_k}\), so these functions agree with the
dihedral and face angles at feasible points.  The formulas also define
them throughout \(B\).  Differentiation using
\(\partial_iD=-2d_i\) gives
\begin{equation}\label{arc:grad}
 g_i(c):=\sqrt D\,\partial_i f
       =-u_i+\frac{u_jd_k+u_kd_j}{U_i}-w_i\sqrt{\frac{D}{U_i}} .
\end{equation}
For example, \(\sqrt D\,\partial_i T_j=(c_kD-d_id_j)/(D+d_j^2)
=d_k/U_i\).

Let \(m\) be a point of \(B\), with \(|c_i-m_i|\le\rho_i\) on \(B\).
Take enclosures \([\alpha,\beta]\) for \(\sqrt D\),
\([p_i,q_i]\) for \(g_i\) on \(B\), and a lower bound \(F\) for \(f(m)\).
For any vector \(z\), every feasible point of \(B\) satisfies \(f>0\)
provided that
\begin{equation}\label{arc:test}
 \min(\alpha F,\beta F)+H(z)-z\cdot m
       >\sum_i\rho_i\max\{z_i-p_i,q_i-z_i\}.
\end{equation}
Indeed, the mean value theorem on the segment from \(m\) to \(c\) gives
an intermediate point \(\xi\) with
\[
 \sqrt{D(\xi)}\,f(c)
   =\sqrt{D(\xi)}\,f(m)+z\cdot(c-m)+(g(\xi)-z)\cdot(c-m).
\]
The support estimate of Lemma~\ref{arc:corner} applies to \(c\).
For the last term use
\(\lvert g_i(\xi)-z_i\rvert\le\max\{z_i-p_i,q_i-z_i\}\).
The point \(m\) and the segment need only belong to \(B\).

\subsection{Integer verification}
\label{arc:check}
\begin{proof}[Completion of the proof of Lemma~\ref{lem:arcs}]
The verifier reads the six weights and the target in each row
of Table~\ref{arc:table} from \texttt{rows.json}.

Use the full interval for all \(X_i\), except that for row \(13\) we
divide \(X_3\) into three equal parts and check each separately.  At the
eight radial corners we bound the three cosine intervals by using both
endpoints of \(y_i\).  The coordinate hull of these intervals is the
initial box, and the minimum of \(z\cdot c\) over their union is a lower
bound for \(H(z)\).  On any box use the minimum of \(D\) at its eight
corners as a lower bound, by separate concavity.  Check that it is
positive.  An upper bound is the least of the three upper bounds on
\(U_jU_k\).  Ordinary interval operations in~\eqref{arc:grad} now give
the gradient bounds, since \(u_i\ge0\) and \(U_i>0\).

Take \(m\) at the midpoint rounded down in each coordinate and use
the distances to the upper endpoints as \(\rho_i\).
Try \(z=0\), the vector \((X,Y,W)\) of rounded midpoints of the three
gradient intervals, and rounded approximations to
\[
          (-tY,Y,W),\qquad (X,-tX,W),\qquad
          t=1-\frac{b-a}{\sqrt{\inf X_3\,\sup X_3}} .
\]
These two vectors are normal to chords of the corner set.
For example, fix \(x_1=x_2=b,\ y_1=b,\ y_2=a\) and \(y_3\).
Varying \(x_3\) between its endpoints changes \(c\) by a multiple
of \((1,t,0)\).  Interchanging \(y_1,y_2\) gives
\((t,1,0)\).  The test is valid for every \(z\), regardless of the
accuracy of this choice.  If none passes~\eqref{arc:test},
bisect a longest coordinate at its rounded midpoint, taking the first
in case of ties.  The two closed children cover the parent.

All computations use integers of arbitrary size.  Coordinates and
gradient bounds are stored in units of \(1/Q\), \(Q=10^{10}\), with
lower bounds rounded down and upper bounds rounded up.  Square roots
of positive rational numbers are rounded down by the integer square
root of the floor.  To enclose \(Q\arctan s\) for \(0\le s\le1/2\),
sum the first sixteen signed terms of its series after rounding each
down.  This is a lower bound.  Adding \(17\) gives an upper bound,
since the next term is at most \(Q/(33\cdot2^{33})<1\).
Use \(\pi=16\arctan(1/5)-4\arctan(1/239)\).
For an argument of either sign, first take the absolute value and
round it down to \(v/Q\), allowing an extra unit in the upper bound
by the Lipschitz constant of arctangent.  If \(v>Q/2\), use
\(\pi/4-\arctan((Q-v)/(Q+v))\).  The checker requires \(v<Q\)
and restores the sign after enclosure.  The same routine verifies the
decimal angle comparisons of Lemma~\ref{lem:wide}.

The \(17\) initial boxes give \(4\,439\) boxes in total.  Every one of the
\(2\,228\) terminal boxes passes~\eqref{arc:test}.  The counts are
reported by row in Table~\ref{arc:table}.  This proves the stated
inequalities on the whole squared-length box.
\end{proof}

\section{The possible vertex links}\label{sec:links}

Throughout this section the tiling is face-to-face, every tile satisfies
$k(T)\le 1603/1200$, and no edge has valence four.  The link of a vertex $v$ is
the triangulation cut out on a sufficiently small sphere about $v$.
Its vertices correspond to the edges issuing from $v$, and their degrees
are the valences of those edges.  By Lemmas~\ref{lem:wide}
and~\ref{lem:enlarged}, each dihedral angle is between $57.34$ and
$91$ degrees. A full turn therefore uses five or six angles once
valence four has been excluded.

\begin{proposition}\label{prop:links}
Each vertex $v$ is incident with twelve edges of valence five and
$j_v\in\{0,2,3\}$ edges of valence six.  For each such $j_v$ there is a
single possible combinatorial link up to isomorphism.  No two of its
degree-six vertices are adjacent.  When $j_v>0$, each degree-five
vertex of the link has a degree-six neighbour.
The same conclusions hold at a single vertex whose incident tiles
form a face-to-face star covering a neighbourhood of the vertex,
satisfy the ratio bound and have five or six sectors at each spoke.
\end{proposition}

Write $j=j_v$.  Euler's formula gives twelve vertices of degree five
and $20+2j$ faces in the link.  Mark its degree-six vertices.  In a
triangle with $s$ marked corners put
\[
 Z=\sum_{\mathrm{unmarked}}(\theta-72)
       +\tfrac95\sum_{\mathrm{marked}}(\theta-60),
\]
where $\theta$ denotes a corner angle, equivalently the dihedral angle
at the corresponding edge issuing from $v$.  We have $\sum Z=0$ by
summing around each link vertex, and $\sum s=6j$.  Lemma~\ref{lem:weights}
therefore gives
\begin{equation}\label{link:curvature}
  0\ge -14(20+2j)+15\cdot 6j=-280+62j,
\end{equation}
so $j\le4$.  We give a short counting certificate for all the links
allowed by this estimate.  The same count will be useful for disks cut
out of more general spherical partitions.

\subsection{A count with a prescribed boundary}

\begin{lemma}\label{lem:disk-count}
Consider a finite decomposition of a closed disk into embedded
triangles, with $n\ge2$ named boundary vertices in cyclic order.
Each triangle has three distinct vertices. Two triangles intersect
in a union of whole sides and vertices, possibly empty. Parallel
edges are allowed. The interior vertices
have degree five or six, exactly $q$ of them of degree six.
Write $r_i$ for the number of triangles at boundary vertex $i$.
Then the number of isomorphism classes fixing the named boundary is
at most the integer $D(r;q)$ given below.  For a digon the two
boundary sides are distinguished as well.
\end{lemma}

\begin{proof}
If $p$ counts the interior vertices of degree five and $f$ counts the
triangles, Euler's formula and corner counting give
\[
 f=n-2+2(p+q),\qquad p=\sum_{i=0}^{n-1}r_i+6-3n .
\]
Allow one additional empty object of boundary length two for a side
identified with itself.  Set $D((0,0);0)=1$.  All other inputs with a
zero boundary demand, or with $p<0$ or $q<0$, give zero.  A nonempty
digon is treated by the recursion.

Choose a directed boundary side by a fixed rule, indexing it from $0$
to $1$.  Each subinterval can be read in either fixed direction,
carrying its named vertices along.  The Lean evaluations start at the
first minimum demand, take the next side, and reverse the first
subinterval in a split.  Put $a=r_0-1$ and $b=r_1-1$.
Remove the triangle incident to that edge.  If its third vertex is
interior, the remaining disk has a new boundary vertex at that
position.  This contributes
\[
 \mathbf1_{p>0}\,D((a,4,b,r_2,\ldots,r_{n-1});q)
 +\mathbf1_{q>0}\,D((a,5,b,r_2,\ldots,r_{n-1});q-1).
\]
If the third vertex is boundary vertex $t$, the remaining pieces are
the two disks on the two boundary intervals.  The new side at either
interval may coincide with an old side, giving the empty object above.
Add the terms
\begin{equation}\label{link:split}
 \sum_{t=2}^{n-1}\sum_{u=0}^{r_t-1}\sum_{h=0}^q
 D((b,r_2,\ldots,r_{t-1},u);h)\,
 D((r_t-1-u,r_{t+1},\ldots,r_{n-1},a);q-h).
\end{equation}
Here $u$ is the part of the remaining demand at $t$ on the first disk.
The sides of the removed triangle and the two boundary intervals
determine the gluing, including the order at $t$.  Thus two fillings
with identical choices and identical named subdisks are isomorphic
relative to their boundary.  This proves the upper bound by induction,
since each nonempty subdisk has fewer triangles.  When a boundary
vertex has demand one, its only triangle uses both incident boundary
edges.  One may peel this triangle directly.
\end{proof}

\subsection{Saturating the count}

Root a sphere at a vertex of maximum degree and order its neighbours
cyclically, choosing the first neighbour and a direction.  Deleting
the open star of the root leaves a disk with this named boundary.
If $j=0$ the boundary demands are five threes, with $q=0$.  Otherwise
the boundary word has length six with entries $3$ and $4$, and
$q=j-1-\#\{i:r_i=4\}$.  The root fan can be reattached uniquely.
The recursion gives the upper bounds in Table~\ref{tab:rootcount}.
\begin{table}[htbp]
\caption{Upper bounds for the rooted links. Distinct choices of
the first neighbour and direction are retained.}\label{tab:rootcount}
\centering
\begin{tabular}{@{}crrr@{}}
\toprule
$j$ & all threes & one four, all positions & total \\
\midrule
0 & 1 & 0 & 1 \\
1 & 0 & 0 & 0 \\
2 & 1 & 0 & 1 \\
3 & 3 & 0 & 3 \\
4 & 2 & $6\cdot2$ & 14 \\
\bottomrule
\end{tabular}
\end{table}
All words with at least two fours give zero.  The recursion is small
enough for direct evaluation in the Lean kernel.

We exhibit enough distinct rooted examples to attain every upper
bound.  For $j=0$ take the icosahedron, with poles $10,11$ and two
pentagons $x_i=i$, $y_i=5+i$ for $i$ modulo five.  Its faces are
\[
 (10,x_i,x_{i+1}),\quad(11,y_i,y_{i+1}),\quad
 (x_i,x_{i+1},y_i),\quad(x_{i+1},y_i,y_{i+1}).
\]
For the other examples use capital letters starting at $\mathrm A$
for the vertex numbers starting at $0$.  Begin with the cone from
$\mathrm A$ over the hexagon $\mathrm{BCDEFG}$.  Attach the faces
\[
 \mathrm{BCI,\ BHI,\ BGH,\ CDJ,\ CIJ,\ DEK,\ DJK,\ EFL,\ EKL,\ FGM,\ FLM}
\]
in that order, obtaining a disk with boundary $\mathrm{GHIJKLM}$.
The rows of Table~\ref{tab:links} close the disk. Each row lists the remaining
triangles, with one letter for each vertex.  In the indicated order,
each attachment uses either one boundary edge and a new vertex, or
two consecutive boundary edges, until the final triangle caps the disk.
\begin{table}[htbp]
\caption{Triangles completing the common disk. The four rows give
$1,3,2,12$ distinct root words, respectively.}\label{tab:links}
\centering
\small
\begin{tabular}{@{}cl@{}}
\toprule
Link & Completing triangles \\
\midrule
$L_2$ & $\mathrm{GHM,\ HIN,\ HMN,\ IJN,\ JKN,\ KLN,\ LMN}$ \\
$L_3$ & $\mathrm{GHM,\ HIN,\ HMN,\ IJN,\ JKO,\ KLO,\ LMO,\ MNO,\ JNO}$ \\
$L_4$ & $\mathrm{GHM,\ HIN,\ HMN,\ IJO,\ INO,\ JKO,\ KLP,\ LMP,\ MNP,\ NOP,\ KOP}$ \\
$L'_4$ & $\mathrm{GHN,\ GMN,\ HIO,\ HNO,\ IJO,\ JKO,\ KLP,\ LMP,\ MNP,\ NOP,\ KOP}$ \\
\bottomrule
\end{tabular}
\end{table}

To distinguish the rootings, let $u_i$ be the successive neighbours of
$\mathrm A$, and let $w_i$ be the vertex opposite $\mathrm A$ across
$u_i u_{i+1}$.  Record a digit
\[
 d_i=\mathbf1_{\deg u_i=6}+2\mathbf1_{\deg w_i=6}.
\]
In the displayed hexagon order the words for the four rows are,
respectively, $000000$, $020020$, $202020$ and $002001$.
Taking all starting points and both directions gives $1,3,2,12$
distinct words, respectively.  In the last case the single neighbour
of degree six fixes the starting point and the single opposite vertex
of degree six distinguishes the two directions.  The last two rows
give disjoint sets of words.  Since these words are invariants of the
ordered root, the examples saturate the bounds, exhausting even the
rooted possibilities.

\subsection{Excluding the two links with four sixes}

In $L_4$, twenty-four triangles have one marked corner and four have
none.  Lemma~\ref{lem:weights} gives $\sum Z\ge24(2.4)-4(14)=1.6$,
a contradiction.  In $L'_4$ the corresponding count alone does not
suffice.  Here are the seven supplementary inequalities we use.
For each ordered face $ijk$, label the tetrahedron by $(v,i,j,k)$,
write $\theta=(\theta_{vi},\theta_{vj},\theta_{vk})$, and let $\lambda$
list the natural logarithms of squared edge lengths in order
$vi,vj,vk,ij,ik,jk$. Each line of Table~\ref{tab:exception} gives
\begin{equation}\label{link:exception}
 10\bigl(w\cdot\theta+h\cdot\lambda\bigr)\ge t .
\end{equation}
These are instances of \eqref{star:row}, verified by
Lemma~\ref{star:engine}.  Since $\sum h_i=0$ in each row, the
inequality is unchanged under a common scaling of that tetrahedron.
\begin{table}[htbp]
\caption{The $28$ ordered faces of $L'_4$, four per row.
Log coefficients cancel edge by edge, leaving a discrepancy of $752$.}\label{tab:exception}
\centering
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lrrr@{}}
\toprule
Ordered faces & $w$ & $h$ & $t$ \\
\midrule
$\mathrm{CBA\ MFG\ IJO\ LPK}$ & $(0,5,10)$ & $(37,-118,-55,-141,8,269)$ & 9635\\
$\mathrm{BGA\ FAG\ JKO\ POK}$ & $(5,10,10)$ & $(247,69,79,-126,-269,0)$ & 17177\\
$\mathrm{CDA\ LEK\ MNG\ IHO}$ & $(0,4,10)$ & $(172,-113,-70,-107,-8,126)$ & 8990\\
$\mathrm{DEA\ EDK\ NHG\ HNO}$ & $(4,4,10)$ & $(52,94,-9,0,-126,-11)$ & 11854\\
$\mathrm{EFA\ HBG\ DJK\ NPO}$ & $(4,5,10)$ & $(37,58,-14,-218,11,126)$ & 12945\\
$\mathrm{CIB\ ICJ\ MLF\ LMP}$ & $(0,0,5)$ & $(-124,24,-128,0,141,87)$ & 2667\\
$\mathrm{IHB\ CDJ\ LEF\ MNP}$ & $(0,4,5)$ & $(-109,-70,-59,107,-87,218)$ & 5320\\
\bottomrule
\end{tabular}
\end{table}
Each of the $28$ faces occurs once.  The log coefficient at every
edge sums to zero.  The weight at a given vertex is constant across
its incident triangles, with weights $10,5,0,4$ on the four groups
$\mathrm{AGKO}$, $\mathrm{BFJP}$, $\mathrm{CILM}$, $\mathrm{DEHN}$,
respectively.  Summing \eqref{link:exception} gives
\[
 273600=10\cdot360\cdot4(10+5+0+4)\ge 274352 .
\]
This excludes $L'_4$.  Inspection of the remaining lists gives the
two adjacency statements in Proposition~\ref{prop:links}, completing
its proof.

The classification uses only one triangulated link, complete turns
at its vertices, the valences of its spokes and the metric bound on
the incident tiles. To recover the marks at neighbouring vertices
we also need the classification at those vertices.

\subsection{Recovering all local marks}\label{link:markings}

Set $a_v=\mathbf1_{j_v>0}$ and $b_e=\mathbf1_{\operatorname{val}(e)=6}$.
For a fixed $v$ let $M$ consist of the link edges $ij$ for which the
edge $ij$ of the tiling has $b_{ij}=1$.  At most one edge of a triangular
face of the tiling can have valence six, by applying
Proposition~\ref{prop:links} at a common endpoint.  Thus each edge of
$M$ joins two degree-five link vertices, and every link triangle contains
at most one edge of $M$.  These two tests suffice for our enumeration,
which may retain cases that never occur.

The link and $M$ determine all $a$ and $b$ on the incident tetrahedra.
Indeed, for a degree-five link vertex $i$, we have $a_i=1$ precisely
when an edge of $M$ meets $i$.  To see necessity, apply the last
assertion of Proposition~\ref{prop:links} to the vertex $v$ in the
link of $i$.  It gives a face $viq$ with $iq$ of valence six.
Sufficiency follows from the definition.  A degree-six link vertex
automatically has $a_i=1$.

Table~\ref{tab:marks} counts all markings passing these two
tests and their orbits under the full automorphism group of the link.
\begin{table}[htbp]
\caption{Markings and their orbits on the surviving links.}\label{tab:marks}
\centering
\begin{tabular}{@{}rrrr@{}}
\toprule
$j$ & markings & group order & orbits\\
\midrule
0 & $111376$ & 120 & 1070\\
2 & $39202$  & 24  & 1801\\
3 & $23328$  & 12  & 2074\\
\bottomrule
\end{tabular}
\end{table}
The eligible edges correspond to dual edges joining the two incident
triangles.  The second test says precisely that the selected dual edges
form a matching.  List eligible edges in increasing lexicographic order.
Starting with the empty list, extend each prefix by every larger edge
whose two incident triangles are still unused.  This visits each
matching once, in lexicographic order.  For the group, fix an ordered
face and try every possible ordered image.  Crossing each side forces
the image of the opposite vertex of the next triangle.  Connectivity
of the dual determines the entire permutation if the assignment is
consistent.  Retain only permutations carrying the face set onto itself.
The first list visited in each orbit is the key of its certificate.
This gives $4945$ keys in all. Each has $20+2j$ faces. Thus
\[
 1070\cdot20+1801\cdot24+2074\cdot26=118\,548
\]
face inequalities will be needed in Section~\ref{sec:stars}.

The action on ordered faces starting at a vertex of maximum degree
is free.  There are $120,24,36$ such faces, with at least three orbits
in the last case by the root words.  The resulting bounds $120,24,12$
on group order are attained by the permutations checked in Lean.
For a given automorphism a fixed marking is a union of cycles
of its permutation on the eligible edges, using no triangle twice.  The fixed-point sums
$128400,43224,24888$ give the last column by Burnside's lemma.

\section{Balancing tiles against vertex stars}\label{sec:stars}

Why do the three links of Section~\ref{sec:links} fail to fit
together? A single star cannot give a contradiction. Indeed,
Appendix~\ref{sec:local-examples} realizes each of the three with
room to spare in the edge-ratio bound. We shall instead assign a
number to each incidence of a tile with a vertex. We want the four
numbers on each tile to have nonnegative sum and the numbers at
each vertex to have sum bounded above by a fixed negative constant.
On a finite periodic quotient, adding in the two orders would now
give a contradiction. Section~\ref{sec:flow} supplies a substitute
for this double count in the absence of periodicity or size bounds.

A precedent for modifying local quantities before summation is
Hales's proof of the Kepler conjecture
\cite[Definition~1.2 and Lemma~1.3]{Hales}. There a correction to
Voronoi volumes has sum bounded above by $O(R^2)$ in a ball of
radius $R$. Our two corrections cancel exactly in different sums.

First, each dihedral angle differs from the mean angle at its edge
by a quantity whose sum around that edge is zero. Give half the
weighted difference to each endpoint. This changes the tile total
but leaves every vertex total alone. Second, one can transfer an
amount between the ends of an edge, sharing the transfer equally
among the tiles at the edge. This changes the vertex totals but
leaves every tile total alone. We choose the weights so that these
two operations reconcile the two requirements.

Use the marks $a_v,b_e$ of Section~\ref{link:markings}. Let $V_T$
and $E(T)$ denote the vertices and edges of $T$. Write
$\theta_{T,e}$ for the dihedral angle in degrees,
$\delta_{T,e}=\theta_{T,e}-360/(5+b_e)$ and
$\lambda_e=\log |e|^2$, with the natural logarithm. We give the
coefficients in integer units with common scale $D=12000$. For an edge $e=vu$, sort the
two endpoint marks and append $b_e$. According to the resulting word
choose $A_e$ from
\[
 A_{000}=-9429,\qquad A_{010}=-10272,\qquad
 A_{110}=-11812,\qquad A_{111}=2124 .
\]

\begin{proposition}\label{prop:stars}
Suppose the tiling is face-to-face, every edge has valence five
or six, and $k(T)\le4/3$ for every tile. Use the vertex links and
marks of Proposition~\ref{prop:links} and Section~\ref{link:markings}.
There are uniformly bounded scores $q_{Tv}$ and uniformly bounded
transfers $p_{vu}=-p_{uv}$ for which
\begin{align}
 \sum_{e\subset T} A_e\delta_{T,e}+\sum_{v\in V_T}q_{Tv}&\ge0,
       \label{star:tet}\\
 S_v:=\sum_{T\ni v}q_{Tv}+\sum_{u\sim v}p_{vu}&<-2D/5 .
       \label{star:vertex}
\end{align}
The first inequality holds for every tile in the stated range
with any of the $43$ admissible labels described below. The second
holds on each classified link with any marking passing the two
tests in Section~\ref{link:markings}, provided the incident tiles
satisfy the ratio bound, agree on common edge lengths and give
complete turns at the spokes.

For the larger range $k(T)\le1603/1200$ the same conclusions hold
with the replacements
\begin{equation}\label{star:wide}
 \widehat q_{Tv}=q_{Tv}+210,\qquad
 \widehat p_{vu}=p_{vu}+4800(a_u-a_v).
\end{equation}
With these replacements the upper bound in \eqref{star:vertex}
improves to $-14000$.
\end{proposition}

\subsection{From one tile to a marked star}\label{star:construction}

Every tile or face inequality has the following form in six squared
lengths $x_i$, with the corresponding dihedral angles $\theta_i$ in degrees.
\begin{equation}\label{star:row}
       \sum_i \alpha_i\theta_i+\sum_i h_i\log x_i\ge L,
       \qquad \sum_i h_i=0 .
\end{equation}
The logarithmic terms let us compare edges of different sizes without
choosing a scale for the tiling. Since $\sum_i h_i=0$, multiplying all
six lengths by the same factor changes nothing. We cancel any common
positive denominator on both sides and test on
\[
 \mathcal Q_0=[3,4]^6,\qquad
 \mathcal Q_1=[3,1603/400]^6
\]
for the respective ratio bounds. For a row let $F$ denote the
left side of \eqref{star:row} minus $L$. On $\mathcal Q_1$ the
minimum of $F$ is allowed to be negative for certain rows. We
will keep a signed integer lower bound for \emph{every} face row.

\begin{table}[htbp]
\caption{Orders of the squared lengths for $(0,1,2,3)=(A,B,C,D)$.
The angle and log coefficients always follow their edges.}
\label{tab:edgeorder}
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Use & Edges in order & Squared lengths\\
\midrule
Projection at $AB$, \eqref{geo:parameters} & $01,02,12,03,13,23$ & $(a,b,c,p,q,d)$\\
Certificate, \eqref{star:row} & $01,02,03,12,13,23$ & $(a,b,p,c,q,d)$\\
Opposite pairs, Appendix~\ref{sec:radial} & $01,02,03,23,13,12$ & $(a,b,p,d,q,c)$\\
\bottomrule
\end{tabular}
\end{table}

\emph{Scores on a tile.}
The file \texttt{chainend36.json} gives the scores. The key consists
of four vertex bits and six edge bits in the certificate order of
Table~\ref{tab:edgeorder}. A marked
edge has both endpoints marked, and two marked edges must be opposite.
Thus the possible ordered labels number
$2^4+6\cdot2^2+3=43$. Up to permutations there are nine cases,
five without a marked edge, three with one, and one with two.
For each, the table gives four rows $(B_{Tv},H_{Tv})$ with
$\sum_e H_{Tv,e}=0$. Put
\[
 q_{Tv}= B_{Tv}+\sum_{e\subset T}H_{Tv,e}\lambda_e .
\]
Applying all $24$ vertex permutations to each table entry recovers
exactly the $43$ labels. For each label, the recovered coefficients
agree for all choices of permutation. To check \eqref{star:tet} use
\eqref{star:row} with
\[
 \alpha_e=A_e,\qquad
 h_e=\sum_{v\in V_T}H_{Tv,e},\qquad
 L=\sum_{e\subset T}A_e(72-12b_e)-\sum_{v\in V_T}B_{Tv}.
\]
For example, with all marks zero, every constant is $-18041$
and the log terms cancel. The row reads
$-9429\sum_i\theta_i\ge-4001164$.

\emph{Transfers between stars.}
Two ends of the same edge see the same fan. This lets the transfer
depend on the whole marked fan, even though the scores $q_{Tv}$
use only the labels of one tile. For an oriented edge $vu$, list the other vertices of its incident
tetrahedra in cyclic order $w_1,\dots,w_n$. Form a word with prefix
$(a_v,a_u,b_{vu})$ followed by the $n$ groups
\[
       (a_{w_i},b_{vw_i},b_{uw_i},b_{w_{i-1}w_i}),
       \qquad w_0=w_n .
\]
Use the lexicographically least word $f(v,u)$ over all choices of
starting vertex and direction, recomputing the preceding edge in
each order. The second table in the same file gives $43$ values
$d(f)$, with all unlisted values zero. Define
\[
          p_{vu}=d(f(v,u))-d(f(u,v)).
\]
Both ends see the same cycle up to rotation and reversal, so this is
antisymmetric. The tables have $-479096\le d\le153525$, $|B_{Tv}|\le347830$
and $\sum_e|H_{Tv,e}|\le5381544$. The scores are uniformly bounded
because we can subtract the smallest $\lambda_e$ in $T$ from each
$\lambda_e$ without changing its score.

\emph{The sum at a vertex.}
Fix $v$ and choose any isomorphism of its marked link to the
corresponding representative among the $4945$ records, with $v$
labelled $-1$. The corner scores are preserved by the permutation
check above, and the directed transfers are preserved because the
cyclic order is determined up to reversal and rotation. We use the
auxiliary coefficients of that one record in the chosen labelling.
They need not be invariant under its automorphisms.
List the faces $f=(i,j,k)$ with $i<j<k$ in lexicographic order
and set $T_f=(-1,i,j,k)$. The formulae above give
\[
 S_v=B+\sum_e c_e\lambda_e,\qquad
 B=\sum_f B_{T_fv}+\sum_{u\sim v}p_{vu},\qquad
 c_e=\sum_{f:\,e\subset T_f}H_{T_fv,e}.
\]
The sum now runs over all distinct edges of the star. In particular,
$\sum_e c_e=0$.

\subsection{Finding the weights}\label{star:search}

The first attempt was to use only bounds on differences of
logarithms of squared lengths to estimate $\sum_e c_e\lambda_e$. For two edges in one
tile the difference is at most $\log(4/3)$ in absolute value.
One can therefore pair positive and negative coefficients along
chains of tiles, paying this cost per unit at each step. The
estimate loses too much near the critical ratio.

\emph{A test case.}
Consider the link with $j_v=2$ and
\[
 M=\{(1,2),(1,7),(3,10),(10,11)\}.
\]
Figure~\ref{fig:record} shows this link. It is record $1553$ in its
class, with records and faces numbered from zero. For the scores
above, $B=-343032$. The two faces $(0,1,2)$ and $(1,2,8)$ contribute
$548148$ and $1042800$ to $c_{12}$, where $12$ denotes the edge
joining $1$ to $2$. Give this edge squared length $4$ and all
other edges squared length $3$. All the lengths agree across faces
and every tile is in $\mathcal Q_0$, yet the expression for $S_v$ is
\[
 -343032+1590948\log(4/3)>0 .
\]
Here $\log(4/3)>2/7$ by the series for $2\operatorname{arctanh}(1/7)$.
The failure is visible at the spoke from $v$ to $3$. All five
incident tiles are regular, so their dihedrals add up to
$5\arccos(1/3)<360^\circ$. A bound using only length differences
misses the requirement that the angles close around every spoke
at once.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line cap=round,line join=round,font=\small,
  rim/.style={draw=axisink,line width=.65pt},
  web/.style={draw=black!65,line width=.42pt},
  chosen/.style={draw=cueink,line width=.72pt,double=white,double distance=1.05pt},
  point/.style={circle,fill=white,inner sep=1pt,minimum size=13pt},
  pole/.style={point,draw=axisink,line width=.6pt,minimum size=16pt}]
\coordinate (u0) at (0,0);
\foreach \i in {1,...,6}
  \coordinate (u\i) at ({60*\i}:1.16);
\foreach \i in {7,...,12}
  \coordinate (u\i) at ({60*(\i-7)+30}:2.28);
\fill[axisink!19] (u0)--(u1)--(u8)--(u2)--cycle;
\fill[cueink!11] (u0)--(u2)--(u9)--(u10)--(u4)--cycle;
\draw[web] (u1)--(u2)--(u3)--(u4)--(u5)--(u6)--cycle;
\draw[web] (u7)--(u1)--(u8)--(u2)--(u9)--(u3)--(u10)--(u4)--(u11)--(u5)--(u12)--(u6)--cycle;
\foreach \i in {1,...,6} \draw[web] (u0)--(u\i);
\draw[rim] (u7)--(u8)--(u9)--(u10)--(u11)--(u12)--cycle;
\draw[chosen] (u7)--(u1)--(u2) (u3)--(u10)--(u11);
\foreach \i in {1,...,12} \node[point] at (u\i) {\(\i\)};
\node[pole] at (u0) {\(0\)};
\begin{scope}[xshift=5.95cm]
\coordinate (v13) at (0,0);
\foreach \i in {7,...,12}{
  \coordinate (v\i) at ({60*(\i-7)+30}:2.28);
  \draw[web] (v13)--(v\i);
}
\draw[rim] (v7)--(v8)--(v9)--(v10)--(v11)--(v12)--cycle;
\draw[chosen] (v10)--(v11);
\foreach \i in {7,...,12} \node[point] at (v\i) {\(\i\)};
\node[pole] at (v13) {\(13\)};
\end{scope}
\end{tikzpicture}
\caption{Record \(1553\) of class \(2\). Glue the two disks along the
cycles \(7,\ldots,12\) by matching labels. The circled vertices
have degree six and double lines mark the edges in \(M\).
The two shaded faces at edge \((1,2)\) contribute to \(c_{12}\).
The five shaded faces at vertex \(3\) give the failed turn test.}
\label{fig:record}
\end{figure}

\emph{Searching for a better bound.}
We sought a common choice of the angle weights $A$, the tile
coefficients $B_{Tv},H_{Tv}$ and the directed fan values $d$ by
linear programming. We imposed the tile inequalities on sampled
shapes, identified coefficients related by relabelling and tried
to maximize a common gap at the vertices. We alternated between
fitting these coefficients and adding adverse tile shapes and
star configurations. The following auxiliary problem explains how
one can search for a bad configuration at a given star while
keeping the angle information.

Give each edge of the star a variable $y_e$, fixing one of them
at zero to remove the common scale. For each face $f$ independently
choose a probability distribution on a finite sample of tetrahedra.
Write $\mathbb E_f$ for its expectation. Maximize $B+\sum c_e y_e$
subject to
\[
 \begin{aligned}
  \mathbb E_f(\log x_e-\log x_{e'})&=y_e-y_{e'}
       &&(e,e'\in E(T_f)),\\
  \sum_{f\ni i}\mathbb E_f\theta_{T_f,vi}&=360
       &&(i\text{ a link vertex}).
 \end{aligned}
\]
Only five differences per face are needed. The search used the $63$
points of $\{1,4/3\}^6$ with minimum $1$ and refined difficult cases
using the $665$ such points of $\{1,7/6,4/3\}^6$. The difference between these sample sets is substantial.
For example, even with the \emph{final} integer coefficients, the
minimum of $F$ on face $3$ of record $1553$ lies between $28116$
and $28117$ on the first sample and between $3703$ and $3704$ on
the second. These are sample minima only. The use of averages
relaxes the matching conditions, while sampling restricts the shapes.
The resulting optimum by itself certifies nothing about the continuous
problem.

The dual suggests using one multiplier $s_i$ per spoke and a vector
$h_f$ per face. The five differences give six coefficients summing
to zero. A lower bound $L_f$ on the resulting expression for each
sample accounts for the unit mass on that face. The aim is to
cancel $c_e$ on every edge and minimize $B+360\sum_i s_i-\sum_f L_f$.
We rounded the multipliers at scale $D$, fixed the sixth entry of
each $h_f$ by the zero-sum rule and recomputed lower bounds on
whole boxes. The small errors left in the edge cancellations are
bounded explicitly below. From here on, only the integer data and
their verification are used.

\subsection{Verifying a whole star}\label{star:verification}

\begin{proof}[Proof of Proposition~\ref{prop:stars}]
On $\mathcal Q_0$, \eqref{star:tet} follows from the nine tile rows
constructed in Section~\ref{star:construction} by
Lemma~\ref{star:engine}. For the vertex inequality, the file
\texttt{stars36.jsonl.gz} contains one record
$(j_v,M,s,h,L)$ per marked link. The first two fields are the key
in Section~\ref{link:markings}, with $M$ sorted. The vector $s$ is
indexed by link vertices, and $h_f,L_f$ by the sorted faces. Use
one row per face, with edge order $vi,vj,vk,ij,ik,jk$,
\begin{equation}\label{star:face}
 \sum_{i\in f} s_i\theta_{T_f,vi}+\sum_{e\subset T_f}h_{f,e}\lambda_e
       \ge L_f,\qquad \sum_e h_{f,e}=0 .
\end{equation}
Summing the angle terms gives exactly $360\sum_i s_i$. Consequently
\begin{equation}\label{star:residual}
 S_v\le C_v+\sum_e r_e\lambda_e,\qquad
 C_v=B+360\sum_i s_i-\sum_f L_f,\qquad
 r_e=c_e+\sum_{f:\,e\subset T_f}h_{f,e}.
\end{equation}
The plus sign in $r_e$ comes from adding the nonnegative differences
in \eqref{star:face} to $S_v$. The coefficients $s,h,L$ need no
consistency between different stars. For example, in record $1553$
the two terms $h_{f,12}$ on the edge considered above are $-1884563$
and $293615$. They add to $-1590948$, so $r_{12}=0$.

The link has diameter at most five. Indeed, along a shortest path
of length six the vertices at positions $0,3,6$ have disjoint closed
neighbourhoods, each of size at least six, in a graph on at most
$15$ vertices. Logs of squared lengths of two edges of one tile differ
by at most $1/3$. This remains true even for $k(T)\le1603/1200$,
since $1603/1200<(7/6)^2$ and $\log(7/6)<1/6$. Consecutive spokes
on a link path belong to a common tile, and any edge in the star
belongs to a tile with a spoke. Thus all $\lambda_e$ in the star
lie in an interval of length $7/3$. Since $\sum_e r_e=0$, subtracting
the left endpoint gives
\[
             S_v\le C_v+\tfrac73 m_v,\qquad
             m_v=\sum_e\max(0,r_e).
\]
The program \texttt{stars.py} recovers the marked keys in order and
recomputes the transfers, $C_v$ and $m_v$. The separate maxima of
$C_v$ and $m_v$ in Table~\ref{tab:star} give
$S_v\le -4842+98/3<-4800$ on $\mathcal Q_0$.

\emph{Enlarging the box.}
On $\mathcal Q_1$ each of the nine tile rows has $F\ge-840$.
The four increments in \eqref{star:wide} exactly cover this possible
loss. For each face $f$ write $\sigma_f$ for the integer lower
bound on $F$ fixed by the original subdivision in
Lemma~\ref{star:engine}. The five fields of a star record
describe the uncorrected rows. Section~\ref{sec:verification}
specifies the separate file of signed corrections for each class.
In \eqref{star:face} we
can then use $L_f+\sigma_f$ on the right. The residual coefficients
stay the same. Put $\Delta_v=\sum_{u\sim v}(a_u-a_v)$. This
integer can be read from the key alone. If $U(M)$ denotes the
set of endpoints of the selected link edges, then
\[
 \Delta_v=j_v+|U(M)|-(12+j_v)\mathbf1_{\{j_v>0\}}.
\]
Indeed an eligible edge joins two degree-five vertices, and the
marked neighbours are precisely the degree-six vertices and $U(M)$.
Writing $F_v=20+2j_v$ for the number of faces, we obtain
\begin{equation}\label{star:wide-sum}
 \sum_{T\ni v}\widehat q_{Tv}+\sum_{u\sim v}\widehat p_{vu}
 \ \le\ C_v+\tfrac73 m_v+210F_v+4800\Delta_v-\sum_f\sigma_f .
\end{equation}
The new transfer is antisymmetric. It raises the bound at stars
with $j_v=0$ and lowers it at stars with marked spokes, in each
case weakly. For each class, \texttt{fast/targets.py} evaluates
the entire right side of \eqref{star:wide-sum} on each record
before taking the maximum. The last column of Table~\ref{tab:star}
therefore proves the stated strict inequality.
\end{proof}

\begin{table}[htbp]
\caption{From $4945$ marked links to $118\,548$ face rows.
The maxima of $C_v$ and $m_v$ may use different records. The last
column includes the signed corrections and the transfer.}
\label{tab:star}
\centering\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$j_v$ & Records & Rows in \eqref{star:face} & $\max C_v$ &
$\max m_v$ & $\max$ RHS of \eqref{star:wide-sum}\\
\midrule
0 & 1070 & 21400 & $-6190$ & 12 & $-43870/3$\\
2 & 1801 & 43224 & $-4842$ & 14 & $-44573/3$\\
3 & 2074 & 53924 & $-6889$ & 14 & $-22908$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Why a signed correction is needed}\label{star:example}

Return to record $1553$ of the class $j_v=2$, on line $2624$
of the decompressed file. It attains the maximum in the last
column for its class in Table~\ref{tab:star}. Its first face $f=(0,1,2)$ has
\[
\begin{aligned}
 (s_0,s_1,s_2)&=(98610,6022,-1145),\qquad L_f=6524912,\\
 h_f&=(172759,103773,829896,399733,378402,-1884563).
\end{aligned}
\]
In the order $v0,v1,v2,01,02,12$ take $x=(3,3,t,t,3,3)$.
Write $S,H$ for the angles in degrees at the short and long
edges. By \eqref{geo:parameters},
\[
 \cos S=\frac{t}{12-t},\qquad \cos H=\frac{12-3t}{12-t}.
\]
The difference between the two sides of \eqref{star:face} is
\[
 F_f=104632S-1145H+1229629\log(t/3)-6524912.
\]
At $t=4$ we have $(S,H)=(60,90)$ and hence $F_f>8964/7$
by the log estimate in Section~\ref{star:search}. At $t=1603/400$,
however, $\cos S-1/2=9/6394>\pi/2250$. Since cosine is
$1$-Lipschitz in radians, $S<59.92$, and $\cos H<0$ gives $H>90$.
The first four terms of the exponential series give
$\exp(.29)>1603/1200$. Consequently
\[
 F_f<104632(59.92)-1145(90)+1229629(.29)-6524912
      =-36403/20 .
\]
Thus the original target fails even at one corner of the larger box.
This is a test of a single inequality. It makes no assumption that
the corner can be realized in a complete star. The lower bound
$\sigma_f=-3930$ on the \emph{whole} box comes from the interval test.
Evaluating the same corner by the interval arithmetic of
Section~\ref{star:continuous} gives $-3930<F_f<-3929$.
Thus $-3930$ is the largest integer lower bound for this row.

The $15$ negative corrections on this star sum to $-36420$ and the
nine positive ones to $22699$. With $C_v=-4842$, $m_v=10$ and
$\Delta_v=-6$, the two stages of \eqref{star:wide-sum} give
\[
 \underbrace{-4842+\tfrac{70}3+210\cdot24-(-13721)}_{41827/3}
       -4800\cdot6=-\frac{44573}{3}<-14000 .
\]
The bound was still positive before the transfer. How much room
is there in the choice of $4800$? Replace it by $\tau$ in
\eqref{star:wide-sum}, keeping the recorded face bounds fixed.
Each record gives a linear inequality in $\tau$. Intersecting them
shows that all $4945$ right sides are strictly below $-14000$ precisely for
\[
             \frac{83827}{18}<\tau<\frac{14587}{3}.
\]
The lower endpoint comes from the record just considered, the
upper from record $996$ of class $0$. The program
\texttt{inspect\_star.py} checks this interval and the example.

\subsection{A box test in logarithmic coordinates}\label{star:continuous}

Subdivision with derivative bounds has a long history in
geometric computation. For a formal treatment using Taylor interval
approximations see Solovyev and Hales \cite{SolovyevHales}. Here
we interpolate in one variable at a time. This allows us to reuse
the same bounds for many rows without estimating mixed derivatives.

\begin{lemma}\label{star:engine}
On $\mathcal Q_0$, all $118\,567$ rows used in the computation
have $F\ge0$. On $\mathcal Q_1$, the nine tile rows have $F\ge-840$,
the seven rows of \eqref{link:exception} have $F\ge20$, and the
$118\,548$ face bounds give the last column of Table~\ref{tab:star}
via \eqref{star:wide-sum}. On both boxes the three remaining rows
have $F\ge0$. Their first three angular coefficients are $(5,5,5)$,
$(9,5,5)$ and $(9,9,5)$, all other coefficients vanish and their
targets are $1010$, $1272$ and $1520$, respectively.
\end{lemma}

\begin{proof}[Computer-assisted proof]
The logarithmic terms in $F$ are affine in $y_i=\log x_i$.
Thus an upper bound $M_i$ on $\partial^2 F/\partial y_i^2$
can be computed from the angle coefficients alone. The same
$M_i$ will be used on all descendants of a box.

\emph{Interpolation.}
On a subbox $\prod_i[l_i,r_i]$, put
$y_i=\log l_i+t_i\log(r_i/l_i)$ with $0\le t_i\le1$.
Suppose a slice $f(t)$ with the other five coordinates fixed satisfies
$f''\le2A$ for some $A\ge0$ and $f(0)\ge u$, $f(1)\ge v$.
Concavity of $f(t)-At^2$ gives
\begin{equation}\label{star:fold}
 f(t)\ge(1-t)u+tv-At(1-t)
 \ge \min(u,v)-\frac{(A-|u-v|)_+^2}{4A},
\end{equation}
where the loss is zero when $A=0$. To see the last step take $u\le v$
by reversal, and complete the square in $t$.
Start with lower bounds for $F$ at the $64$ corners. Apply
\eqref{star:fold} to pairs differing in the first coordinate,
then to the resulting $32$ bounds in the second coordinate, and
continue. Each bound holds uniformly over the coordinates already
eliminated. Thus the last one holds throughout the closed box.
A valid choice in direction $i$ is any upper bound for
$\tfrac12\max(0,M_i)\log^2(r_i/l_i)$.

\emph{Pure second derivatives.}
Choose the differentiated edge as $AB$ and use \eqref{geo:parameters}.
Subscripts $a,b,c,p,q,d$ also denote the corresponding edges.
Let $W=a(RU-G^2/4)$ and put
\[
 N_a=2aG=a(b+c+p+q-a-2d)-(b-c)(p-q),\qquad H=4bc-(b+c-a)^2 .
\]
Other $N$'s are defined by relabelling the vertices. Primes denote $\partial_a$ and dots denote
$a\partial_a=\partial/\partial\log a$. Write
\[
 K=\frac{90}{\pi\sqrt W},\qquad
 D_a=\frac{\dot W}{2W}=\frac{aN_d}{8W},\qquad L_a=1-D_a .
\]
In the triangle $ABC$ define
\[
 s=\frac{\sqrt b\,N_c}{H},\quad
 t=\frac{\sqrt c\,N_b}{H},\quad
 z=\frac{a+b-c}{2\sqrt{ab}},\quad
 e=\dot z=\frac{a-b+c}{4\sqrt{ab}} .
\]
Use a second copy of these quantities for $ABD$ by exchanging
$(b,c)$ with $(p,q)$, and sum over the two copies below.
The first derivative is
\begin{equation}\label{star:logfirst}
 \dot F=h_a+Ka\left(\alpha_d\sqrt d+
   \sum\big[(\alpha_a z-\alpha_b)s-\alpha_c t\big]\right).
\end{equation}
Here and in this formula's derivative the subscripts $b,c$ inside
the sum range over $(b,c)$ and $(p,q)$, with $s,t,z,e$ computed
for the current pair.

For a direct verification, $\cot\theta_i=N_i/(4\sqrt{x_iW})$.
With $X=x_iW$, differentiation
of $\theta_i=90-(180/\pi)\arctan(\cot\theta_i)$ yields
\[
 \theta_i'=\frac{90}{\pi\sqrt X}\,
    \frac{4(N_i X'-2X N_i')}{16X+N_i^2}.
\]
Use $W'=N_d/4$ and $16aW+N_a^2=H H_*$,
where $H_*=4pq-(p+q-a)^2$. In particular
$\theta_d'=K\sqrt d$. The two polynomial identities
\begin{align*}
 N_bN_d-8W(b-p+d)&=-N_c\big(4pd-(p+d-b)^2\big),\\
 8\big[N_a(W+aW')-2aW N_a'\big]
   &=(a+b-c)N_c H_*+(a+p-q)N_q H
\end{align*}
follow by expanding $N$ and the Gram determinant. They give
$\theta_b'=-Ks$ and $\theta_a'=K\sum zs$, respectively.
Permuting vertices gives the other derivatives and proves
\eqref{star:logfirst}. No positivity of $N_i$ is needed.

Set $U_1=L_a s+\dot s$ and $U_2=L_a t+\dot t$. Since
$H(c-q+d)=2cN_b+(b+c-a)N_c$, differentiation gives
\[
 \begin{pmatrix}U_1\\U_2\end{pmatrix}
 =\left(L_a I+\frac aH
   \begin{pmatrix}a-b-c&2\sqrt{bc}\\2\sqrt{bc}&a-b-c\end{pmatrix}\right)
   \begin{pmatrix}s\\t\end{pmatrix}.
\]
We can therefore use
\begin{equation}\label{star:logsecond}
 \ddot F=Ka\left[L_a\alpha_d\sqrt d+
 \sum\big((\alpha_a z-\alpha_b)U_1-\alpha_c U_2+\alpha_a e s\big)\right].
\end{equation}

\emph{Obtaining the bounds.}
The verifier \texttt{curvature.cpp} divides each interval of
$\mathcal Q_1$ into four equal parts. On the resulting $4^6$
closed boxes it bounds \eqref{star:logsecond} for all $64$ choices of
$\alpha\in\{0,1\}^6$. It keeps the extreme lower and upper bounds for
each mask, rounded out to whole degrees and enlarged to contain zero.
To handle arbitrary $\alpha$, express its positive and negative parts
as sums of nested indicators. For example, for distinct positive
entries $0<c_1<\cdots<c_m$ put $c_0=0$ and use
\[
     \alpha^+=\sum_{j=1}^m (c_j-c_{j-1})\mathbf1_{\{\alpha\ge c_j\}} .
\]
Subtract the lower bounds for the negative part from the upper
bounds for the positive part. Permuting the vertices gives every
coordinate bound $M_i$.

All quantities in \eqref{star:logsecond} are enclosed by interval
arithmetic. For $N_a$ take endpoints of the adjacent variables and
of $d$ by monotonicity. In $a$ use the two endpoints for the
minimum and the closest point to the quadratic vertex for the
maximum. The polynomial $H$ increases in all three variables here.
The two expressions obtained by multiplying the row
$(\alpha_a z-\alpha_b,-\alpha_c)$ into the matrix before or after
multiplication by $(s,t)^{\mathsf T}$ are intersected.
An independent calculation with rational intervals uses the sum
and difference of the two components instead. Their multipliers
on $s+t$ and $s-t$, respectively, are
\[
 L_a+\frac{a}{(\sqrt b+\sqrt c)^2-a},\qquad
 -D_a-\frac{(\sqrt b-\sqrt c)^2}{a-(\sqrt b-\sqrt c)^2}.
\]
It verifies the same $64$ pairs of integer bounds.

\emph{Rounding and subdivision.}
Squared lengths at corners are multiples of $1/(400\cdot2^{10})$.
Interval endpoints have denominator $Y=2^{34}$.
All roundings are outwards, with square roots checked by adjacent
integer squares. At a corner evaluate $W$ by the Gram determinant
and use $\log(x_i/3)$ for the logarithms. This common change of
origin cancels since $\sum_i h_i=0$.
For $u=\cot\theta_i$ use
\[
 \arctan u=\arctan(1/3)+\arctan\frac{3u-1}{3+u},\qquad
 \log(b/a)=2\operatorname{arctanh}\frac{b-a}{b+a}\quad (b\ge a>0).
\]
The arctangent series through degree $19$ and the hyperbolic series
through degree $13$ have remainders at most
$.35^{21}/21$ and $2(1/6)^{15}/(15(1-1/36))$, respectively.
Both are less than $1/Y$. The program checks the argument bounds
$.35$ and $1/6$ and uses $\pi=16\arctan(1/5)-4\arctan(1/239)$.

Work in integer units for $YF$. Given $w\ge Y\log(r_i/l_i)$,
take $A=\lceil M_i w^2/(2Y)\rceil$ in \eqref{star:fold}
and round the loss upwards. If subdivision is needed, choose among
the coordinates having an interior grid point one with the
largest individual interpolation loss. Break ties by taking the
first such coordinate in certificate order. Round its arithmetic
midpoint down to the grid and take the lesser bound of the two
children. Only the $32$ corners on the common face are new.

For reproducibility, the program visits the lower child first.
The stopping thresholds for the three auxiliary rows, seven
exceptional rows, nine tile rows and remaining face rows are
$(0,30,500,1500)$ on $\mathcal Q_0$ and $(0,20,-840,3000)$ on
$\mathcal Q_1$, in the integer coefficient units before multiplication
by $Y$. On $\mathcal Q_1$ a face row may also stop if its lower
bound plus $100$ reaches the least corner lower bound seen so far
on that row. This rule only limits subdivision. The lower bound
retained for each leaf receives no increment.
Taking the least bound over the leaves, dividing by $Y$ and rounding
down to an integer gives $\sigma_f$. The final test is the exact
rational sum \eqref{star:wide-sum} for every record.
The passes on $\mathcal Q_0$ and $\mathcal Q_1$ visit
$718\,869$ and $1\,114\,279$ nodes, respectively, with maximum
depths $22$ and $19$.
\end{proof}

\section{Summing the local inequalities at arbitrary scales}\label{sec:flow}

A difficulty in summing the vertex inequalities is that a large ball
might meet very many small tiles near its boundary.  Instead of counting
boundary tiles, we use a linear cutoff and estimate its oscillation on
each tile by the volume of a smaller copy of that tile.  We allow a
finite set of exceptional vertices for later use. A related obstruction
occurs in the work of Kopczy{\'n}ski, Pak and Przytycki
\cite[\S5]{KPP} on acute triangulations of $\mathbb R^4$.
They compare a linear isoperimetric inequality with parabolicity
of the edge graph. Here we give a direct volume argument.

\begin{proposition}\label{prop:flow}
Let $\mathcal C$ be a locally finite collection of tetrahedra with
disjoint interiors in $\mathbb R^3$.  Suppose its vertex set $V$ is
infinite and every tile $T\in\mathcal C$ of diameter $d_T$ satisfies
$\operatorname{vol}(T)\ge d_T^3/20$.  Write $V_T$ for its four vertices.
Let $X\subset V$ be finite. Assume also that each $v\in V\setminus X$
belongs to at most $26$ sets $V_T$. Then there are no uniformly bounded real numbers
$b_{Tv}$ for $T\in\mathcal C$, $v\in V_T$, and $\varepsilon>0$ satisfying
\begin{equation}\label{flow:charges}
  \sum_{v\in V_T} b_{Tv}\ge0 \quad(T\in\mathcal C),
  \qquad
  \sum_{T:\,v\in V_T} b_{Tv}\le -\varepsilon
       \quad(v\in V\setminus X).
\end{equation}
\end{proposition}

\begin{proof}
Suppose that \eqref{flow:charges} holds and choose $B>0$ with
$|b_{Tv}|\le B$.  For a nonnegative, finitely supported function
$f$ on $V$ vanishing on $X$, put
\[
 M=\sum_{v\in V} f(v)^3,\qquad
 m_T=\min_{v\in V_T} f(v),\qquad
 \omega_T=\max_{v\in V_T} f(v)-m_T .
\]
Only finitely many tiles meet the support.  Multiplying the vertex
inequalities by $f(v)^3$ and using the tile inequalities gives
\[
 \varepsilon M
 \le -\sum_T\sum_{v\in V_T}b_{Tv} f(v)^3
 \le B\sum_T\sum_{v\in V_T}\bigl(f(v)^3-m_T^3\bigr).
\]
For $x\ge y\ge0$ and $a>0$,
\[
 a^2(x^3-y^3)\le3a^2x^2(x-y)\le (x-y)^3+2a^3x^3.
\]
In the second inequality the excess on the right is
$(x-y-ax)^2(x-y+2ax)$.
Apply this estimate with $x=f(v)$ and $y=m_T$.  Each positive
vertex value occurs at most $26$ times.  Thus
\[
 a^2\varepsilon M\le4B\sum_T\omega_T^3+52Ba^3M.
\]
With $a=\varepsilon/(53B)$ we obtain
\begin{equation}\label{flow:energy}
 a^3 M\le4\sum_T\omega_T^3 .
\end{equation}

For $R>0$ take $f(v)=(R-\|v\|)_+$ on $V\setminus X$ and $f=0$
on $X$.  The $J$ tiles with a vertex in $X$ contribute at most
$JR^3$ to the sum of cubed oscillations, with $J$ finite and independent
of $R$.  On every other tile $\omega_T\le\min(d_T,R)$ by the reverse
triangle inequality.  Whenever $\omega_T>0$, choose a vertex with
$\|v\|<R$ and contract $T$ about $v$ by the factor
$\min(d_T,R)/d_T$.  Convexity keeps the copy inside $T$, and it lies
in the ball of radius $2R$ about the origin.  Its volume is at least
$\min(d_T,R)^3/20$.  These copies have disjoint interiors.  Writing
$\kappa_3$ for the volume of the unit ball, we obtain
\[
 \sum_T\omega_T^3 \le JR^3+20\kappa_3(2R)^3 .
\]
Every vertex outside $X$ of norm at most $R/2$ contributes at least
$(R/2)^3$ to $M$.  By \eqref{flow:energy} there are at most
$32(J+160\kappa_3)/a^3$ such vertices, independent of $R$.
This contradicts the infinitude of $V\setminus X$.
\end{proof}

\begin{corollary}\label{cor:flow}
A face-to-face tiling with $k(T)\le1603/1200$ for every $T$ has a
four-valent edge.
\end{corollary}

\begin{proof}
Otherwise all edges have valence five or six by Lemmas~\ref{lem:wide} and~\ref{lem:enlarged}.
By Proposition~\ref{prop:links} each vertex belongs to $20+2j_v\le26$
tiles.  Write $n_{vu}$ for the number of tiles at the edge $vu$.
Use the data of Proposition~\ref{prop:stars} to define
\begin{equation}\label{flow:split}
 b_{Tv}=\widehat q_{Tv}+
   \sum_{u\in V_T\setminus\{v\}}
     \left(\frac{A_{vu}\delta_{T,vu}}2+\frac{\widehat p_{vu}}{n_{vu}}\right).
\end{equation}
For Section~\ref{sec:density} and Appendix~\ref{sec:local} we
need a uniform bound. Write $E_T(v)=\{e\in E(T):v\in e\}$ for
the three edges of $T$ through $v$. The part of \eqref{flow:split}
preceding the transfers satisfies
\begin{equation}\label{flow:corner}
 \left|\widehat q_{Tv}+\tfrac12\sum_{e\in E_T(v)} A_e\delta_{T,e}\right|
   \le 1\,015\,400 .
\end{equation}
This small additional certificate uses both signs for each of the
four corners of the nine labelled tiles. For sign $\rho=\pm1$
set $\alpha_e=\rho A_e$ on the three incident edges and zero
elsewhere, $h_e=2\rho H_{Tv,e}$ and
\[
 L=-2\cdot1\,015\,400-\rho\left(2(B_{Tv}+210)
               -\sum_{e\in E_T(v)} A_e\frac{360}{5+b_e}\right).
\]
Then \eqref{star:row} is the required one-sided bound after
multiplication by two. All $72$ rows pass on $\mathcal Q_1$
without subdivision by the test of Lemma~\ref{star:engine}.

For prefixes $010$ and $110$ the ranges of $d$ are
$[-479096,87593]$ and $[-187697,153525]$, respectively,
including zero. All other prefixes give zero. Comparing each
prefix with its reversal of the two endpoint bits in \eqref{star:wide}
gives $|\widehat p|\le474296$. Thus
\[
          |b_{Tv}|\le1\,015\,400+3\cdot474296/5<1\,300\,000 .
\]
The same bound holds if either direction of any transfer is set to
zero. For cancellation we always suppress both directions together.

Within one tile each edge
contributes its angular term once and its two directed transfers
cancel.  The first inequality in \eqref{flow:charges} follows from
\eqref{star:tet}.  At a fixed vertex the angular terms vanish on
summing around each edge, and the $n_{vu}$ fractions restore exactly
$\widehat p_{vu}$.  Thus \eqref{star:wide-sum} gives the second inequality with
$\varepsilon=14000$.  The tiling has infinitely many vertices since
the convex hull of a finite set is bounded.  Lemma~\ref{lem:enlarged}
supplies the volume estimate, so Proposition~\ref{prop:flow} with
$X=\varnothing$ gives a contradiction.
\end{proof}

\section{From arbitrary contacts to common faces}\label{sec:seams}

A \emph{hanging vertex} is a vertex of one tile in the relative
interior of an edge or a triangular face of another.  We first locate an
obstruction at each such vertex.  The dihedral angle hypothesis in this
local assertion concerns only edges through the point in question.

\begin{theorem}\label{thm:auto}
The following statements hold for arbitrary contacts.
\begin{enumerate}
\item Let $P$ be a tile vertex. Suppose $k(T)\le1603/1200$ for every
tile containing $P$, and suppose every dihedral angle along an edge
containing $P$ is acute. Then $P$ is a vertex of every tile containing it.
\item If $k(T)\le1603/1200$ throughout, the tiling is face-to-face
if and only if it has no hanging vertex. In particular, it is
face-to-face if all its dihedral angles are acute.
\item If $k(T)\le4/3$ throughout, every hanging vertex lies on a long
edge of a BCC tetrahedron, possibly at an endpoint.
\end{enumerate}
\end{theorem}

\subsection{The spherical partition}
Take a small sphere about $P$ and rescale it to radius one.
In a fixed closed ball there are only finitely many tiles to consider.
We can avoid the tiles missing $P$ and the planes of all faces of the
incident tiles whose planes miss $P$.  A tile cannot contain $P$ in its
interior.  Thus we obtain the exact partition by tangent cones, with
$F\ge1$ spherical triangles, $\ell$ lunes and $h\le1$ hemispheres,
according as $P$ lies at a vertex, on an open edge or in an open face.
A lune has two antipodal corners, its \emph{poles}, joined by semicircles.
There is room for at most one hemisphere since $F>0$.

A related construction appears in Haverkort's proof
\cite[Theorem~1]{Haverkort} that a dissection of an acute tetrahedron
into acute tetrahedra of strictly smaller diameter needs at least
ten pieces. His sphere is centred on an edge of the original
tetrahedron, so the region to be partitioned is a single acute
lune. Here we must account for a partition of the entire sphere
which can contain lunes with different pairs of poles.

In this section angles and arc lengths have numerical values in degrees.
By Lemma~\ref{lem:wide} every genuine corner angle $\theta$ and every
triangle side $\phi$ satisfy
\begin{equation}\label{seam:intervals}
 57.34<\theta<90,\qquad 51.26<\phi<70.61,\qquad
 0.33\le\cos\phi\le0.63 .
\end{equation}
Here and below the strict upper bound on $\theta$ uses the hypothesis
at $P$.  Two sides cannot cross in their interiors, since this would
overlap two open regions.  At a point with at least one corner, at most
one region can pass straight through.  Four corners sum to less than $360$
and seven to more than $360$.  With a straight side present, two
corners fall short of $180$ and four exceed it.  Thus the possibilities are
five or six corners summing to $360$, or three corners summing to $180$
opposite a straight side.  Call the last type a junction.  Write
$u,v,t$ for the respective numbers of these three types.

Count corners, then sum the spherical excesses.  In units of $\pi/180$
an individual lune has area twice its corner angle, and a hemisphere
has area $360$.  Consequently
\[
 3F+2\ell=5u+6v+3t,\qquad F+4=2(u+v)+t+2h,
\]
so that
\begin{equation}\label{seam:euler}
 u=12-2\ell-6h,\qquad F=20-4\ell-10h+2v+t .
\end{equation}
Mark the six-corner points and the junctions.  At each point the
contributions $\theta-72$ at unmarked corners or
$\tfrac95(\theta-60)$ at marked corners sum to zero.  Let $B_{\ell}$ count
marked lune corners with multiplicity.  The number of marked triangle
corners is $6v+3t-B_{\ell}$.  Apply Lemma~\ref{lem:weights} to the triangles
and use \eqref{seam:intervals} on the lunes to obtain
\begin{equation}\label{seam:credit}
 -14F+15(6v+3t-B_{\ell})
 \ \le\ \sum_{\text{triangles}} Z
 \ \le\ 14.66(2\ell-B_{\ell})+4.788B_{\ell} .
\end{equation}
Substituting \eqref{seam:euler} and $B_{\ell}\le 2\ell$ gives
\begin{equation}\label{seam:budget}
 31(2v+t)\le 280-140h-26.68\ell+5.128B_{\ell}
             \le 280-140h-16.424\ell .
\end{equation}

\subsection{Hemispheres and groups of lunes}
Suppose $h=1$.  Without lunes, at least six triangle sides are needed
to cover the equator, giving at least six junctions, contrary to
\eqref{seam:budget}.  If there are lunes, both poles of each lie on the
equator.  All lunes have the same axis (the line through their poles).
Indeed, slicing their cones by a plane parallel to the equatorial plane
at unit distance on the occupied side gives strips or half-planes.
Two such regions with nonparallel boundary lines would overlap in
their interiors.  In the semicircle of directions about the common axis
there is a gap of positive width filled by triangles, since $F\ge1$.
Each bounding semicircle of this gap is covered on the gap side by
portions of at least three triangle sides.  This gives $t\ge4$, whereas
$31t\le123.576<124$.

Hence $h=0$.  Suppose $\ell>0$.  Merge maximal consecutive groups
of lunes sharing whole semicircles into \emph{blocks}.  A block has
two outer semicircles and width less than $360$.  We continue to count
its constituent angles.  Width $180$ is impossible, since we could
replace the block by a hemisphere and repeat the preceding argument
with the new counts.  With two or more axes every width is below $180$,
since the complement of a wider block could not accommodate both poles
of another axis.

Every outer semicircle contains a junction in its interior.  Otherwise
one opposite side would have to contain it, forcing another lune of
the same block.  Unless the semicircle overlaps another outer semicircle
in an arc of positive length, it contains at least two junctions,
as $2\cdot70.61<180$.  These counts are disjoint because a junction
has a unique straight side.  Two blocks with distinct axes can overlap
along at most one pair of sides, since the axes determine a unique
great circle and the two sides of a block lie on different great circles.

If there are at least two blocks, \eqref{seam:budget} gives $t\le7$.
This excludes four or more blocks and also two or more on a single
axis with no other axis present.  For three blocks whose axes lie in
one plane, including two coincident axes and one other, at most one
side per block can have an overlap.  This would require at least nine
junctions.  For three independent axes, each pair must overlap, as
missing even one pair would require at least eight junctions.  For two
distinct axes an overlap is likewise forced.  In either multi-axis case
at least six junctions are required on the outer semicircles.

\subsection{Pairing the two sides of an arc}\label{seam:strings}
Ignore the seams inside blocks.  They have a lune on either side and
contain no junction in their interiors.  Follow a side along its great circle
in both directions, continuing at a junction on its straight side.
Stop wherever the two banks both end a side, even if further sides are
collinear. Call the resulting arc a \emph{string}. In pairing
breaks we shall traverse both banks in the same direction, comparing
their order along the arc. Breaks of the same rank can occur at
different distances from the initial point. A junction is
interior to exactly one string, though other strings end there.
The two banks have $p+q-2$ interior junctions in total if they consist
of $p$ and $q$ sides. Even when the string returns to its starting
point, cut there and count only the interior breaks in the opened
interval. A circle with no common break would instead
use $p+q$ junctions.

In the cases still possible, a great circle supports at most one outer
semicircle, or two on opposite banks overlapping in a positive arc.
Indeed two semicircles with distinct axes on the same great circle
overlap in their interiors.  The two sides of each block lie on different
circles and any three remaining axes are independent.
A circle with no common break
and zero, one or two semicircles would use at least $12,10,8$ junctions,
respectively, exceeding the available $8,8,7$.

Let $i,j$ be the numbers of triangle sides on the two banks of a
string.  The following table lists all possibilities allowed by lengths
and the indicated upper bounds on the number of interior junctions.
\begin{equation}\label{seam:strings-table}
\begin{array}{ccc}
 \text{semicircles on the banks}&p+q-2\text{ at most}&(i,j)\\ \hline
 (0,0)&4&(1,1),(2,2),(3,3)\\
 (1,0)&6&(0,3),(1,4),(2,5)\\
 (1,1)&7&(0,0),(1,1),(2,2),(3,3)
\end{array}
\end{equation}
For the first line at least four junctions lie inside outer semicircles
elsewhere.  For the second at least two do.  To check the entries,
for each pair of semicircle counts $(a,b)$ intersect the intervals
\[
 [180a+51.26i,180a+70.61i],\qquad
 [180b+51.26j,180b+70.61j]
\]
with each other and with $(0,360]$, taking $i+a,j+b\ge1$ and
$i+j+a+b-2$ within the bound.  In particular
$180+2\cdot51.26>4\cdot70.61$.
Thus replacing each semicircle by three formal sides equalizes the
\emph{numbers} of sides on the banks.  Since $p+q-2$ is always even,
$t$ is even as well.

\subsection{Two or three axes}
In these cases $t\ge6$ is even and $2v+t\le7$.  Hence $t=6$, $v=0$,
and all junctions have their straight side on an outer semicircle.

\paragraph{Three axes.}
Each outer semicircle has exactly one interior junction.  On the
overlap for blocks $i,j$, write $U_{ij}$ for the pole of $i$ in the
interior of the side of $j$.  The overlap has endpoints $U_{ij},U_{ji}$.
The two contacts of a given block use different poles, since a junction
has only one straight side.  Each remaining part of a semicircle is a
single triangle side.  Indeed, there is no further junction in its
interior and no triangle side can continue through an endpoint, where
a semicircle already passes straight through.  These two remaining parts
join $U_{ij}$ to $-U_{ji}$ and $-U_{ij}$ to $U_{ji}$.  Thus the six
sides form a triangle on $U_{12},U_{23},U_{31}$ and its antipodal copy.

At a pole of a block of width $\gamma$, one short side follows a boundary
ray of this block and the other continues the second ray across the
pole.  Their smaller angle is $\eta=180-\gamma$, occupied by triangle corners.
The spherical cosine law applied to the three short sides gives
\[
 \cos\eta\ge\frac{0.33-0.63^2}{1-0.63^2}>-\frac18
             >\cos(105^\circ).
\]
A block consisting of one lune would leave two triangle corners and
give $\eta>114.68$.  Thus $\ell\ge6$, contradicting
$186\le280-6\cdot16.424$ in \eqref{seam:budget}.

\paragraph{Two axes.}
Write the overlapping semicircles as $X,Y,-X$ and $Y,X,-Y$ in their
respective orders.  The blocks meet exactly along $XY$.  Any further
contact of a pole with the other block would have to lie on the same
great circle through both axes, and transverse crossings are impossible.
Their union is a disk.  Each of the other two semicircles has two
interior junctions, accounting together with $X,Y$ for all six.
The free poles $-X,-Y$ have five corners each.  The remaining triangles
therefore triangulate a disk with boundary in the order
\[
  X,T_1,T_2,-X,Y,T_3,T_4,-Y ,
\]
since no junction can have a triangle side as its straight side.
If the blocks contain $x,y$ lunes, then $1\le x,y\le2$ because each
contact pole has three corners and the block width is less than $180$.
After interchanging blocks we can assume $x\le y$.  The boundary demands
(numbers of incident triangles) and interior six-corner count are
\begin{equation}\label{seam:octagon}
 r=(3-x,3,3,5-x,3-y,3,3,5-y),\qquad q=0 .
\end{equation}
All boundary vertices except the two free poles are marked.

\subsection{A single block}
Let the block consist of $m=\ell$ lunes.  Its width may exceed $180$.
We convert the complement into a triangulated disk while retaining
the angles and side lengths of the original spherical triangles
as labels. The quotient serves only to record incidences.

\begin{lemma}\label{seam:contraction}
After subdividing each outer semicircle into three formal sides, we can
identify sides of equal rank along each string to obtain a triangulated
disk in the sense of Lemma~\ref{lem:disk-count}, with six distinct
boundary vertices. The four new boundary
vertices each have three triangle corners summing to $180$.  A pair of
junctions joined in the interior gives six corners summing to $360$.
\end{lemma}

\begin{proof}
Cut each outer semicircle at distances $60,120$ from one end.
Along a string the two banks now have the same number $n\le5$ of sides,
all of lengths in $[51.26,70.61]$.  Orient both in the same direction
and write $a_i,b_i$ for the cumulative lengths, $0\le i\le n$.
From both ends we find
\begin{equation}\label{seam:short}
 \begin{aligned}
 |a_i-b_i|&\le\min(i,n-i)(70.61-51.26)\le38.70,\\
 \min(a_{i+1},b_{i+1})-\max(a_i,b_i)&\ge51.26-38.70=12.56 .
 \end{aligned}
\end{equation}
Contract the closed arc between $a_i$ and $b_i$ for each internal
index $i$ as in Figure~\ref{fig:seams}.  Coincident cuts already match.
The second inequality separates these arcs and leaves a positive common
part of the two sides at each rank.  The interior of a nontrivial
contracted arc contains no break.  At its endpoints the original
straight side, including a semicircle at a formal cut, determines
a unique string through the point. At a formal cut inside a triangle
side there may be two straight sides, but they lie on the same great
circle and specify the same string. Any other string there must end
there.  As the arcs to contract lie strictly inside their strings,
they are pairwise disjoint even across different strings.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line cap=round,font=\small]
\begin{scope}[x=.035cm]
\node at (90,2.28) {Semicircle and three sides};
\fill[cueink!20] (53,.56) rectangle (60,1.55);
\fill[cueink!20] (120,.56) rectangle (121,1.55);
\draw[axisink,thick] (0,1.55)--(180,1.55) (0,.56)--(180,.56);
\foreach \x in {0,60,120,180}{
 \draw[axisink,thick] (\x,1.45)--(\x,1.65);
 \node[above] at (\x,1.57) {\scriptsize \(\x\)};
}
\foreach \x in {0,53,121,180}{
 \fill[axisink] (\x,.56) circle[radius=1.6pt];
 \node[below] at (\x,.52) {\scriptsize \(\x\)};
}
\foreach \u/\v in {0/0,60/53,120/121,180/180}
  \draw[black!55,dashed] (\u,1.49)--(\v,.62);
\end{scope}
\begin{scope}[shift={(7.8,0)},x=.049cm]
\node at (60,2.28) {Two junctions of equal rank};
\draw[axisink,thick] (0,1.1)--(120,1.1);
\draw[axisink] (36,1.9)--(53,1.1)--(65,1.9)
               (55,.30)--(67,1.1)--(84,.30);
\draw[cueink,line width=2pt] (53,1.1)--(67,1.1);
\foreach \x/\y in {0/1.1,53/1.1,67/1.1,120/1.1}{
 \fill[axisink] (\x,\y) circle[radius=1.6pt];}
\node[below] at (0,1.06) {\scriptsize \(0\)};
\node[below left] at (53,1.08) {\scriptsize \(53\)};
\node[above right] at (67,1.12) {\scriptsize \(67\)};
\node[below] at (120,1.06) {\scriptsize \(120\)};
\end{scope}
\end{tikzpicture}
\caption{Rank pairing, shown in degrees along a great circle.
On the left the upper cuts are formal and the intervals
\([53,60]\) and \([120,121]\) are contracted. On the right the heavy
interval contracts to a single vertex with six incident corners.
The transverse rays show incidences only.}\label{fig:seams}
\end{figure}

The quotient is a sphere.  For an explicit local model, project a
nontrivial arc to $[-1,1]\times\{0\}$ using stereographic projection
from elsewhere on its great circle and a similarity.  Inside an
arbitrarily thin ellipse the map
\[
 (\sqrt{1+s^2}\cos\alpha,s\sin\alpha)
 \longmapsto
 \bigl((s/\epsilon)\sqrt{1+\epsilon^2}\cos\alpha,s\sin\alpha\bigr),
 \qquad 0<s\le\epsilon ,
\]
fixes the outer boundary and extends by sending the segment to zero.
The ellipses indexed by $s$ foliate the complement of the segment
inside the outer ellipse.  Use disjoint neighbourhoods of this form and
the identity elsewhere.  The induced continuous bijection from the
compact quotient to the sphere is a homeomorphism.

Each spherical triangle meets each contracted arc in at most one
closed interval on its boundary, by geodesic convexity.  The block
has the same property even when it is wide.  An arc meeting the interior
of an outer semicircle must follow that great circle.  It meets the
other semicircle only at a pole, and has length below $180$.  An arc
missing both open semicircles can meet at most one pole.  Thus each
closed cell remains an embedded disk.  Indeed, collapsing finitely many
disjoint intervals on the boundary of a disk preserves the disk, as one
sees by interpolating in the angular coordinate from the identity at
the centre to a monotone collapse at the boundary.

No two corners of a triangle merge, by \eqref{seam:short}.
The poles and formal cuts are also distinct in the quotient.  On the
same semicircle their mutual distances are at least $60$, and cuts on
different semicircles belong to distinct strings.  The uncontracted
parts of sides match rank by rank. Each surviving open side lies
between consecutive cuts on both banks and contains no further
corner. The boundary of the embedded
block is a Jordan curve in the quotient sphere. By the Jordan--Schoenflies
theorem, removing the open block leaves a closed disk. Its
triangulation may have parallel edges.

A formal cut always matches a genuine junction, since the other bank
has no semicircle on that great circle.  Its partner lies inside the
semicircle by \eqref{seam:short}. Because the contracted arcs
are disjoint, every nonsingleton equivalence class is a single
such arc. The remaining junctions therefore match in pairs,
one on each bank.  A junction contributes its three genuine corners on the bank
that breaks there.  Joining two such fans gives six corners, counting
the constituent lune angles at a pole.  Full five- and six-corner
points retain their fans.  This proves the angle sums and preserves the
mark of every triangle corner.
\end{proof}

Write $A\le B$ for the resulting numbers of corners at the poles,
counting the $m$ lune corners at each.  Both numbers are in $\{5,6\}$
and exceed $m$.  Number the boundary vertices cyclically from $0$
to $5$ starting at the first pole.  The boundary demands and interior
six-corner count satisfy
\begin{equation}\label{seam:hexagon}
 \begin{aligned}
 r&=(A-m,3,3,B-m,3,3),\\
 q+(A-5)+(B-5)&=v+(t-4)/2
    \le \begin{cases}2 & (m=1),\\ 1 & (m\ge2).\end{cases}
 \end{aligned}
\end{equation}
The bound follows from \eqref{seam:budget}.  The four formal cuts are
marked, and a pole is marked precisely when its count is six.

\subsection{The finite list of disks}
Apply Lemma~\ref{lem:disk-count} with the boundary demands
\eqref{seam:octagon} or \eqref{seam:hexagon}.  For clarity, $p$ and
$q$ here count the interior vertices of degrees five and six,
respectively.  The boundary labels are fixed, and
$p=\sum r_i-3n+6$ for a boundary of length $n$.  The three choices
$1\le x\le y\le2$ and the fifteen choices in \eqref{seam:hexagon}
give the following nonzero entries.  Write $n_s$ for the number of
triangles with $s$ marked corners in each disk.
\begin{equation}\label{seam:counts}
\begin{array}{lccc}
 \text{parameters}&(p,q)&D(r;q)&(n_0,n_1,n_2,n_3)\\ \hline
 m=1,\ A=B=5 &(8,2)&2&(4,16,4,0)\\
 m=2,\ A=B=5 &(6,1)&1&(2,14,2,0)\\
 m=3,\ A=B=5 &(4,0)&1&(2,8,2,0)\\
 x=y=2 &(2,0)&1&(0,6,4,0)
\end{array}
\end{equation}
The entries of $D$ follow by the boundary recurrence, including
nonempty two-gons.  We give all five fillings so that the marks and
the subsequent use of arc lengths can also be checked directly.

For $m=1$, join successive outer vertices $0,\dots,5$ to the following
respective paths on the inner cycle $(6,7,8,14,13,12,11,10)$ in cyclic order.
\[
 (11,10,6),\quad (6,7),\quad (7,8),\quad (8,14,13),\quad
 (13,12),\quad (12,11).
\]
Complete an outer edge to a triangle at the shared endpoint of its two
paths.  Fan the chains $(10,6,7,8,14)$ and $(14,13,12,11,10)$ from
$9$ and $15$, respectively.  The two diagonals of the remaining quadrilateral
give the two fillings.  The endpoints of the chosen diagonal are the
two six-valent interior vertices.  They are adjacent to poles in
one filling and to no boundary vertex in the other.
For $x=y=2$, label the boundary in \eqref{seam:octagon} from $0$ to $7$.
Remove the ears at $0,4$ and join $8$ to the path $(6,7,1,2)$ and $9$
to $(2,3,5,6)$, finishing with the edge from $8$ to $9$.  Counting the marks in
these descriptions and applying Lemma~\ref{lem:weights} gives
\[
\begin{array}{rl}
 m=1 &\qquad \sum Z\ge -4\cdot14+16\cdot2.4+4\cdot16=46.4,\\
 x=y=2 &\qquad \sum Z\ge6\cdot2.4+4\cdot16=78.4 .
\end{array}
\]
The corresponding upper bounds from \eqref{seam:credit} are
$2\cdot14.66=29.32$ and $4(14.66+4.788)=77.792$.
This excludes both cases.

\subsection{Recovering exactly the lengths needed}
For $m=2,3$ the poles have five corners and therefore were already full
five-corner points before the contractions.  Each outer semicircle
constitutes one entire bank of a string.  On the opposite bank three
original triangle sides sum to $180$ on each semicircle.  In particular
the six original boundary lengths sum to $360$.

Since the poles are full, no interior side lies on a string
containing a semicircle. It has triangles on both banks.
If the two corresponding original lengths differ, at least one endpoint
comes from pairing two genuine junctions.  Indeed, otherwise both
endpoints already matched along this string.  Such a pair gives an
interior six-valent vertex, absent for $m=3$ and unique for $m=2$.

For $m=2$, rows $1$--$4$ triangulate the annulus up to the cycle
$(6,8,10,11,9,7)$, coned to vertex $12$ in rows $5$ and $6$.
For $m=3$, rows $7$--$9$ leave the quadrilateral $(6,7,9,8)$, split
along $(7,8)$ in rows $10$ and $11$. Both disks have the required
demands and degrees, so \eqref{seam:counts} gives uniqueness.

Figure~\ref{seam:disks} shows the two fillings. In each row of
\eqref{seam:application} the triples list the corners in the order
used in the corresponding inequality of Lemma~\ref{lem:arcs}.
The order is crucial in rows $5$ and $6$. Since $12$ comes last,
the weight $(0,0,\pm1)$ gives a nonzero coefficient only to the
side opposite $12$. Thus on the only sides that could be
mismatched, both length coefficients vanish separately.
\begin{equation}\label{seam:application}
\begin{array}{r@{\quad}l}
 \text{row}&\text{ordered triangles}\\ \hline
 1 &(0,1,6), (0,5,7), (3,2,10), (3,4,11)\\
 2 &(0,6,7), (3,10,11)\\
 3 &(6,1,8), (7,5,9), (10,2,8), (11,4,9)\\
 4 &(8,1,2), (9,4,5)\\
 5 &(11,9,12), (7,9,12), (6,8,12), (10,8,12)\\
 6 &(7,6,12), (10,11,12)\\ \hline
 7 &(0,1,6), (0,5,6), (3,2,9), (3,4,9)\\
 8 &(6,1,7), (6,5,8), (9,2,7), (9,4,8)\\
 9 &(7,1,2), (8,5,4)\\
 10 &(8,6,7)\\
 11 &(8,9,7)
\end{array}
\end{equation}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  x=.93cm,y=.86cm,line cap=round,line join=round,
  diskedge/.style={draw=axisink!75,line width=.50pt},
  diskcycle/.style={draw=axisink,line width=.85pt},
  diskvertex/.style={circle,draw=axisink,line width=.55pt,fill=white,
    text=axisink,font=\footnotesize,minimum size=14pt,inner sep=.7pt}]
\foreach \k/\offset in {2/0,3/7.8}{
  \begin{scope}[shift={(\offset,0)}]
  \foreach \i/\x/\y in
    {0/-3/0,1/-1.5/2.1,2/1.5/2.1,3/3/0,4/1.5/-2.1,5/-1.5/-2.1}
      \coordinate (d\k-\i) at (\x,\y);
  \draw[diskcycle] (d\k-0)--(d\k-1)--(d\k-2)--(d\k-3)--(d\k-4)--(d\k-5)--cycle;
  \node[font=\small] at (0,2.62) {$m=\k$};
  \end{scope}
}
\foreach \i/\x/\y in
  {6/-1.55/.75,7/-1.55/-.75,8/0/1.26,9/0/-1.26,10/1.55/.75,11/1.55/-.75,12/0/0}
    \coordinate (d2-\i) at (\x,\y);
\foreach \i/\j in {0/6,0/7,1/6,1/8,2/8,2/10,3/10,3/11,4/9,4/11,5/7,5/9}
  \draw[diskedge] (d2-\i)--(d2-\j);
\draw[diskcycle] (d2-6)--(d2-8)--(d2-10)--(d2-11)--(d2-9)--(d2-7)--cycle;
\foreach \i in {6,...,11}
  \draw[cueink,line width=.85pt,densely dashed] (d2-12)--(d2-\i);
\begin{scope}[shift={(7.8,0)}]
\foreach \i/\x/\y in {6/-1.35/0,7/0/1.2,8/0/-1.2,9/1.35/0}
  \coordinate (d3-\i) at (\x,\y);
\end{scope}
\foreach \i/\j in {0/6,1/6,1/7,2/7,2/9,3/9,4/8,4/9,5/6,5/8,7/8}
  \draw[diskedge] (d3-\i)--(d3-\j);
\draw[diskcycle] (d3-6)--(d3-7)--(d3-9)--(d3-8)--cycle;
\foreach \k/\n in {2/11,3/9}
  \foreach \i in {0,...,\n}
    \node[diskvertex] at (d\k-\i) {$\i$};
\node[diskvertex,draw=cueink,text=cueink] at (d2-12) {$12$};
\end{tikzpicture}
\caption{The two labelled disks in \eqref{seam:application}.  Each dashed
side has length coefficient zero in each incident triangle.}
\label{seam:disks}
\end{figure}

Each angle at a given vertex has the same coefficient.  In order from
vertex $0$ these coefficients are
\[
 \begin{aligned}
 m=2&\quad (0,2,2,0,2,2,1,1,2,2,1,1,2),\\
 m=3&\quad (0,6,6,0,6,6,2,5,5,2).
 \end{aligned}
\]
Each boundary length has coefficient $-1$, and the two coefficients
at an interior side add to zero.  In particular, each occurrence of
an edge incident to $12$ has coefficient zero \emph{individually},
as $12$ is last in rows $5$ and $6$.  Thus no length equality is
required across a possible mismatch.  Using only the original angles
and lengths, the sums of the left sides in Lemma~\ref{lem:arcs} are
\[
 \begin{aligned}
 m=2:\quad &180\cdot8+360\cdot10-360=4680<4682,\\
 m=3:\quad &180\cdot24+360\cdot14-360=9000<9002 .
 \end{aligned}
\]
The numbers on the right are the required lower bounds, so both
cases give contradictions.
This finishes the proof that $\ell=h=0$ at $P$.

\subsection{Eliminating face crossings}\label{seam:crossings}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:auto}]
We have proved the local assertion.  Suppose there are no hanging
vertices and all planar face angles are acute.  Fix a tile face $G$.
On the opposite side of its plane take the coplanar tile faces $J$
meeting $G$ in positive area.  These finitely many triangles cover
$G$.  Indeed at a relative interior point away from all tile edges,
coverage and local finiteness give another incident tile.  Its supporting
half-space there must be opposite to the first one, by disjointness
of interiors.  Take closures to include the remaining points.

The faces $J$ have disjoint relative interiors and meet one another
only along whole edges or at common vertices.  Any partial edge contact
would give a hanging vertex.  Interpolate the squared planar norm at
the vertices of each $J$ by the affine function
\[
 L_J(z)=2c_J\cdot z+\rho_J^2-|c_J|^2,
\]
where $c_J,\rho_J$ are its circumcentre and circumradius.
These functions agree on common edges and give a continuous function
on $G$.  It is convex with a strict bend across each interior edge.
Indeed the two circumcentres lie on the perpendicular bisector and,
by acuteness, strictly on their respective sides of the edge.
Consequently the slope strictly increases across it along each
transverse line.  Convexity along general segments follows by a limit.

Each vertex of $G$ is a vertex of any $J$ containing it.  Convexity
therefore gives $L_J\le L_G$ on $J\cap G$.  Applying the same argument
with $J$ in place of $G$ gives equality.  No strict bend is possible
inside $G$, so a single $J$ contains $G$ and shares its three vertices.
Thus every face has a partner across the whole face.

Every tile containing a whole tile edge has both endpoints as
vertices, by the vertex assertion, and hence has that edge.
At an interior point of the edge take a small transverse circle.
The sectors of all tiles containing the whole edge have a neighbour of
the same kind across each bounding ray, by face pairing.  Their union
is closed and open in the circle, so they fill it.  Their wedges then
fill a neighbourhood of the point, excluding any additional tile.
Together with the vertex and face conclusions, this gives the
face-to-face property, since each intersection is convex.

Under the global bound $k(T)\le 1603/1200$ all face angles are acute
by Lemma~\ref{lem:wide}.  Thus a failure of conformity gives a hanging
vertex and hence a nonacute dihedral angle along an edge containing
that vertex.  Under $k(T)\le4/3$, Lemma~\ref{lem:angles} makes the
angle right and the edge a long edge of a BCC tetrahedron.
\end{proof}

\begin{corollary}\label{seam:finite}
Suppose that, with finitely many exceptions, the tiles have
$k(T)\le1603/1200$ and all their dihedral angles acute.
Then all but finitely many tiles meet every other tile face-to-face.
\end{corollary}
\begin{proof}
Let $\mathcal B_0$ consist of the exceptional tiles and form
$\mathcal B_{i+1}$ by adjoining every tile meeting a tile of
$\mathcal B_i$, even at just one point.  These families are finite by
local finiteness and compactness of the tiles.  Each vertex of a tile
outside $\mathcal B_1$ is a vertex of every tile containing it by
Theorem~\ref{thm:auto}.  At a face of a tile outside $\mathcal B_3$,
the opposite faces in the interpolation argument belong to tiles
outside $\mathcal B_2$.  Even after exchanging the roles of $G$ and $J$
all faces under consideration belong to tiles outside $\mathcal B_1$.
Thus the same argument proves whole-face pairing there.  Finally,
for any edge of a tile outside $\mathcal B_4$, all tiles containing
that edge lie outside $\mathcal B_3$.  The transverse circle argument
applies, proving the assertion outside $\mathcal B_4$.
\end{proof}

\section{The obstruction outside compact sets}\label{sec:exterior}

We now pass from complete stars to a tiling with a finite set of
defects. We first give the estimate for a nonacute angle and record
a perturbation bound for Section~\ref{sec:stability} and
Appendix~\ref{sec:subdivision}. The obstruction itself will use the
direct estimate \eqref{star:wide-sum}.

\subsection{A common shift of the squared lengths}

Fix \(0\le\eta\le9/1603\) and put \(q_0=3-\eta\).
For a tile of squared edge ratio at most \(4/q_0\), normalize its
longest edge to \(2\). Thus its squared lengths are in \([q_0,4]\).
In the notation of Section~\ref{sec:geometry},
\begin{equation}\label{ext:cost}
 \frac{4-a}{2}+(4-d)+
    0.41\sum_{x=b,c,p,q}(x-q_0) \ \le\ G+2\eta .
\end{equation}
Indeed \((b-c)^2\le(1+\eta)((b-q_0)+(c-q_0))\), and likewise
for \(p,q\). The coefficient left after estimating the product in
\(G\) is at least \(1/2-(1+\eta)/(4q_0)>0.41\).

\begin{lemma}\label{lem:extent}
Suppose the angle at \(AB\) is nonacute. Then
\(a\ge4-4\eta\), \(d\ge4-2\eta\) and
\[
 b+c,\ p+q\le 6+2\eta,\qquad
 b+c+p+q\le12+4(1-\sqrt{1-\eta})^2 .
\]
In particular each of \(b,c,p,q\) is at most \(3+3\eta\).
All these bounds are attained individually.
\end{lemma}

\begin{proof}
Put \(u=b+c-2q_0\) and \(v=p+q-2q_0\). Then
\(|b-c|\le u\) and \(|p-q|\le v\). In view of \(G\le0\),
\begin{equation}\label{ext:pairs}
             (4-a)+2(4-d)+u+v-uv/a\le4\eta .
\end{equation}
Both \(u\) and \(v\) lie in \([0,2(1+\eta)]\subset[0,a]\).
Thus \(u+v-uv/a\ge\max(u,v)\), giving all but the sum bound.
In fact \eqref{ext:pairs} characterizes the possible pair excesses
at fixed \(a,d\) in the box, with \(0\le u,v\le a\).
For sufficiency take \(b=q_0+u\), \(p=q_0+v\), \(c=q=q_0\).
Here \(u,v\le4\eta\), so these squares remain in the box and
Lemma~\ref{lem:enlarged} gives a tetrahedron. Now the product
in \(G\) is exactly \(uv\). This characterization concerns the
whole box. To retain the normalization that the longest edge has
length \(2\), impose \(\max(a,d)=4\), since each lateral square is
at most \(3+3\eta<4\).

To bound \(w=u+v\), use \(uv/a\le4\) to see that
\(uv/a-uv/4\le 4-a\). Hence
\[
               w-w^2/16\le w-uv/4\le4\eta .
\]
Since \(w\le8\eta<8\), we have \(w\le8(1-\sqrt{1-\eta})\).
Adding \(4q_0\) proves the claim.

For equality in the sum take \(a=d=4\) and
\(u=v=4(1-\sqrt{1-\eta})\) in the construction above.
For equality in a pair bound or a single lateral bound take
\(a=d=4\), \(u=4\eta\), \(v=0\), or permute the vertices.
For the bounds on \(a,d\) take \(u=v=0\) and either
\((a,d)=(4-4\eta,4)\) or \((4,4-2\eta)\). All these examples
have a right angle at \(AB\).
\end{proof}

\begin{lemma}\label{lem:shift}
The tile has volume at least \(\operatorname{diam}(T)^3/20\). Replace
every normalized squared length \(x\) by \(x'=(x+4\eta)/(1+\eta)\).
The new lengths are in the standard squared-length box \([3,4]^6\).
For corresponding dihedral angles in degrees,
\begin{equation}\label{ext:perturb}
  -40\eta\le\theta'-\theta\le25\eta,\qquad
          0\le\log x'-\log x\le0.34\eta .
\end{equation}
\end{lemma}

\begin{proof}
The endpoints map to \(3,4\). For the logarithms use
\[
  0\le\log(x'/x)\le x'/x-1
        =\frac{\eta(4-x)}{x(1+\eta)}\le 0.34\eta .
\]
Write \(s=4\eta\), and use a subscript \(s\) for the quantities
after adding \(s\) to every square, before dividing by \(1+\eta\).
The final division has no effect on angles. Put \(D=2\sqrt{RU}\)
and \(c_*=G/D\). Both \(R,U\) belong to \([1.994,3.252]\).
For example \(R\ge\min(b,c)-a/4\) by \(|b-c|\le 2a\).
By \eqref{ext:cost} and Lemma~\ref{lem:wide}, applied after
rescaling the shortest edge to one,
\[
      -.003\le c_*\le .54,
      \qquad q_0 RU(1-c_*^2)>8 .
\]
Here \(4/q_0\le1603/1200\). This proves the volume estimate by
\eqref{geo:gram}, and the shifted cosine belongs to the same
interval by Lemma~\ref{lem:angles}.

The common shift gives especially simple differences,
\begin{align*}
 R_s-R &= s\left(\frac34+\frac{(b-c)^2}{4a(a+s)}\right),\\
 G_s-G &= s\left(\frac12+\frac{(b-c)(p-q)}{2a(a+s)}\right).
\end{align*}
Consequently \(0\le R_s-R,U_s-U\le.78s\) and
\(.44s\le G_s-G\le.557s\).
The quotient \((R+U)/\sqrt{RU}\) is at most \(2.064\), by taking
the largest possible ratio of the two radii squared. Comparing
\((R+.78s)(U+.78s)\) with \((\sqrt{RU}+.81s)^2\) gives
\(0\le D_s-D\le1.62s\). Write \(c_s=G_s/D_s\). Then
\[
        (c_s-c_*)D_s=G_s-G-c_*(D_s-D)\le .563s.
\]
For the reverse estimate, if \(c_*\le.49\) then
\((c_*-c_s)D_s\le(.49\cdot1.62-.44)s\) and \(D_s\ge3.988\).
If \(c_*>.49\), use
\[
  1.032D-G\ \ge\ R+U-G
  =d-\frac{(b-c-p+q)^2}{4a}
  \ \ge\ q_0-\frac{(1+\eta)^2}{q_0}>2.65 .
\]
It follows that \(D_s\ge D>4.88\), and
\((c_*-c_s)D_s\le(.54\cdot1.62-.44)s\).
Thus \(c_*-c_s\le.09s\) in both cases. Both angles and all angles
between them have sine greater than \(.84\). Applying the mean
value theorem with the conversion factor \(180/\pi\) and substituting
\(s=4\eta\) gives the claimed bounds.
\end{proof}

\subsection{Discarding finitely many tiles}

\begin{proposition}\label{prop:exterior-four}
Suppose \(0\le\eta\le9/1603\). If, apart from finitely many
exceptions, each tile has \(k(T)\le4/(3-\eta)\) and meets every
other tile face-to-face, there are four-valent edges with their
entire fans disjoint from any prescribed compact set.
\end{proposition}

\begin{proof}
Suppose this fails for a compact set \(K\). Include in the
exceptional family \(\mathcal B\) all tiles meeting \(K\) and all
tiles meeting those tiles. This still gives a finite family.
Write \(\mathcal B^+\) for the family enlarged again by adding
every tile meeting a member of \(\mathcal B\), and similarly for
further enlargements. Outside \(\mathcal B^+\) we can classify
the central link, and outside \(\mathcal B^{++}\) we can also
recover all neighbouring marks. All incidence data refer to the
original tiling.

At any vertex of a tile outside \(\mathcal B^+\), the entire star
consists of nonexceptional tiles. Its link is a sphere, and every
incident edge has its entire fan disjoint from \(K\).
The angles in each fan lie in \((57.34^\circ,91^\circ)\) by
Lemmas~\ref{lem:wide} and~\ref{lem:enlarged}. The valence must be five or six, since the
sum is \(360^\circ\) and valence four was excluded. Thus the link
satisfies the conclusions of Proposition~\ref{prop:links}.
At the vertices of a tile outside \(\mathcal B^{++}\) the same
holds also for every neighbouring link. Indeed, a tile joining the
two vertices lies outside \(\mathcal B^+\). Thus all the required
marks are defined.

Retain the collection \(\mathcal C=\mathcal T\setminus\mathcal B^{++}\).
It has infinitely many vertices, since finitely many vertices and
the discarded tiles would be contained in a bounded set. Use
\eqref{flow:split} on every retained tile with
\((\widehat q,\widehat p)\) from \eqref{star:wide}. Even at a partially retained fan, use its original
cyclic order and valence \(n_{vu}\) in both orientations of the
edge. The two transfers still cancel on each retained tile.
The data are uniformly bounded and the sum on each
retained tile is nonnegative. Let \(X\) consist of vertices of
retained tiles that also lie in a discarded tile. This is a finite
set by local finiteness. At every remaining vertex the full star
was retained, so \eqref{star:wide-sum} gives the negative vertex sum
with \(\varepsilon=14000\). There are at most \(26\) incident cells.
Lemma~\ref{lem:shift} supplies the volume bound.
Proposition~\ref{prop:flow} gives the contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Suppose that, with finitely many exceptions, all tiles have
\(k(T)\le4/(3-\eta)\) and all dihedral angles acute.
Corollary~\ref{seam:finite} gives the contact hypothesis of
Proposition~\ref{prop:exterior-four}, possibly with further
exceptions. Let \(K'\) be the compact union of both finite families.
Choose a four-valent edge whose entire fan misses \(K'\).
Four acute angles
cannot add up to \(360^\circ\).

There are therefore infinitely many tiles of the asserted kinds,
and only finitely many can meet a given compact set.
In the nonacute case take the edge at that angle as the axis
and apply Lemma~\ref{lem:extent}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Theorem~\ref{thm:gap} with \(\eta=0\). The only remaining
shape under the ratio bound at a nonacute angle is a BCC tetrahedron.
Proposition~\ref{prop:model} attains the infimum. In the face-to-face
case Corollary~\ref{cor:flow} supplies a four-valent edge, and
Proposition~\ref{prop:four} then determines the whole tiling.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Take a closed ball containing every exceptional tile and every
tile meeting one. Any tile whose interior meets the open exterior
has six complete edge fans of tiles satisfying both hypotheses
of Remark~\ref{four:local}. By Proposition~\ref{prop:exterior-four}
with \(\eta=0\), one such tile has a four-valent edge.

These exterior tiles form a face-connected family. Indeed connect
two chosen interior points by a polygonal arc in the open exterior.
A sufficiently small perturbation stays in the exterior, avoids
edges and vertices and crosses faces transversely, since only finitely
many tiles meet a compact neighbourhood of the arc. Along such a
chain the local argument of Section~\ref{four:section} propagates
the pair of opposite four-valent edges. Place a similar copy
of the model so that one of its cells coincides with the first tile.
By \eqref{four:move} every exterior tile is a cell of this copy.
Conversely any model cell with interior meeting the exterior contains
there an interior point of an original tile, since the original
boundaries have empty interior in a locally finite union. The two
model cells containing that point in their interiors coincide.
Local finiteness on both sides leaves only finitely many discrepancies.
\end{proof}

\section{Stability of the face-to-face tiling}\label{sec:stability}

\subsection{A finite collection of fans}

\begin{lemma}\label{lem:stable}
There is an \(\eta_*\in(0,1/20000]\) with the following property.
Suppose a face-to-face tiling satisfies \(k(T)\le4/(3-\eta_*)\)
for every tile. In any tile with a four-valent edge, the opposite
edge is four-valent and the other four edges have valence six.
\end{lemma}

\begin{proof}
If this fails, take a sequence of counterexamples with
\(\eta\downarrow0\). Retain a violating tile \(PQWT\) with
four-valent edge \(PQ\) and all tiles incident to any of its six
edges. Each fan has between four and six sectors, by the bounds
in the proof of Proposition~\ref{prop:exterior-four}. Each fan thus
adds at most four vertices to the chosen four. Pass to a subsequence
with fixed incidences and cyclic orders on at most \(28\) labels.

Normalize \(PQ^2=4\). Every retained tile shares an edge with
\(PQWT\), so even the crude bound \(k(T)\le2\) puts all the
squares in \([1,16]\). Pass to a convergent subsequence of the
finite lists of squares. In the limit each tile can be scaled into
the box \([3,4]^6\), hence is nondegenerate by
Lemma~\ref{lem:angles}. The angle sums on the six fans are preserved
by continuity, and every shared edge still has one length.
The argument of Remark~\ref{four:local} now applies to these
numerical data with the fixed incidences. It gives precisely the
valences that failed in the sequence. This argument needs no
embedding of the limiting collection.
\end{proof}

The metric estimate we need is independent of the preceding
compactness argument. It also provides the starting point for
the explicit radius in Appendix~\ref{sec:four-radius}.

\begin{lemma}\label{lem:fourmetric}
Let \(0\le\eta\le1/20000\). Suppose that the four tiles of a
complete four-sector fan satisfy \(k(T)\le4/(3-\eta)\). In each
tile separately, normalize the longest edge to \(2\) and use the
fan axis as \(AB\) in \eqref{geo:parameters}. Then
\(C_{AB}\le 2.1\eta\) and
\begin{equation}\label{stable:four-closeness}
 \max\{|a-4|,|d-4|,|b-3|,|c-3|,|p-3|,|q-3|\}\le40\eta .
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:shift} and the upper bound of
Lemma~\ref{lem:angles} every dihedral angle is at most
\(90+40\eta\) degrees. At the fan axis the other
three sectors therefore give the lower bound \(90-120\eta\) degrees.
Hence the cosine is at most \(120\pi\eta/180<2.1\eta\) for
\(\eta>0\), and it is zero for \(\eta=0\).
In the notation of \eqref{geo:parameters}, \(G\le14\eta\)
because \(R,U\le3.252\). By \eqref{ext:cost} the two axial and
opposite squares are at least \(4-32\eta\) and \(4-16\eta\),
and the other squares are at most \(3-\eta+16\eta/.41\).
All six squares lie between \(3-\eta\) and \(4\), proving the claim.
\end{proof}

\subsection{Transport across faces}

\begin{proof}[Proof of Theorem~\ref{thm:stable}]
Use first any constant \(\eta_*\) supplied by Lemma~\ref{lem:stable},
and take \(0\le\eta\le\eta_*\). The explicit choice
\(\eta_*=10^{-6}\) is justified in Appendix~\ref{sec:four-radius}.
Proposition~\ref{prop:exterior-four} provides a four-valent edge.
Lemma~\ref{lem:stable} propagates across every face, since each face
now has a four-valent edge. Face connectivity shows that every tile
has two opposite edges of valence four and four edges of valence six.
Call these edges of types \(4\) and \(6\). The model has this same
labelling, by its angles and the fact that long edges are shared
only with long edges.

Identify one model tile with a tile of the given tiling by a
type-preserving bijection of their vertices. Across a triangular
face this bijection extends uniquely to the neighbouring tiles,
sending the new vertex to the new vertex. It still preserves types,
as opposite edges have the same type. Transport around any edge
returns the original bijection. Indeed, list the successive vertices
off the edge in the two fans as \(u_i\) and \(v_i\), indexed modulo
their common valence \(n\), with the initial bijection matching
indices \(0,1\). Crossing the face containing the edge and \(u_{i+1}\)
forces \(u_{i+2}\mapsto v_{i+2}\). After \(n\) crossings we recover
the initial bijection.

For completeness, in either tiling consider the dual complex
consisting of the tile centres, the paths joining them through face
centres, and the disks bounded by the cycles around edges. Use
barycentres throughout and cone each cycle to the corresponding
edge midpoint. This is the full subcomplex of the barycentric
subdivision obtained by omitting the original vertices. It is a
deformation retract of space minus those vertices. In each subdivided
simplex set the barycentric coordinate of the omitted vertex, if
present, to zero and renormalize the others. Straight-line
interpolation gives the retraction. The punctured space is simply
connected. A loop can be approximated within it by a homotopic
polygonal loop, which can be coned to a generic point in a ball
containing the loop, avoiding the finitely many punctures in that
ball. For each segment and each puncture the forbidden cone points
lie in their affine span, a proper affine subspace. Local finiteness
places the loop and its retracted filling in a finite subcomplex.
The van Kampen theorem applied to the graph with the
edge disks attached now shows that closed walks are generated,
up to backtracking and conjugation, by the edge cycles.

Transport is therefore independent of the path. All tiles at one
vertex are connected across faces containing that vertex, by the
spherical link. Consequently the transported identifications agree
on vertices. Applying the same construction in reverse gives an
inverse, hence a simplicial isomorphism. Extending affinely on the
tiles gives a homeomorphism by local finiteness.

\smallskip\noindent
\emph{Metric estimate.}
Normalize the longest edge of each image tile to \(2\) for this
calculation only. Its type \(4\) edges correspond to the long
edges of the model, so Lemma~\ref{lem:fourmetric} gives
\eqref{stable:four-closeness} for the six corresponding squares.

Write a vector in the form \(\sum_{i=0}^3 z_iV_i\), where
\(V_i\) are the four model vertices in the order of
\eqref{eq:model} and \(\sum_i z_i=0\). Its squared norm is
\[
 Q(z)=-\sum_{i<j}z_iz_j|V_i-V_j|^2
     =\tfrac32\sum_i z_i^2-z_0z_1-z_2z_3\ge\sum_i z_i^2 .
\]
For the normalized image vertices the same distance formula gives
\(Q'(z)\), the squared norm of the image under the linear part.
Consequently
\[
 |Q'(z)-Q(z)|\le40\eta\sum_{i<j}|z_iz_j|
             \le60\eta\sum_i z_i^2\le60\eta Q(z).
\]
Taking square roots and dividing the two extreme bounds proves the
assertion. The final quotient is independent of the normalization.
\end{proof}

\subsection{Why the estimate is local}

\begin{proposition}\label{prop:scales}
For every \(k_0>4/3\) there are face-to-face tilings with all
\(k(T)<k_0\) and tile diameters tending to infinity at infinity.
There are also such tilings with tile diameters tending to zero.
\end{proposition}

\begin{proof}
At the vertices of the model prescribe the map
\[
 F(x)=s(x)x,\qquad s(x)=(1+|x|^2)^{\alpha/2},
\]
and extend by affine interpolation on each tile, obtaining \(P\).
Take \(0<t=|\alpha|<1/20\). On a model tile with vertex \(v\)
write \(s_v=s(v)\). Since \(|\nabla\log s|\le t/2\) and the diameter
is two, \(e^{-t}\le s/s_v\le e^t\). Also
\(\|DF-sI\|\le ts\), so
\(\|DF-s_vI\|\le(e^t-1+te^t)s_v\le3ts_v\).
Integrating along the three edges from \(v\) bounds the error of
\(DP-s_vI\) on each edge vector by \(3ts_v\) times its length.
Their squared lengths sum to \(10\). A unit vector is a linear
combination of those edges with squared coefficients summing to at
most one, by the bound for \(Q\) above. Cauchy--Schwarz gives
\[
                   \|DP-s_vI\|\le3\sqrt{10}\,ts_v<10ts_v .
\]

Along any nontrivial segment, the projection of \(P\) on the direction
of travel is strictly increasing, piece by piece. Hence \(P\) is
injective. For large \(|x|\) all vertices \(w\) of its tile satisfy
\(w\cdot x\ge |x|^2-2|x|\). By affine interpolation,
\[
  P(x)\cdot x\ \ge\
    (1+(|x|+2)^2)^{-t/2} (|x|^2-2|x|).
\]
This proves properness. For any \(y\), choose \(R\) so large that
\((P(x)-y)\cdot x>0\) on \(|x|=R\). If \(y\) were omitted, the
map \(x\mapsto -R(P(x)-y)/|P(x)-y|\) from the closed ball to itself
would have no fixed point, contrary to Brouwer's theorem.
Thus \(P\) is a homeomorphism. Its images of the model cells form a
locally finite face-to-face tiling with squared ratios at most
\[
                 \frac43\left(\frac{1+10t}{1-10t}\right)^2 .
\]
Choose \(t\) sufficiently small. As image points escape to infinity
so do their preimages, since \(P\) maps compact balls to bounded
sets. The source vertices are within two of the corresponding
preimages. The image diameter lies between \(2(1-10t)s_v\) and
\(2(1+10t)s_v\), so the two signs of \(\alpha\) give the two
asserted limits.
\end{proof}

\section{Counting exceptional tiles on dilated balls}\label{sec:density}

In the proof of Proposition~\ref{prop:flow} only finitely many
vertices were exempt from the negative bound. We now allow infinitely
many exceptions and estimate how many of them have to occur. The
difficulty is that a single exceptional vertex could in principle
affect many neighbours. We show that at most fourteen of the
neighbours relevant to the argument can occur. The volume estimate
then lets us count at two radii arbitrarily close in ratio, with
constants independent of that ratio.

\begin{proposition}\label{prop:density}
Fix a centre $o$ and write $B_t=\overline B(o,t)$. Count the
valence of an edge by the number of tiles having both its endpoints
as vertices. Call a tile exceptional if any of the following holds.
\begin{enumerate}
\item Its squared edge ratio exceeds $1603/1200$.
\item It fails to meet some other tile face-to-face.
\item It has a dihedral angle of at least $90^\circ$ at an edge of
valence four.
\end{enumerate}
Let $D(t)$ count
exceptional tiles meeting $B_t$, let $N(t)$ count all tiles meeting
$B_t$, and let $V(t)$ count distinct tile vertices in $B_t$.
For every $\lambda>1$,
\[
 \liminf_{r\to\infty}\frac{D(\lambda r)}{V(r)}
 \ \ge\ \frac{1}{109\,260},
 \qquad
 \liminf_{r\to\infty}\frac{D(\lambda r)}{N(r)}
 \ \ge\ \frac{1}{710\,197}.
\]
For a face-to-face tiling by acute tetrahedra, $D$ counts precisely
the tiles with $k>1603/1200$ meeting the indicated ball.
For a face-to-face tiling with $k\le1603/1200$ throughout, it
counts precisely those tiles having a nonacute angle at a
four-valent edge.
\end{proposition}

\begin{proof}
Call the other tiles good.  Let $X$ be the set of vertices of
exceptional tiles.  Let $Y$ consist of vertices outside $X$ which
share a good tile with some vertex of $X$.  All remaining vertices
will be called ordinary.

Every vertex $y$ outside $X$ has a complete star of good tiles.
Indeed it is a vertex of a good tile, so every tile containing $y$
meets that tile face-to-face and must also have $y$ as a vertex.
In a fan at such a vertex every incident tile is good and the
angles belong to $(57.34^\circ,91^\circ)$. Thus there are at least
four and at most six sectors. If there were four, each angle would
be acute by the third test, contradicting the full turn. Hence all
valences are five or six. The single-vertex assertion of
Proposition~\ref{prop:links} applies, so the link has
$20+2j_y\le26$ faces. This uses no information about links at
nearby vertices. At an ordinary vertex the same assertion applies
to every neighbour, since no neighbour belongs to $X$.

Retain only tiles with an ordinary vertex.  No retained tile has a
vertex in $X$.  Every vertex used in either word for an edge with
an ordinary endpoint lies in a tile through that endpoint, so its
mark is defined.  For $y\in Y$ choose a good tile joining it to $x\in X$.
All five or six tiles on $xy$ are good and none is retained, so
at most $21$ retained tiles contain $y$.  Give the retained tiles
the charges \eqref{flow:split}, using the original stars and
zero transfers on
edges without an ordinary endpoint. Every retained tile has all
four endpoint marks, and every edge through an ordinary vertex
keeps its full fan. Thus the two directed transfers cancel on each
tile and are recovered at the ordinary vertices. By
\eqref{star:tet}, \eqref{star:wide-sum} and the calculation in
Corollary~\ref{cor:flow}, the tile sums are nonnegative, the ordinary
vertex sums are at most $-14000$, and the charges are bounded in
absolute value by $1\,300\,000$.

Take $r>0$, put $R=(1+\lambda)r/2$ and let $y_R=|Y\cap B_R|$.
Set $\tau=(\lambda-1)/(\lambda+1)$, so $r=(1-\tau)R$ and $\lambda r=(1+\tau)R$.  We claim that
\begin{equation}\label{density:halo}
 y_R\le56D(\lambda r)+60\kappa_3(1+1/\tau)^3 .
\end{equation}
Fix $x\in X$ and let $T$ be the number of good tiles having $x$
as a vertex. Let $m$ count the distinct vertices of $Y$ joined to
$x$ in these tiles. Each of the $m$ edges has a complete fan of
five or six good tiles at its other endpoint. Let $z$ of them
have valence six. Counting the three edges of each tile at $x$ gives
$5m+z\le3T$.

The $T$ spherical triangles at $x$ have disjoint interiors.
Write $\Sigma$ for the sum of their angles in degrees. By spherical
excess, $\Sigma\le180T+720$. Mark only the $z$ six-valent edges
just counted. Each contributes $72$ to the difference between the
sum of the weighted expressions in Lemma~\ref{lem:weights} and
$\Sigma-216T$, since its six angles sum to $360$. Thus
\[
 \Sigma-216T+72z\ge-14T+90z,\qquad
 22T+18z\le720.
\]
In particular $T\le32$. Using the full turns of the $m$ fans and
a lower bound of $57$ for every remaining angle gives
\[
 360m+57(3T-5m-z)\le\Sigma,\qquad
 75m\le720+9T+57z .
\]

We claim that $T\ge2m+1$ when $T>0$. On a small sphere
about $x$, the good tiles incident at $x$ cut out an embedded
simplicial complex. A direction shared by two of its triangles
gives a common initial segment in the corresponding tiles, so their
face-to-face contact gives a whole common side or a common corner.
An exceptional tile with vertex $x$ occupies positive area outside
this complex. Take a component under adjacency across
sides, with $t$ triangles, $e$ shared sides and $b$ boundary sides.
It has a boundary side, as one sees by following a generic arc
from a triangle interior into the omitted region. Each vertex meets
an even number of boundary sides by counting the two sides through
it in each incident triangle. The boundary graph is simple since
a side is the unique shorter arc between its endpoints. Thus $b\ge3$
and $2e+3\le3t$.

Let $m'$ of the $m$ complete fans lie in this component. Over
$\mathbb F_2$ consider the space of subsets of shared sides with
even degree at each triangle, viewing a shared side as an edge of
the dual graph. This connected graph has cycle space of dimension
$e-t+1$. Each complete fan gives a cycle. They are independent,
since a vanishing sum would select the same endpoint status at
both ends of every shared side. Neither endpoint of a boundary
side is selected, since these fans are complete. Connectivity
of the component's one-skeleton then forces all vertices to be
unselected. Hence $m'\le e-t+1$ and $2m'+1\le t$. Summing proves
the claim.

If $m\ge15$, then $31\le T\le32$ and $22T+18z\le720$ gives $z\le2$.
But $75m\le720+9\cdot32+57\cdot2=1122<75\cdot15$.
Thus each vertex of $X\cap B_{\lambda r}$ accounts for at most
fourteen vertices of $Y$, giving at most $56D(\lambda r)$ in all.

If $y\in Y\cap B_R$ is joined instead to $x$ outside $B_{\lambda r}$,
a good tile containing the pair has diameter greater than $\tau R$.
Contract each of these tiles about one such $y$ to diameter $\tau R$.
Their copies have disjoint interiors in $B_{\lambda r}$ and volume
at least $(\tau R)^3/20$ each.  There are at most
$20\kappa_3(1+1/\tau)^3$ such tiles, with at most three vertices
in $B_R$ apiece.  This proves \eqref{density:halo}.

The key is to keep the cutoff positive even on the inner part
of $Y$ and charge these vertices separately. For all vertices
outside $X$ put
\[
 f(v)=\min\left\{1,\frac{(R-\|v-o\|)_+}{\tau R}\right\},\qquad
 F=\sum_{v\notin X}f(v)^3,\qquad G=\sum_{v\in Y} f(v)^3 .
\]
Thus $F\ge V(r)-4D(\lambda r)$ and $G\le y_R$. Write
$\varepsilon=14000$ and $B=1\,300\,000$. Since the sum of the retained
charges at each vertex of $Y$ is at most $21B$ (zero for an empty star),
\[
 \varepsilon F-(\varepsilon+21B)G
 \le -\sum_T\sum_{v\in V_T} b_{Tv}f(v)^3 ,
\]
where $T$ ranges over retained tiles. The estimate in the proof of
Proposition~\ref{prop:flow}, with parameter $h>0$ in place of $a$,
bounds the right side by
\[
 \frac{4B}{h^2}\sum_T\omega_T^3+52BhF.
\]
Indeed every vertex contributing to $F$ belongs to at most $26$
retained tiles. For each tile with positive oscillation choose a
vertex in $B_R$ and contract the tile about it to diameter
$\min(d_T,R)$. The copies lie in $B_{2R}$, and
$\omega_T\le\min(d_T,R)/(\tau R)$. Hence
$\sum_T\omega_T^3\le160\kappa_3/\tau^3$.

Fix $0<h<\varepsilon/(52B)$. Combining these estimates with
\eqref{density:halo} gives
\[
 V(r)\le\left(4+
 \frac{56(\varepsilon+21B)}{\varepsilon-52Bh}\right)D(\lambda r)
 +O_{\lambda,h}(1).
\]
Since $V(r)\to\infty$, division by $V(r)$ and then passage to
$h\downarrow0$ prove the first inequality.

To compare tile counts, fix $1<\mu<\lambda$. Every good tile meeting
$B_r$ with diameter at most $(\mu-1)r$ has four vertices in $B_{\mu r}$.
Each vertex contributes at most $26$ incidences, except for the
vertices in $X$, which contribute at most $32$ each. There are at most
$4D(\lambda r)$ such exceptional vertices in $B_{\mu r}$. The larger
good tiles meeting $B_r$ number at most $20\kappa_3(\mu/(\mu-1))^3$,
by contraction to diameter $(\mu-1)r$ about points in $B_r$.
Consequently
\[
 N(r)\le 7D(\lambda r)+\tfrac{13}2 V(\mu r)+O_\mu(1).
\]
Apply the first inequality with dilation $\lambda/\mu$ at radius
$\mu r$. Since $7+(13/2)\cdot109\,260=710\,197$, the second
inequality follows.
\end{proof}

\begin{corollary}\label{cor:logdensity}
For each fixed centre $o$ and each $b>0$ there is a measurable
set of radii $E\subset [1,\infty)$ with $\int_E dr/r\le b$ such that both lower bounds in
Proposition~\ref{prop:density} hold with $\lambda=1$ when the lower
limits are taken over $r\notin E$.
\end{corollary}

\begin{proof}
The counting functions are nondecreasing and hence Borel measurable.
Put
\[
 M(r)=\max\left\{\frac{V(r)}{109\,260},
                       \frac{N(r)}{710\,197}\right\}.
\]
For every $\rho>0$ there is a constant $C_\rho$ such that
\begin{equation}\label{density:uniform}
 M(r)\le(1+\rho)D((1+t)r)+C_\rho t^{-3}
 \qquad(0<t\le1).
\end{equation}
Indeed, first choose $h$ small enough in the preceding proof.
For the vertex estimate take $\lambda=1+t$. For the tile estimate
also take $\mu=1+t/2$ and use the vertex estimate at radius $\mu r$
with dilation $\lambda/\mu$. In both applications $\tau\ge t/7$,
and each additive error is bounded by a constant times $t^{-3}$.

Fix $0<\xi<1$ and choose $\rho>0$ and $q>1$ so that
$(1+\rho)(1-\xi)q<1$. Consider a radius $s\ge1$ satisfying
\[
 q^j\le M(s)<q^{j+1},\qquad D(s)<(1-\xi)M(s).
\]
For $j$ sufficiently large, apply \eqref{density:uniform} at
$r=s/(1+q^{-j/4})$ with $t=q^{-j/4}$. Then
\[
 M(r)<(1+\rho)(1-\xi)q^{j+1}+C_\rho q^{3j/4}<q^j .
\]
Since $M$ is nondecreasing, $r\le s_j\le s$ for
$s_j=\inf\{u>0:M(u)\ge q^j\}$. These infima are finite and positive
for large $j$ by local finiteness and $M(u)\to\infty$. All such $s$ at level $j$
belong to $[s_j,(1+q^{-j/4})s_j]$. Their logarithmic measures
are summable over large $j$, since $\log(1+q^{-j/4})\le q^{-j/4}$.
The remaining radii are bounded,
since $M(s)\to\infty$. Hence the set with $D(s)<(1-\xi)M(s)$
has finite logarithmic measure. For $\xi=1/n$, $n\ge2$, take a
tail of this set of logarithmic measure at most $b\,2^{-n}$ and let
$E$ be the union of these tails. Its complement is unbounded since
$[1,\infty)$ has infinite logarithmic measure. This gives the two
lower limits.
\end{proof}

\begin{corollary}\label{cor:edge-density}
In a face-to-face tiling with $k(T)\le1603/1200$ throughout, let
$Q(s)$ count the distinct four-valent edges contained in $B_s$,
each counted once. For every $\lambda>1$,
\[
 \liminf_{r\to\infty}\frac{Q(\lambda r)}{V(r)}
 \ge\frac{1}{437\,040},\qquad
 \liminf_{r\to\infty}\frac{Q(\lambda r)}{N(r)}
 \ge\frac{1}{2\,840\,788}.
\]
Both statements hold for $\lambda=1$ off a set of arbitrarily
small logarithmic measure as in Corollary~\ref{cor:logdensity}.
\end{corollary}

\begin{proof}
For $r,s>0$ we have
\[
 D(r)\le4Q(r+s)+20\kappa_3\bigl((r+s)/s\bigr)^3 .
\]
Indeed the exceptional tiles of diameter at most $s$ meeting $B_r$
are contained in $B_{r+s}$. Each has a four-valent edge and at most
four tiles choose any given edge. Contracting the larger tiles to
diameter $s$ about points in $B_r$ gives the second term by the
volume bound of Lemma~\ref{lem:shift}. Apply \eqref{density:uniform}
with $t/2$ in place of $t$, then this estimate at radius $(1+t/2)r$
with $s=tr/2$. This gives \eqref{density:uniform} with $4Q$ in
place of $D$ and a new $C_\rho$. For fixed $0<t\le1$, divide by
$M(r)$, let $r\to\infty$ and then let $\rho\downarrow0$. Monotonicity
handles larger dilations. The same level argument gives the
same-radius assertion.
\end{proof}

\section{Verification and formal proofs}\label{sec:verification}

The numerical certificates, verification programs and Lean sources
for this version are in the public supplement
\begin{center}
\small\url{https://github.com/LanyaLight/tetrahedral-tilings/tree/v1.0.0}
\end{center}
The root file \texttt{SHA256SUMS} identifies the individual files.
The search in Section~\ref{star:search} is unnecessary for verification.
One can start from the integer witnesses and check their implications
without choosing a tolerance for an optimization problem.

\subsection{Locating a face inequality}

Both input files are in \texttt{certificates/tiling36/}.
The first, \texttt{chainend36.json}, specifies the common weights.
The second, \texttt{stars36.jsonl.gz}, is a compressed list of
integer records, one per line. Table~\ref{tab:slots} locates the
signed corrections for all the faces of each star.
\begin{table}[htbp]
\caption{From lines of \texttt{stars36.jsonl.gz} to signed
corrections in \texttt{Lean/P01/}.}
\label{tab:slots}
\centering\small
\begin{tabular}{@{}c@{\qquad}l@{\qquad}r@{\qquad}r@{}}
\toprule
Class $j_v$ & File & Lines in the list & Faces per record\\
\midrule
0 & \texttt{StarBridgeWideIco.lean} & 1--1070 & 20\\
2 & \texttt{StarBridgeWideTwo.lean} & 1071--2871 & 24\\
3 & \texttt{StarBridgeWideThree.lean} & 2872--4945 & 26\\
\bottomrule
\end{tabular}
\end{table}

Decode each $24$-bit slot by subtracting $2^{23}$.
The internal order of the faces can differ from file order.
The companion \path{certificates/tiling36/faces.csv} lists the line,
class, record, face, ordered vertices, slot and $\sigma_f$ for
every row. Only the line number starts at one. The totals in
\texttt{fast/totals.json} alone would lose the individual targets.

\begin{samepage}
From the root of the supplement run
\begin{center}
\begin{tabular}{@{}l@{}}
\texttt{python -I -B -X utf8 papers/P01/inspect\_star.py}\\
\texttt{python -I -B -X utf8 papers/P01/check\_all.py}
\end{tabular}
\end{center}
\end{samepage}
The first command follows Section~\ref{star:example}, including the
$24$ face checks on both boxes. Its option \texttt{--index new.csv}
recreates the index. The second checks both boxes in full using only
the standard library of Python~3.10 or later.

\begin{table}[htbp]
\caption{Selected checks relative to \texttt{papers/P01/computation/}.
The last column specifies the option to \texttt{check\_all.py}.}
\label{tab:programs}
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Program & Check & Run\\
\midrule
\texttt{arcs/check.py} & The $15$ rows of Table~\ref{arc:table} & Default\\
\texttt{disks/check.py} & Boundary counts and cancellations & Default\\
\texttt{links/links.py} & Links, exceptional faces and orbits & Default\\
\texttt{coverage.py} & Exhaustion without overlap & Default\\
\texttt{bridge/roundtrip.py} & Face rows from the Lean tables & Default\\
\texttt{fast/targets.py} & Prescribed targets on both boxes & Default\\
\texttt{fast/portable.py} & Independent search for face bounds & \texttt{--rescan}\\
\texttt{stars/stars.py} & First-derivative test, Appendix~\ref{sec:subdivision} & \texttt{--cpp}\\
\bottomrule
\end{tabular}
\end{table}

For example, \texttt{coverage.py} forms the graph on eligible edges
of the link in which two edges are adjacent if they lie in a common
triangle. Deleting one vertex, or choosing it and deleting its closed
neighbourhood, counts all independent sets. The program constructs
the automorphisms by vertex backtracking, expands each supplied key
under them and tests disjointness and exhaustion. It also recomputes
the directed transfers and the residual coefficients.

The first seven programs in Table~\ref{tab:programs} use the
Python standard library.
The faster implementation \texttt{fast/fast.py} uses a C++ interval
checker. It produces the subdivisions counted in
Lemma~\ref{star:engine}. The Python program \texttt{fast/replay.py}
uses the cuts supplied by the C++ program and recomputes the
integer bounds. The program \texttt{fast/portable.py} chooses
its own cuts. Both Python checks use the same routines for corner
enclosures and the rational calculation of \texttt{second/atlas.py}
for second derivatives. The Python angle
enclosures use Euler's series for the arctangent. The derivation and
rounding bounds are in \texttt{fast/README.md}.

The default check, \texttt{fast/targets.py}, verifies \emph{each}
prescribed signed bound on $\mathcal Q_1$ before summing by star.
If the corrected
lower bound on $\mathcal Q_1$ is nonnegative, it also certifies
the original inequality on $\mathcal Q_0$. This happens for
$116\,458$ face rows. We retest the other $2090$ on $\mathcal Q_0$.
On that box we also check margins of $30$ and $500$ for the seven
exceptional rows and nine tile rows, respectively. The three
auxiliary bounds follow by inclusion. The direct test visits $27\,100$ nodes on
$\mathcal Q_0$ and $1\,100\,489$ on $\mathcal Q_1$. It checks the
$72$ corner bounds separately.

For \eqref{star:wide-sum} it would suffice to recover the stored
sum of the integer lower bounds in each record, or a larger sum.
All $4945$ comparisons pass. The option \texttt{--rescan} additionally
runs \texttt{fast/portable.py --faces}, which searches for bounds
without the prescribed corrections as stopping targets. On
$\mathcal Q_1$ it recovers the
stored lower bound in $118\,009$ cases and improves it by one in
the other $539$. The first-derivative test uses C++ and a different
subdivision. It can be omitted when checking both boxes by
interpolation.

\subsection{What the formal proof checks}

The library uses Lean~4.36.0 \cite{Lean} and Mathlib \cite{Mathlib},
with the dependency revision pinned in \texttt{lakefile.toml}.
We describe the inputs
to its main theorems to distinguish a computation in the kernel
from running a program compiled from Lean. In the namespace
\texttt{P01.Geometry}, the theorem \texttt{attained} constructs the
BCC example. The theorem \texttt{optimum\_from\_traces} gives the
least feasible ratio given a single numerical hypothesis. For every
one of the $118\,548$ indexed face rows on $\mathcal Q_0$ there
must exist a finite subdivision tree accepted by the integer
checker of Appendix~\ref{sec:subdivision}. The condition specifies
each coefficient and target in file order. It involves no unknown
tiling.

Lean proves that acceptance of a tree implies the inequality on the
whole real box. We ran the compiled Lean checker on the full stream
of $118\,567$ rows on $\mathcal Q_0$, including the $118\,548$ face
rows. The trace generator supplies cuts and integer sample points.
The checker evaluates the bounds itself and returns the row label,
coefficients and target for comparison with the input. As a separate
check, \texttt{bridge/export\_rows.py} evaluates the coefficient
functions of the compiled library. It compares the nine tile
rows, the $72$ signed corner rows and all $118\,548$ face rows,
including the signed corrections, with the interval programs' inputs.
These runs are external computations. In particular, the kernel proof does
not reduce the $118\,548$ tree evaluations. For the nine tile rows,
the seven exceptional inequalities and the angular tests of
Table~\ref{arc:table}, the library includes numerical proofs by
kernel reduction.

The reductions cover arbitrary locally finite tilings, including
the contact argument and the derivation of the turn sums. Lean
constructs the spherical links, classifies them, reads their marks
and matches the stars to the integer records. The library proves
the summation argument, the exterior and global rigidity statements,
and the quantitative stability theorem, including the passage from
local fans to the piecewise affine map. The two numerical routes
use the same face coefficients with box-dependent targets. Some
corrected targets are weaker, so inclusion of the boxes does not
recover every uncorrected row.

The exclusion of $L'_4$ on the enlarged box has a second proof
in Lean. Normalize the longest edge to $2$, put $\eta=9/1603$ and
apply the shift in Lemma~\ref{lem:shift}. The angular coefficients
in \eqref{link:exception} are nonnegative, so the upper bound
$25\eta$ suffices. The logarithmic coefficients sum to zero on
each face, allowing the log changes to be centred at $.17\eta$.
The total loss in the $28$ faces is at most
\[
  (25\cdot4200+.17\cdot156960)\,\frac9{1603}<740,
\]
less than the discrepancy $752$. Thus the seven kernel evaluations
on $\mathcal Q_0$ suffice here.

On the enlarged box Lean proves all $72$ signed corner
bounds. It uses a common upper bound of $5\,500\,000$ on each pure
second derivative in logarithmic coordinates and a single application
of the six-coordinate interpolation test to each row. The nine
adjusted tile inequalities follow by subdivision and comparison of
coefficients. Thus the remaining
numerical hypothesis for the gap, the local bound and the density
estimates, \texttt{P01.Flow.Wide.FaceTests}, consists of the $118\,548$ face inequalities with their
individual integer corrections on $\mathcal Q_1$. The theorem
\texttt{optimum\_wide} also gives the sharp ratio from this
hypothesis alone. The formal proofs include the arithmetic of all
$4945$ adjusted sums, the fourteen-neighbour bound and both estimates
for four-valent edges.

The library proves the interpolation estimate and the pure second
derivative identities. It also checks the passage from the $64$
indicator bounds to arbitrary signed integer coefficients, including
the indexing of the table. The interval estimates for the indicator
vectors themselves are checked externally.

A separate Lean development proves the optional reduction in
Appendix~\ref{sec:radial}. For a nonzero balanced three-angle row,
\texttt{P01.Radial.boundary} shows that every extremizer meets both
endpoints. The theorem \texttt{P01.Radial.Coeff.lower} reduces a
lower bound for any balanced row, including the zero row, to the
thirty ordered choices of two distinct coordinates. In file order,
\texttt{P01.Flow.Wide.rimTests\_iff} proves that the resulting
four-variable tests are equivalent to the enlarged-box face
inequalities, including their signed corrections. This gives the
alternative theorem \texttt{P01.Geometry.optimum\_rim}.

A small companion project in \texttt{papers/P01/fans/} reuses
the same cosine estimates. In \texttt{P01.LocalFacts}, theorems
\texttt{fan\_eq} and \texttt{fan\_attains} prove the normalized
length and angle assertions of Corollary~\ref{cor:six} from the
turn equation and check the attaining row. The geometric description
of the hexagon is given in the paper. The lemmas
\texttt{two\_sixty} and \texttt{shared\_side} check two algebraic
steps in Proposition~\ref{prop:cluster}. The spherical and counting
arguments there are written proofs.

The files \texttt{Lean/P01/Final.lean} and
\texttt{Lean/P01/FinalWide.lean} contain the main statements
of the assembled project. Their stability parameter is \(10^{-6}\).
The earlier files in \texttt{papers/P01/conclusions/} use \(10^{-7}\).
They are inputs to the assembly, which incorporates the sharper
estimates.
To reproduce the current project in a new directory, run
\begin{center}
\texttt{python -I -B -X utf8 papers/P01/prepare.py work/tilings}
\end{center}
from the root of the supplement. See \texttt{papers/P01/REPRODUCE.md}
for the build commands and \texttt{papers/P01/audit/formal.md} for
the correspondence between statements and files.

\section{Further consequences and open questions}\label{sec:questions}

\subsection{How close to regular can acute tiles be?}
Let \(\kappa_{\rm ac}\) be the infimum of
\(\sup_{T\in\mathcal T}k(T)\) over all acute tilings.
The strict conclusion for individual tiles in Theorem~\ref{thm:gap}
does not by itself give a strict inequality for the infimum.
One can, however, use the slack in the proof. The following
continuity argument and the global deductions in this section
are separate from the Lean statements.

\begin{corollary}\label{cor:acute-strict}
\(\displaystyle \frac{1603}{1200}<\kappa_{\rm ac}\le\frac32.\)
\end{corollary}
\begin{proof}
For the upper bound use the periodic A15 triangulation. It is acute
\cite[\S5.1 and Table~1]{ESU} and its edge lengths, in a suitable
scale, are \(2,\sqrt5,\sqrt6\) \cite[p.~395]{Sullivan}.

For the lower bound, increase the right endpoint of
\(\mathcal Q_1\) from \(1603/400\) to \(3K<4.01\), with
\(K>1603/1200\) sufficiently close to \(1603/1200\). All the
functions in question are continuous on the fixed box
\([3,4.01]^6\) by Lemma~\ref{lem:enlarged}. By compactness the
strict numerical bounds of Lemma~\ref{lem:wide} at \(1603/1200\)
and the fifteen strict inequalities in Lemma~\ref{lem:arcs} persist.
For the finitely many rows of Lemma~\ref{star:engine}, we may also
require each lower bound for \(F\) on \(\mathcal Q_1\) to decrease
by at most one unit on the new box. Indeed, clipping each coordinate
at \(1603/400\) moves the point by at most \(3K-1603/400\) in the
maximum norm.

Suppose an acute tiling had \(k(T)\le K\) throughout.
The proof in Section~\ref{sec:seams} still gives face-to-face
contacts, since it uses just the stated angular bounds and acuteness
for this conclusion. No edge can have valence four. The last four strict angular inequalities still imply the
weighted bounds of Lemma~\ref{lem:weights}. The seven additional
rows for \(L'_4\) retain a margin of at least \(19\). Thus the
classification in Section~\ref{sec:links} still applies, independently
of the three auxiliary rows of Lemma~\ref{star:engine}.
In \eqref{star:wide} increase
the corner increment from \(210\) to \(211\), retaining the same
transfers. The four increments now cover a loss of \(841\) on
each tile. Replace every \(\sigma_f\) by \(\sigma_f-1\).
The log estimate still holds since \(K<(7/6)^2\).
The right side of \eqref{star:wide-sum} increases by \(2F_v\le52\)
and remains uniformly negative. All charges are still uniformly
bounded by finiteness of the tables and scale invariance.
The volume estimate follows on the fixed box as in
Lemma~\ref{lem:enlarged}. Applying Proposition~\ref{prop:flow}
as in Corollary~\ref{cor:flow} gives a contradiction. Hence
\(\kappa_{\rm ac}\ge K\).

In fact, the same \(K\) forces infinitely many violations in every
acute tiling. Otherwise the proof of Corollary~\ref{seam:finite}
gives conformity outside a finite family. The deletion argument in
Proposition~\ref{prop:exterior-four}, with the modified charges above,
then produces a four-valent edge, again impossible.
\end{proof}

\begin{question}\label{q:acute}
What is the exact value of \(\kappa_{\rm ac}\)? Is the infimum
attained? Does it change if one requires face-to-face contacts
or periodicity under a full-rank lattice of translations?
\end{question}
Eppstein, Sullivan and {\"U}ng{\"o}r \cite{ESU} ask a related
question with the largest dihedral angle as the objective.

\subsection{When can the combinatorics change?}
Let \(\kappa_{\rm comb}\) denote the infimum of \(\sup_T k(T)\)
over face-to-face tilings that are not simplicially isomorphic to
the BCC tiling. The bounds are
\[
 \frac{4}{3-10^{-6}}<\kappa_{\rm comb}\le\frac32 .
\]
The upper bound follows from A15. Indeed an acute face-to-face tiling
has no four-valent edge, whereas every tile of the BCC tiling has
two. In particular the infimum for acute face-to-face tilings is at
least \(\kappa_{\rm comb}\).

Theorem~\ref{thm:stable} gives the weak lower bound. If equality
held, take face-to-face tilings of other combinatorial types with
suprema tending to \(4/(3-10^{-6})\) from above. Eventually these
are below \(1603/1200\), so each tiling has a four-valent edge by
Proposition~\ref{prop:exterior-four}. Some tile at a four-valent
edge must violate the local valence conclusion of
Lemma~\ref{lem:stable}. Otherwise face connectivity and transport
as in Section~\ref{sec:stability} would give a BCC isomorphism.
As in that lemma, pass to limiting squared lengths on six fans
with fixed incidences and cyclic orders. The limit satisfies the
ratio bound at \(\eta=10^{-6}\), the shared length conditions
and all six turn sums. These are the only data used by the local
comparison in Appendix~\ref{sec:four-radius}. It gives the required
valences in the limit, contradicting the fixed incidences.

\begin{question}\label{q:comb}
Determine \(\kappa_{\rm comb}\). Can a face-to-face tiling with
non-BCC combinatorics and at least one four-valent edge have
\(\sup_T k(T)\) strictly below the infimum for acute face-to-face
tilings?
\end{question}

\subsection{Equality without matching faces}
The examples in Section~\ref{sec:model} change scales and
contacts but preserve the shape of every tile.

\begin{question}\label{q:unmatched}
If \(k(T)\le4/3\) for every tile, must every tile be BCC?
Can the set of non-BCC tiles be finite and nonempty?
\end{question}

We can rule out small clusters of other shapes by examining the
junctions of the spherical partition in Section~\ref{sec:seams}.

\begin{proposition}\label{prop:cluster}
Suppose \(k(T)\le4/3\) throughout and call the non-BCC tiles
exceptional. At every vertex of an exceptional tile at least
three exceptional tiles meet, at least two of them having the
point as a vertex. If exactly three meet, the point is a vertex
of all three. Join any two exceptional tiles that
intersect. Each connected component of this graph has at least
six tiles.
\end{proposition}

\begin{proof}
We first show that two edges of an exceptional tile incident
to the same vertex cannot both have dihedral angle \(60\) degrees.
Suppose they do, say \(OA,OB\) in \(OABC\). The dihedral angle \(u\) at
\(OC\) is strictly below \(90\) by Lemma~\ref{lem:angles}.
The spherical cosine law in the link at \(O\) gives
\[
 x=\cos\angle AOC=\cos\angle BOC=\frac{\cot(u/2)}{\sqrt3}>
 \frac{1}{\sqrt3},\qquad
 \cos\angle AOB=\frac{1+4\cos u}{3}=\frac{5x^2-1}{3x^2+1}.
\]
Scale the squared lengths into \([3,4]\), with \(s=OA^2\le OB^2\).
The monotonicities for plane angles in Lemma~\ref{lem:wide} give
\[
 x\le\frac{s+1}{4\sqrt s},\qquad \cos\angle AOB\ge 1-\frac2s,
 \qquad \frac{s-1}{s+3}\le x^2\le\frac{(s+1)^2}{16s}.
\]
Consequently \((s-3)(s^2-8s-1)\ge0\), so \(s=3\), contradicting
\(x>1/\sqrt3\).

Now take the sphere of directions at a vertex of an exceptional
tile. On it mark the corners whose angles are not multiples of
\(30\) degrees. Each exceptional triangle has at least two marked
corners by the preceding argument and the strict bounds \(57.4\)
and \(90\) for its angles. A lune has either both poles marked or
neither. All marked corners come from exceptional tiles, since the
BCC angles are \(60\) and \(90\). At every point the marked angles
sum to a multiple of \(30\), as all straight passages contribute
\(180\). In particular every marked corner needs a match.

The sum of the marked \emph{triangle} angles at any direction
is congruent modulo \(30\) to the corresponding sum at its
antipode. Indeed each lune contributes equally at its two poles.
Hence there are at least two exceptional triangles. A lone exceptional
triangle could not supply a corner at the antipode of one of
its marked corners, since its vertex directions have pairwise
positive scalar products.

Suppose at most three exceptional tiles meet here. At most one
lune can have marked poles. If there is such a lune, a different
triangle must meet each pole. These triangles lie in opposite
open hemispheres centred at the poles, so neither can match the
other's remaining marked corners.

Thus only triangles have marks. Suppose there are exactly two
exceptional triangles. They share at least two corners, hence a
side \(VW\). They cannot share all three, since their sides are
shorter great-circle arcs and their interiors are disjoint.
Their two unshared angles are therefore \(60\). Write \(s,t\)
for the angles at \(V,W\) of one triangle \(UVW\). By the
spherical cosine law and Lemma~\ref{lem:wide},
\[
 \cos VW=\frac{1+c+d}{c-d}\le\frac58,\qquad
 c=\cos(s-t),\qquad d=\cos(s+t).
\]
Then \(8+3c+13d\le0\). Since \(c>1/2\), we get
\(d<-19/26<-1/\sqrt2\), hence \(s+t>135\).
The corresponding sum for the other triangle also exceeds \(135\).
At each of \(V,W\) the two incident angles must sum to a multiple
of \(30\) below \(180\). Both sums must therefore be \(150\),
so the other triangle has angles \(150-s,150-t\) at \(V,W\)
and \(60<s,t<90\).

Replacing \(s,t\) by \(150-s,150-t\) preserves \(c\) and the left
side. The fraction is strictly increasing in \(d\), since \(c>0\).
Both sums are between \(120\) and \(180\), so \(s+t=150\). Hence
\[
 \cos UW=\frac{\cos s+\tfrac12\cos t}{(\sqrt3/2)\sin t}
         =\frac{1+(1-\sqrt3)\cot t}{\sqrt3}
         \in(1/3,1/\sqrt3),
\]
and the same holds for \(\cos UV\).

The sides of a BCC link triangle have lengths \(a=\arccos(1/\sqrt3)\)
and \(b=\arccos(1/3)<2a\). Both \(UV\) and \(UW\) have lengths
strictly between \(a\) and \(b\). At \(V,W\) no region can pass
straight through, since the remaining \(210\) degrees cannot
include \(180\) and leave only \(30\). At \(U\) at most one
region can pass straight through, along at most one of the two
sides. Thus on the other side of at least one of \(UV,UW\)
the subdivision breaks at both endpoints. The arc must be covered
by whole sides of BCC triangles or whole semicircles of lunes,
including unmarked exceptional lunes. The lengths are \(a,b\)
or \(180\). No sum of these lies in \((a,b)\). This proves the
assertions about vertices.

Suppose a component has at most five tiles. No member \(B\) can
contain three vertices of another member \(A\). Indeed a separating
plane would then put a whole face of \(A\) in a face of \(B\).
The two opposite vertices each belong to at least two of the
at most three remaining tiles, hence to a common tile. But their
orthogonal projections lie strictly inside the face of \(B\),
by acuteness of the dihedral angles along both bases. The segment
joining them therefore crosses the plane inside that face and
enters the interior of \(B\), which no other tile can meet.

Count the vertices of \(A\) lying in other members, with
multiplicity. At least eight incidences are needed, with at most
two per other tile. Thus there are five tiles, with equality
throughout. Every vertex is a vertex of exactly three members,
contradicting \(3\nmid 5\cdot4\).
\end{proof}

\subsection{Counting at a common radius}
\begin{question}\label{q:measure}
Do the two bounds in Corollary~\ref{cor:logdensity} hold at
\(\lambda=1\) along \emph{all} radii tending to infinity?
In particular, is there a universal positive lower bound for
\(\liminf_{r\to\infty}D(r)/N(r)\) in acute face-to-face tilings?
\end{question}
The difficulty is concentrated near the boundary of a ball.
The contraction estimate controls tiles of diameter comparable
to the radius. Local finiteness allows the number of much smaller
tiles in a thin shell to grow without such a bound. For \(X=V\) or \(X=N\), the corresponding
lower bound holds without exceptional radii if
\[
 \lim_{\lambda\downarrow1}\limsup_{r\to\infty}
       \frac{X(\lambda r)}{X(r)}=1 .
\]
Apply Proposition~\ref{prop:density} at radius \(r/\lambda\) and
then let \(\lambda\downarrow1\).

Monotonicity and \eqref{density:uniform} alone cannot settle the
question. To see this, take two step functions \(M_0,D_0\) starting
at zero. For each integer \(j\ge1\) let them jump to \(2^{3j^2}\)
at radii \(2^j\) and \(2^j(1+2^{-j^2})\), respectively. Then
\(M_0(r)\le D_0((1+t)r)+t^{-3}\) for \(t>0\), since the delayed
jump at level \(j\) can be missed only when \(t<2^{-j^2}\).
Yet \(D_0(2^j)/M_0(2^j)\to0\). The issue is whether the geometry
of a tiling prevents such behaviour.

\appendix
\section{All three unmarked links occur locally}\label{sec:local-examples}

A full vertex star is a finite face-to-face family of tetrahedra
with a common vertex whose union contains a neighbourhood of that
vertex. We make no extension claim outside the star.

\begin{proposition}\label{prop:local-examples}
The three links in Proposition~\ref{prop:links} occur in full vertex
stars with all squared edge lengths in $[1,1.279099]$ on one common
scale.
\end{proposition}

\begin{proof}
Use the origin as centre. For each face in the lists of
Section~\ref{sec:links}, join the three indicated points to the
origin. The following coordinates are numerators, to be divided by
$N$. For the icosahedron take $N=9$ and the following points in
orthonormal coordinates, in order from $0$ to $11$.
\[
\begin{gathered}
 (0,5,8),\ (5,8,0),\ (0,5,-8),\ (-8,0,-5),\ (-8,0,5),\ (8,0,5),\\
 (8,0,-5),\ (0,-5,-8),\ (-5,-8,0),\ (0,-5,8),\ (-5,8,0),\ (5,-8,0).
\end{gathered}
\]
For $L_2,L_3$ use the squared norm $x^2+xy+y^2+z^2$, so that
$R(x,y,z)=(-y,x+y,z)$ rotates through $60^\circ$. For $L_2$ take
$N=12$, points $(0,0,\pm12)$ at labels $0,13$, respectively, and
\[
  W_i=R^i(12,0,6),\qquad X_i=R^i(7,7,-6)
  \qquad (0\le i<6).
\]
The $W_i$ have labels $1,\ldots,6$ and the $X_i$ have labels
$8,9,10,11,12,7$. For $L_3$ take $N=65352$ and, for $i=0,1,2$, use
\[
\begin{array}{lcc}
 &+\text{ labels}&-\text{ labels}\\
 A_i=R^{2i}(65352,0,0)&\multicolumn{2}{c}{0,9,12}\\
 B_i^\pm=R^{2i}(37731,0,\pm63555)&1,8,7&4,10,11\\
 C_i^\pm=R^{2i}(0,66296,\pm32676)&2,13,6&3,14,5 .
\end{array}
\]

For a listed face $f$ with numerator vectors $a,b,c$ put
\[
 d_f=\det(a,b,c),\qquad
 e_{fw}=\operatorname{sgn}(d_f)\det(b-a,c-a,a-w),
\]
where $w$ ranges over all other outer vertices, also before division
by $N$. The determinants use the displayed coordinates. Substitution
gives the following extrema, with $\ell$ ranging over all six edge
lengths of each tetrahedron.
\begin{center}
\small
\begin{tabular}{@{}crrrr@{}}
\toprule
Link & $\min N^2\ell^2$ & $\max N^2\ell^2$ & $\min |d_f|$ & $\min e_{fw}$\\
\midrule
Icosahedron & 89 & 100 & 637 & 480\\
$L_2$ & 144 & 183 & 1728 & 864\\
$L_3$ & $4\,270\,883\,904$ & $5\,462\,880\,592$ & $271\,436\,101\,450\,065$ & $119\,670\,086\,999\,232$\\
\bottomrule
\end{tabular}
\end{center}
In particular each tetrahedron is nondegenerate. The linear form
$\lambda_f(w/N)=\det(b-a,c-a,w)/d_f$ equals one at the three
vertices of $f$ and is strictly smaller at all other outer vertices.

For any $x$ choose $f$ maximizing $\lambda_f(x)$. In the basis
$a/N,b/N,c/N$ all three coefficients of $x$ are nonnegative.
Indeed, for the other face $g$ through $bc$, the difference
$\lambda_f-\lambda_g$ vanishes on $b,c$ and is positive on $a$.
The same argument applies to the other two coefficients. Their sum
is $\lambda_f(x)$, so the tetrahedra cover the neighbourhood
$\max_f\lambda_f(x)<1$ of zero. Conversely, on a tetrahedron the
form of its outer face is maximal by linearity. Equality with another
form forces the coefficients at unshared vertices to vanish. Thus
intersections are precisely common faces.
\end{proof}

\begin{remark}
The squared length bounds can be sharpened. For the icosahedron
replace $5/9,8/9$ by $u,\tau u$, where $\tau=(1+\sqrt5)/2$ and
$u=(1+\tau^2)^{-1/2}$. All points are unit vectors. The largest dot
product of distinct points is $1/\sqrt5$, attained on the edges.
The sum of the three face vectors therefore gives a strict supporting
normal. The squared lengths are $1,2-2/\sqrt5$.

For $L_2$ replace $7/12$ by $1/\sqrt3$. The squared lengths become
$1,5/4,3-\sqrt3$. In orthonormal horizontal coordinates let $p$ be
projection onto the horizontal unit direction of $X_i$, and let $z$
be height. The forms $z+p/\sqrt3$ and
$\alpha p+2(\alpha-1)z$, where $\alpha=4/(2+\sqrt3)$, support the
faces through $W_i W_{i+1}$ at the upper pole and at $X_i$,
respectively. Only the indicated vertices attain one. Rotation by
$30^\circ$ followed by reflection in $z=0$ sends $W_i$ to $X_i$
and $X_i$ to $W_{i+1}$. It therefore gives the remaining faces.

For $L_3$ let $\kappa\in(1.279,1.279099)$ satisfy
\begin{equation}\label{link:k-local}
 2\kappa-1=\sqrt{\kappa-1/3}+\sqrt{(\kappa-1/4)/3}.
\end{equation}
At the left endpoint the radicals exceed $.97245,.58566$ and at
the right endpoint they are below $.972505,.585691$, respectively,
by squaring. Thus a root exists. Replace $37731/N,63555/N,66296/N$
by $b=1/\sqrt3$, $z=\sqrt{\kappa-1/3}$, $c=\sqrt{\kappa-1/4}$.
Every coordinate changes by less than $.0001$. After division by
$N^3$ the two determinant minima exceed $.97,.42$. In either
determinant each entry stays below $2.2$ in absolute value and changes
by less than $.0002$. The change in the determinant is at most
$6\cdot3\cdot2.2^2\cdot.0002<.018$, preserving both signs.
The squared radii are $1,\kappa,\kappa$. The outer edges of types
$BB,CC,BC$ have squared length one, using
$2\kappa-bc-z=1$ for $BC$. The remaining squared lengths are
$1+\kappa-2b$ and $1+\kappa-c$. Both belong to $[1,\kappa]$ since
$1<2b,c<\kappa$.
\end{remark}

\section{A bound relative to the diameter of one tile}\label{sec:local}

The argument also bounds how far one must travel from a given tile to
find one of the two alternatives in Theorem~\ref{thm:gap}.  The constant
below is large.  The point is that it is independent of all other tile
sizes.  A separate argument at infinity is still needed, since the
diameters may grow with distance from the origin.

\begin{proposition}\label{prop:local}
There is an absolute constant $C_*$ such that, for every tile $T$ and
every $o\in T$, some tile $U$ meeting
$\overline B(o,C_*\operatorname{diam}(T))$ satisfies $k(U)>1603/1200$
or has a nonacute dihedral angle.
\end{proposition}

\begin{proof}
Write $d_U=\operatorname{diam}(U)$ for each tile and
$B_j=\overline B(o,jR)$ for $R>0$.  Suppose every tile meeting
$B_8$ has $k\le1603/1200$ and all its dihedral angles acute.
There are no hanging vertices in $B_8$ by Theorem~\ref{thm:auto}.
For each such tile of diameter $d$ the volume is at least $d^3/20$,
the face angles are acute and all edge lengths exceed $d/2$, by
Lemmas~\ref{lem:shift} and~\ref{lem:wide}.  The face areas are between
$3d^2/20$ and $d^2/2$, so every altitude is at least $3d/10$.
Put
\[
 A=4^{84},\qquad H=2^{84}A,\qquad L=A^2H^2 .
\]

\smallskip\noindent
\emph{Sizes at a vertex.}
At a vertex $v\in B_4$ there are at most $84$ incident tiles.  Indeed,
contracting them about $v$ to their least diameter gives a count at
most $20\kappa_3<84$.  If one incident tile has diameter $d$ with
$Ad\le R$, all have diameter at most $Ad$.

For the latter assertion, partition the spherical triangles of directions
at $v$ into two nonempty families, reached and unreached.  Some corner
of a reached triangle belongs to an unreached triangle.  To see this,
the two closed unions meet by connectedness.  If contact occurs inside
a side of a reached triangle and neither endpoint is in the unreached
union, move from one endpoint to the first point of contact on that
side.  Along the preceding open arc there is another reached triangle
at each point, by coverage on the other side.  By finiteness one of
these also contains the first contact point.  It has a corner there,
since the first triangle passes straight through and the unreached
triangle occupies a positive angle.

Start with the given tile.  At each step the corner supplies an edge
$vw$ of a reached tile $P$, directed into the closed cone of an
unreached tile $Q$.  If $d_Q\ge4d_P$, the opposite face of $Q$ is at
distance at least $3d_Q/10>d_P$ from $v$.  Thus $w$ lies in $Q$ and
is not a vertex of $Q$.  This is impossible since $w\in B_5$.
Indeed, there are at most $83$ additions, so inductively
$d_P\le4^{83}d\le R$ throughout.  This proves the assertion without
assuming that the spherical triangles already match.

\smallskip\noindent
\emph{Pairing small faces.}
Let $G\subset B_4$ be a face of a tile of diameter $d$ with $Hd\le R$.
Take the opposite coplanar faces $J$ meeting $G$ in positive area, as in
Section~\ref{seam:crossings}.  They cover $G$.  One contains a chosen vertex
of $G$, so its tile has diameter at most $Ad$.  Starting there one
can reach every other $J$ by crossing shared segments inside $G$.
Indeed, join interior points by a polygonal path in the relative
interior of $G$, transverse to all edges and avoiding their endpoints
and isolated intersections.

When the preceding tile has diameter at most $R$, it lies in $B_5$.
Two edges overlapping in a segment must then coincide, since unequal
edges would have an endpoint strictly inside the other, on the
preceding closed edge in $B_5$.  Thus at each crossing the next tile
diameter is at most twice the preceding one.  At most $84$ opposite
tiles have diameter $d'\ge d$.  Shrink their faces by $d/d'$ about
points of $J\cap G$.  The copies have disjoint relative interiors,
area at least $3d^2/20$ each and lie in a disk of radius $2d$ about
a fixed vertex of $G$.  This gives the bound $80\pi/3<84$.
On a simple path only these larger tiles need be counted in the
doublings, since a smaller tile already has diameter below $d$.
Inductively every opposite tile has diameter at most $Hd\le R$.

Consequently all the $J$ lie in $B_5$, where there are no hanging
vertices.  The convex interpolation argument of Section~\ref{seam:crossings}
gives $L_J\le L_G$ on $J\cap G$.  If $G\subset B_3$ and $H^2d\le R$,
then $J\subset B_4$ and $Hd'\le R$.  Interchanging $G,J$ therefore
gives equality and hence a whole-face partner for $G$.

\smallskip\noindent
\emph{Counting vertices.}
Call a vertex in $B_1$ ordinary if some incident tile has diameter
at most $R/L$.  At an ordinary vertex $v$ every incident tile has
diameter at most $AR/L$.  All its vertices $u$ lie in $B_2$.
At each such $u$ every incident tile has diameter at most
$A^2R/L=R/H^2$ and lies in $B_3$.  All their faces are thus paired.
The links at $v$ and its neighbours are genuine triangulations.
Indeed the sectors about a whole edge fill a sufficiently small
transverse circle, since pairing across each bounding ray makes their
union both closed and open.  Distinct edges at a vertex cannot have
the same direction, by absence of hanging vertices.

All these links have valences five and six, so Section~\ref{sec:exterior}
gives the marks and inequalities at $v$.  Retain the tiles having an
ordinary vertex.  Use the original marks and valences in
\eqref{flow:split}, setting both transfers to zero on edges without
an ordinary endpoint.  Every retained
tile has all its labels, and every edge at an ordinary vertex keeps its
whole fan.  Hence the tile sums are nonnegative and the ordinary
vertex sums are at most $-\varepsilon$ for $\varepsilon=14000$ by
\eqref{star:wide-sum}. The estimate $B=1\,300\,000$ in the
proof of Corollary~\ref{cor:flow} remains valid when a transfer
is replaced by zero.

Put $f(v)=R-\|v-o\|$ at ordinary vertices and zero elsewhere.
With $a=\varepsilon/(53B)$ the finite sum estimate
\eqref{flow:energy} applies.  On each retained tile of diameter $d$
the oscillation is at most $L\min(d,R)$.  Indeed the tent function
agrees at all vertices unless some nonordinary vertex is inside $B_1$,
in which case $d>R/L$.  Packing the contracted tiles as before gives
\[
 a^3\sum_v f(v)^3\le640\kappa_3 L^3R^3 .
\]
Every ordinary vertex in $B_{1/2}$ contributes at least $(R/2)^3$
to the sum, and belongs to at most $26$ tiles.  Counting four vertex
incidences per tile, at most
\[
 M=\left\lceil26\cdot1280\kappa_3 L^3/a^3\right\rceil
\]
tiles can have all four vertices ordinary and in $B_{1/2}$.

\smallskip\noindent
\emph{Choosing the radius.}
Take $N=M+1$ and $R=2^{N+1}Ld_T$.  Starting with $T$, build a
family of $N$ distinct tiles.  After $m$ steps the maximum diameter
is at most $2^{m-1}d_T$ and the union lies in
$\overline B(o,2^md_T)$.  These bounds hold initially.
Through step $N$ they ensure that all tiles are in $B_{1/2}$ and
have diameter at most $R/L$.  Thus all their vertices are ordinary
and have complete stars.  Choose a vertex furthest from $o$ in the
current family.  Its star cannot be exhausted, since the family lies
in the closed ball through this vertex and the full star covers
a neighbourhood.  By connectivity of the triangulated link a new
tile shares an edge there with an old one.  Its diameter is at most
twice that of the old one, proving both bounds inductively.
This contradicts the bound $M$ and proves the result with
$C_*=2^{N+4}L$.
\end{proof}

Suppose in addition that every tile has diameter at most $d_0$.
With $s=(C_*+1)d_0$, every closed ball of radius $s$ contains an
entire tile satisfying one of the alternatives in
Proposition~\ref{prop:local}.  Indeed, start with any tile containing
the centre.  For $r>s$ at least $(r/s-1)^3$ such tiles are contained
in $\overline B(o,r)$.  To see this, choose one point in each such
tile contained in that ball.  The balls of radius $s$ about these
points cover $\overline B(o,r-s)$, by the preceding assertion
applied at every point of the smaller ball.  Comparing volumes gives
the count.  For an acute tiling all the counted tiles satisfy
$k>1603/1200$. If instead $k\le4/3$ throughout the tiling, all
the counted tiles are BCC tetrahedra by Lemma~\ref{lem:extent}.
This lower count requires no matching assumption.

\section{An explicit stability radius}\label{sec:four-radius}

\begin{proposition}\label{prop:four-radius}
Lemma~\ref{lem:stable} holds with \(\eta_*=10^{-6}\), as required
for the range in Theorem~\ref{thm:stable}.
\end{proposition}

\begin{proof}
Put \(0\le\eta\le10^{-6}\). We track the errors in
Section~\ref{four:section}. Throughout this proof bare angle values,
including \(\Theta\) and \(\arccos\), are in radians, and
\(x^\circ=x\pi/180\).
Set \(\varepsilon=35\eta\), \(\rho=3\varepsilon\). In particular
\(6\rho\le.00063\), smaller than each margin in \eqref{four:tests}.

\smallskip\noindent
\emph{Angle comparison.}
Suppose the six squares differ coordinatewise by at most
\(\varepsilon\) from a vector in \([3,4]^6\), denoted by a subscript
\(*\). We claim
\begin{equation}\label{four:angle-error}
                      |\Theta-\Theta_*|\le\rho .
\end{equation}
Indeed both sets of squares lie in \([2.999,4.001]^6\), where
\(1.95\le R,U\le3.3\) by \eqref{geo:parameters} and
\(R\ge\min(b,c)-a/4\). Each of the differences \(b-c,p-q\) has
absolute value at most \(1.002\) and changes by at most \(2\varepsilon\).
A product of any two such differences changes by at most
\(4.01\varepsilon\), while \(1/a\) changes by at most \(\varepsilon/8\).
Substitution into \eqref{geo:parameters} gives
\[
 |R-R_*|,|U-U_*|\le2\varepsilon,\qquad |G-G_*|\le5\varepsilon .
\]
For \(D=2\sqrt{RU}\), rationalization gives
\[
 |D-D_*|\le\frac{2\cdot 6.6\cdot2}{3.9}\varepsilon\le7\varepsilon.
\]
Writing \(C=G/D\) and using \(0\le C_*\le7/13\), we get
\[
 |C-C_*|\le\frac{5+7(7/13)}{3.9}\varepsilon\le2.3\varepsilon .
\]
Both cosines have absolute value at most \(.54\), so the sine is
at least \(.84\) throughout the intervening angle interval.
The mean value theorem proves \eqref{four:angle-error}.

\smallskip\noindent
\emph{Common coordinates.}
First scale each tile at \(PQ\) separately to longest edge \(2\).
Write \(a=PQ^2=4-\tau\), where \(\tau\) can vary from tile to
tile in this normalization. By \eqref{stable:four-closeness},
\(R,U\le 3+40\eta-(4-40\eta)/4<2.001\).
The cosine bound \(2.1\eta\) in Lemma~\ref{lem:fourmetric} now
gives \(G\le 2\cdot2.001\cdot2.1\eta\le8.41\eta\). Thus
\eqref{ext:cost} gives
\[
 \tau/2+(4-d)+.41\sum_{x=b,c,p,q}(x-3+\eta)\le10.41\eta .
\]
In particular \(0\le\tau\le20.82\eta\). Now normalize the whole
fan to \(PQ^2=4\). In each tile this divides the preceding squares
by \(1-\tau/4\). Each short square is at least \(3-\eta\) and at most
\[
 \frac{3-\eta+(10.41\eta-\tau/2)/.41}{1-\tau/4}\le3+25\eta ,
\]
as one sees by clearing the denominator and using \(\tau\ge0\).
The opposite square lies between \(4-10.41\eta\) and
\(4/(1-20.82\eta/4)\). Hence the six errors are at most \(25\eta\).
Since \(PWTZ\) contains both a spoke and \(WT\), its three remaining
squares satisfy
\[
  3-\varepsilon\le (3-\eta)(4-25\eta)/4\le p,q,r
       \le 4(3+25\eta)/(3-\eta)\le4+\varepsilon .
\]
Write \(\bar p,\bar q,\bar r\) for their projections onto \([3,4]\).
The same three values are used in all comparisons involving \(PWTZ\).
Use the same convention at every other face of the original fan.

\smallskip\noindent
\emph{The spoke fans.}
Each of the two original angles at \(PW\) differs from \(60^\circ\)
by at most \(\rho\). By Lemmas~\ref{lem:wide} and~\ref{lem:shift},
all dihedral angles lie between \(57.34\) and \(90+40\eta\) degrees.
These bounds leave only valences five and six at this spoke.
If it is five, use \eqref{four:three} with barred variables and
an allowance of \(5\rho\) on the right. Indeed the two outer angles
are covered by \eqref{four:angle-error}. In the middle cell,
\(ZX^2\le4+\varepsilon\) by the bound on \(PW^2\).
First increase \(ZX^2\) to \(\max(4,ZX^2)\), which cannot decrease
the angle by \eqref{geo:parameters}. Then \eqref{four:angle-error}
applies with comparison vector
\((3,\bar p,\bar q,\bar p',\bar q',4)\).
The margins in \eqref{four:tests} imply
\(\bar p,\bar q<3.02\) and \(\bar r>3.98\) as before.

A five-valent \(PT\) would force \(\bar r<3.02\). For a six-valent
\(PT\), the end sectors give the bounds \(J,F\), each with loss at
most \(\rho\). In the next cell across \(PTZ\), apply the normalization
and shift of Lemma~\ref{lem:shift}. The resulting square of \(PZ\)
is at most
\[
      4p/r+4\eta\le 4(3.02+\varepsilon)/(3.98-\varepsilon)+4\eta<3.04.
\]
Hence the next angle is at least \(K\) up to a loss of
\(40\eta\) degrees, at most \(\rho\) radians. The same loss applies
to the universal bound \(\theta_0\) on the remaining angle.
This contradicts the third test even allowing \(6\rho\) in the full
turn. The four spokes of \(PQWT\) therefore have valence six.

\smallskip\noindent
\emph{The opposite edge.}
Apply the fourth test to the six sectors at \(PW\), with the same
total allowance of \(6\rho\). It gives the strict bound
\[
                  \Theta(3,3,4,\bar p,\bar q,\bar r)<E.
\]
Consequently \eqref{four:linear} holds exactly for
\(u=\bar p-3,\ v=\bar q-3,\ w=\bar r-3\), using also the fan at \(PT\).

At \(WT\) the original angle is within \(\rho\) of \(90^\circ\),
which together with the lower bound \(57.34^\circ\) on each
remaining angle excludes valence six. Suppose the valence is five.
The angle \(\alpha\) differs by at most \(\rho\) from the angle
on the barred data. For \(\beta\), in the case \(u\le1/2\), the
normalization and shift give squares of \(WZ,TZ\) at most
\[
             4(3.3+\varepsilon)/(4-25\eta)+4\eta<3.4 .
\]
Since \(\Theta(3,3.4,3.4,4,4,3)\) has squared cosine
\(841/3445<1/4\), the same two pairs of cosine bounds as in
Section~\ref{four:section} give
\[
     \alpha+\beta\ge\arccos x+\arccos y-2\rho,
 \qquad (x,y)=(1/4,1/2)\ \text{or}\ (1/5,7/13).
\]
For both pairs \(xy-\sqrt{(1-x^2)(1-y^2)}<-.71\) by squaring.
Since \(.71-1/\sqrt2>.001\), the Lipschitz bound for the cosine
shows that the sum of the two inverse cosines exceeds \(135^\circ\)
by more than \(.001\) radians. The same holds on the other side,
so the two margins exceed the total loss \(5\rho\).
This excludes valence five and finishes the local argument.
All remaining steps of Theorem~\ref{thm:stable} apply unchanged.
\end{proof}

\section{A second certificate at the sharp ratio}\label{sec:subdivision}

The decision to test on $\mathcal Q_1$ in Section~\ref{sec:stars}
serves the quantitative result. For the sharp ratio one can give a
separate verification using only first derivatives on $\mathcal Q_0$.
We record it because it is the basis for the full subdivision traces
and for the kernel proofs of all nine tile rows and the seven rows
excluding $L'_4$. It uses the same integer coefficients.

\begin{proposition}\label{prop:first}
All $118\,567$ rows in Lemma~\ref{star:engine} satisfy
\eqref{star:row} on $\mathcal Q_0$.
\end{proposition}

\begin{proof}[Computer-assisted proof]
The verifier \texttt{interval.cpp} uses the independent variables
of Lemma~\ref{lem:angles}. Take the notation of \eqref{geo:parameters}
and write $W=a(RU-G^2/4)$ for the Gram determinant.
Then $\partial_d W=aG/2\ge0$. Taking each edge in turn as the
opposite edge shows that $W$ increases weakly in every coordinate.
In particular $27/2\le W\le32$.

\emph{The derivative matrix.}
Write $u=(b-c)/a$, $w=(p-q)/a$, $P=G/(2R)$ and $Q=G/(2U)$.
Differentiating $\cos\theta_i=G/(2\sqrt{RU})$ with the conversion
to degrees gives
\begin{equation}\label{star:matrix}
 \partial_j\theta_i=\frac{90\sqrt{x_i}}{\pi\sqrt W}M_{ij},\qquad
 M_{ij}=\frac G2\left(\frac{\partial_j R}{R}
                   +\frac{\partial_j U}{U}\right)-\partial_jG .
\end{equation}
Here $i=AB$. We have $M_{AB,CD}=1$ and
\[
 M_{AB,AB}
    =\tfrac12\left(1-uw-\tfrac12 P(1-u^2)-\tfrac12 Q(1-w^2)\right).
\]
This lies in $[1/18,1]$. Indeed $0\le P,Q\le7/8$ and
$|u|,|w|\le1/3$. Using $2uw\le u^2+w^2$ gives
$2M_{AB,AB}\ge1/8-(u^2+w^2)/16\ge1/9$. For adjacent edges,
$M_{AB,AC}=(P(1-u)-(1-w))/2$. This is the negative of the
$A$-coordinate of the orthogonal projection of $D$ on $ABC$ in
barycentric coordinates. Indeed the $C$-coordinate is $P$, and
projection onto $AB$ gives the stated formula. This proves symmetry,
and in particular $M_{AC,BC}=-P$, $M_{AD,BD}=-Q$. Finally $Mx=0$
by scale invariance of each angle.

\emph{Bounding a projection.}
Write $P=N/H$ with
\[
 N=a(b+c+p+q-a-2d)-(b-c)(p-q),\qquad
 H=a(2b+2c-a)-(b-c)^2.
\]
This increases in $p,q$ and decreases in $d$ and $a$, the last
because $4R\partial_a P=-1+uw+P(1-u^2)\le-1+1/9+7/8<0$.
After choosing those
endpoints, consider the remaining rectangle in $b,c$. A bar denotes
bilinear interpolation from its corners. Then $N=\overline N$ and
\[
  \overline H\le H\le\overline H+\sigma,\qquad
  \sigma=\tfrac14\big((b_+-b_-)^2+(c_+-c_-)^2\big)
\]
by the chord error for a negative square. Since $N\ge0$, the minimum
of $N/(H+\sigma)$ at the corners and the maximum of $N/H$ there
enclose $P$. This follows by multiplying the corner inequalities
by the interpolation weights and adding. The same argument covers
degenerate rectangles. Exchanging the two pairs gives $Q$.

\emph{A common positive factor.}
Let $F$ denote the left side of \eqref{star:row} minus its target.
Using symmetry in \eqref{star:matrix}, evaluate
\[
 \partial_iF=\frac{90}{\pi\sqrt W}V_i,\qquad
 V_i=\sum_j M_{ij}\alpha_j\sqrt{x_j}
               +h_i\frac{\pi\sqrt W}{90x_i}.
\]
The ratio $\sqrt W/x_i$ increases weakly in the other variables
and decreases in $x_i$. Indeed, taking $x_i=d$, the latter sign
is that of $adG-4W$, which is negative since
$dG\le d(13/2-d)\le169/16$ and $W\ge27/2$. Thus two opposite
corners of each box suffice for the ratio. For the nine first-layer
rows the checker also intersects the angular sum with the enclosure
obtained by replacing $\alpha_j\sqrt{x_j}$ by
$(\alpha_j-\alpha_{01})\sqrt{x_j}+\alpha_{01}(\sqrt{x_j}-x_j/2)$.
This uses $Mx=0$ and the monotonicity of $\sqrt{x}-x/2$.

\emph{Subdivision.}
Since $W>0$, the functional is smooth on a neighbourhood of the
compact box. We need only retain a global minimizer. Rescaling one
by $3/\min_i x_i$ gives a minimizer with $\min_i x_i=3$.
If just one coordinate can reach $3$,
fix it there. At a minimizer a strictly positive partial derivative
forces $x_i=3$, and a strictly negative one forces $x_i=4$.
These are the ends of the original box. If a required endpoint
is absent, discard the box. A strictly positive derivative also
implies that some coordinate equals $4$, since $\sum_i x_i\partial_i F=0$.
Carry this requirement through all descendants and enforce it as for
the lower endpoint. Any reduction by derivative signs is followed
by recomputation on the smaller box.

When the remaining $V_i$ have enclosures $[-a_i,b_i]$ containing
zero and $90/(\pi\sqrt W)\le K$, for any $x,y$ in the current box
$\prod_i[l_i,r_i]$ the mean value theorem along their segment gives
\[
 F(x)\ge F(y)-K\sum_i\max\{b_i(y_i-l_i),a_i(r_i-y_i)\}.
\]
Fixed coordinates contribute zero. Choose $y_i$ to balance the
two terms up to rounding. If the bound
does not certify nonnegativity, bisect a splittable interval with
largest loss. Both closed children must pass.

\emph{Arithmetic.}
The grid for squared lengths has denominator $2^{16}$.
Projection bounds are rounded outwards with denominator $2^{23}$
and other interval endpoints with denominator $2^{34}$.
Square roots are checked by adjacent integer squares.
With $z=\cot\theta_i=N/(4\sqrt{aW})$, evaluate $\arctan z$
as $\arctan(3/10)+\arctan((10z-3)/(10+3z))$ and convert to
$\theta_i$. Use $\log(x/3)=2\operatorname{arctanh}((x-3)/(x+3))$.
The transformed arguments are checked to have magnitudes at most
$0.31$ and $1/6$ respectively. The power series through degrees
$17$ and $13$ have errors bounded by
$0.31^{19}/19$ and $2(1/6)^{15}/(15(1-1/36))$, both below
$2^{-34}$. The constants are checked by rational series using
$\pi/4=\arctan(1/2)+\arctan(1/3)$.

The verifier visits $76\,952\,898$ nodes, with maximum depth $27$,
and certifies all $118\,567$ rows. The code, the range checks on the
integer arithmetic and the reproducibility record accompany the paper.
\end{proof}

The subdivision traces for the Lean checker specify coordinates,
cuts, samples and terminal actions. It reconstructs interval bounds
at denominator $2^{34}$, including the projection bounds. Several
coordinates fixed at once by the C++ routine are treated successively
by the trace checker. Section~\ref{sec:verification} distinguishes
the kernel proofs from evaluation of the compiled checker.

\subsection{Sensitivity of the certificate}\label{star:robustness}

Suppose the six angles in a row change by at most $40\eta$ degrees
each, and the changes in the six log squared lengths lie in an
interval of length $0.34\eta$. Since the positive and negative
log coefficients have the same total magnitude, the left side of
\eqref{star:row} decreases by at most $\eta E(\alpha,h)$, where
\[
 E(\alpha,h)=40\sum_i|\alpha_i|+\tfrac{17}{100}\sum_i|h_i|.
\]
In the nine rows of \eqref{star:tet} the two sums of absolute values
are at most $70872$ and $1241376$, respectively. Thus
$E_0=3050000$ bounds $E$ for all nine. Adding $\eta E_0/4$ to every
$q_{Tv}$ restores \eqref{star:tet}. In \eqref{star:face} write
$E_f=E((s_i)_{i\in f},h_f)$, appending three zeros to the angle vector.
The integer data satisfy, for every record with $F_v$ faces,
\begin{equation}\label{star:sensitivity}
 C_v+\tfrac73m_v+
  \frac{1}{20000}\left(\frac{F_v E_0}{4}+\sum_f E_f\right)<-300 .
\end{equation}
This check uses the actual sum for each star. It would lose too much
to multiply a worst single-face estimate by $F_v$. In particular,
when $0\le\eta\le1/20000$ and the spoke angle sums stay equal to $360$,
applying \eqref{star:residual} with $L_f$ replaced by $L_f-\eta E_f$
keeps the adjusted vertex sum below $-300$, provided the same log
spread $7/3$ holds in the star.

Here the maxima of the left side of \eqref{star:sensitivity} are
at most $-1374,-307,-318$ in the three classes, respectively.
To see how this gives a separate proof in the smaller range
$0\le\eta\le1/20000$, apply Lemma~\ref{lem:shift} to each
tetrahedron and use the actual angles in every turn sum.
The compensation $\eta E_0/4$ is used with the original transfer
$p_{vu}$. It replaces both adjustments in \eqref{star:wide}.

Put \(q_0=3-\eta\). Consider a complete vertex link with only five- and six-valent
edges issuing from its centre. Assume all its tiles have
\(k(T)\le4/q_0\). The angular budget \eqref{link:curvature} and
the exclusion of \(L_4\) hold without change by Lemma~\ref{lem:weights}.
For \(L'_4\), in the units on the left of \eqref{link:exception},
the two coefficient sums in absolute value are at most \(250\)
and \(7900\). The loss over all faces is at most
\[
    28\eta\bigl(40\cdot250+.17\cdot7900\bigr)<16<752 .
\]
Thus the contradiction persists, and all the conclusions of
Proposition~\ref{prop:links} hold at such a vertex.

\section{A reduction to four free lengths}\label{sec:radial}

Each face test \eqref{star:face} uses only the three dihedral angles
at edges from a common vertex. For these tests there is a reduction
which does not require the coefficient tables. It applies equally
to the two boxes. The computations reported in
Section~\ref{sec:verification} use the full six-dimensional boxes
and do not depend on this appendix.

In a tetrahedron $OA_1A_2A_3$ write $a_i=OA_i^2$ and
$d_i=A_jA_k^2$ for $\{i,j,k\}=\{1,2,3\}$. Let $\theta_i$ be the
dihedral angle at $OA_i$, in radians. The order of the six squares
is the last row of Table~\ref{tab:edgeorder}.

\begin{proposition}\label{rad:boundary}
Let $0<L<U$ and $U/L\le1603/1200$. On $[L,U]^6$ consider
\[
 H=\sum_{i=1}^3(\alpha_i\theta_i+b_i\log a_i+\ell_i\log d_i),
 \qquad \sum_i(b_i+\ell_i)=0 .
\]
Unless all coefficients are zero, every minimizer and every maximizer
has one squared length equal to $L$ and another equal to $U$.
\end{proposition}

The functions are continuous on the compact box. Thus, to verify
a lower or upper bound there, it suffices to try the thirty ordered
pairs of distinct edges for the two endpoints, leaving four squared
lengths free in each case. Doing this for every face row gives
$30\cdot118\,548=3\,556\,440$ four-variable tests. The reduction in
dimension need not reduce the total work. In \eqref{star:face}, with $f=(i,j,k)$
and the face subscript on $h$ suppressed, take
\[
 \alpha=\tfrac{180}{\pi}(s_i,s_j,s_k),\qquad
 b=(h_{vi},h_{vj},h_{vk}),\qquad
 \ell=(h_{jk},h_{ik},h_{ij}).
\]
The reversal of the last three coefficients puts each opposite edge
in the slot of its spoke. We first exhibit a variation along which
all three angles have positive second derivatives.

Put
\[
 c_i=\frac{a_j+a_k-d_i}{2\sqrt{a_j a_k}},\qquad
 h_i=\frac{a_j+a_k}{2\sqrt{a_j a_k}},\qquad p_i=h_i-c_i .
\]
Multiplying the squares by $3/L$ puts the box in the interior of
$[2.99,4.01]^6$. By Lemmas~\ref{lem:enlarged} and~\ref{lem:wide}
the angles are smooth even near the boundary and
\[
 .33\le c_i\le .63,\qquad
 1\le h_i\le \tfrac12(\sqrt{U/L}+\sqrt{L/U})<1.011 .
\]

\begin{lemma}\label{rad:curve}
Keep the $a_i$ fixed and replace each $d_i$ by $d_i e^s$.
At $s=0$ all three angles have positive first and second derivatives.
\end{lemma}

\begin{proof}
Write $(x,y,z)=(c_1,c_2,c_3)$ and $(u,v,w)=(1-x,1-y,1-z)$.
The derivatives of $u,v,w$ are $p_1,p_2,p_3$, respectively.
For $\epsilon_i=h_i-1$ we have $p_1=u+\epsilon_1$ and similarly
for the others. The Gram determinant
$\Delta=1+2xyz-x^2-y^2-z^2$ satisfies
\[
 \Delta'=2\Delta-2uvw+2\sum_i\epsilon_i(c_i-c_jc_k)<2\Delta ,
\]
since $uvw\ge .37^3>3\cdot .011\cdot .63$.
By \eqref{arc:grad},
\[
 B:=\sqrt\Delta\,\theta'_1=p_1-p_2 R_2-p_3 R_3,\qquad
 R_2=\frac{z-xy}{1-y^2},\qquad R_3=\frac{y-xz}{1-z^2}.
\]
Separate $B=B_0+\epsilon_1-\epsilon_2R_2-\epsilon_3R_3$. Then
\[
 B_0=u-vR_2-wR_3=\frac{F}{(2-v)(2-w)},\qquad
 F=u(v+w-vw)-(v-w)^2 .
\]
Here $v+w-vw\ge .37+.37\cdot .33$, so
$F\ge .37(.37+.37\cdot .33)-.30^2>.09$. Thus
$B_0>.09/1.63^2$. Since $R_2,R_3\le .63/(1-.63^2)<1.05$,
we have $B>0$.

We next show that both $R_2$ and $R_3$ are decreasing at zero.
Differentiation gives
\begin{align*}
 (1-y^2)^2 R'_2={}&v^2(x+z-1-y)+\epsilon_1yv(1+y)\\
 &+\epsilon_2\bigl(xv^2+2y(x-z)\bigr)-\epsilon_3(1-y^2).
\end{align*}
After division by $v^2$ the right side is at most
\[
 -.07+.011\left(\frac{.63\cdot1.63}{.37}
       +.63+\frac{2\cdot .63\cdot .30}{.37^2}\right)<0.
\]
Interchanging $y$ and $z$ gives $R'_3<0$.
As $p_i'=p_i$, we obtain $B'-B=-p_2R'_2-p_3R'_3>0$.
Together with $\Delta'<2\Delta$ this gives $\theta_1''>0$.
The other two cases follow by permutation.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{rad:boundary}]
By changing the sign of $H$ it suffices to treat minima.
If either endpoint is absent, the ratio of the largest squared
length to the smallest is less than $U/L$. A common rescaling then
puts the minimizer in the interior, preserving $H$ by the balance
condition. Suppose we have such an interior minimum.

First move $A_i$ along its ray from $O$ by the factor $e^{t v_i}$
for arbitrary $v\in\mathbb R^3$. All three angles stay fixed, while
$d_i$ becomes
\[
 e^{t(v_j+v_k)}
 \left(a_j e^{t(v_j-v_k)}+a_k e^{t(v_k-v_j)}-(a_j+a_k-d_i)\right).
\]
Twice differentiating $H$ at zero gives the positive semidefinite form
\begin{equation}\label{rad:psd}
 \sum_i \ell_i K_i (v_j-v_k)^2\ge0,\qquad
 K_i=\frac{a_j+a_k}{d_i}-\frac{(a_j-a_k)^2}{d_i^2}
    =\frac{1-h_ic_i}{(h_i-c_i)^2}>0 .
\end{equation}

Next we vary the $d_i$ to isolate one angular coefficient at a
time. Write $(x,y,z)=(c_1,c_2,c_3)$. Define $P$ by $P_{ii}=1$
and $P_{ij}=c_k$ for $i\ne j$, and let $\Delta=\det P$. For each
$m=1,2,3$ keep the $a_i$ fixed and use the path
\[
 d_i(s)=d_i e^{sJ_{im}},\qquad
 J_{im}=\frac{1-c_i^2}{h_i-c_i}\,P_{im},
\]
where the numbers $J_{im}$ are evaluated at the initial point.
Then $c'_i(0)=-(1-c_i^2)P_{im}$. For $m=1$ the three values
of $-c'_i(0)$ are $1-x^2,(1-y^2)z,(1-z^2)y$.
Substitution in \eqref{arc:grad} gives
\[
 \sqrt\Delta\,\theta'_1(0)=1-x^2-z(z-xy)-y(y-xz)=\Delta,
 \qquad \theta'_2(0)=\theta'_3(0)=0 .
\]
Cycling the indices and using stationarity, we obtain
\begin{equation}\label{rad:stationary}
 \sqrt\Delta\,\alpha_m+\sum_i\ell_i J_{im}=0.
\end{equation}
The factors $K_i$ in the second variation \eqref{rad:psd} give
\[
 J_{im}=K_i G_iP_{im},\qquad
 G_i=(1-c_i^2)\frac{h_i-c_i}{1-h_ic_i}.
\]
In particular $.60<G_i<.95$ and $c_iG_i>.29$. For the lower bounds
use $G_i\ge1-c_i^2$ and concavity of $c-c^3$ on $[.33,.63]$.
For the upper bound use
\[
 G_i\le(1-.33^2)\left(1+
       \frac{.011\cdot1.63}{1-1.011\cdot .63}\right)<.95.
\]

For each column $m$ the three numbers $\sqrt{G_iP_{im}}$ are side
lengths of a nondegenerate plane triangle. Indeed the diagonal entry
is largest since $.95\cdot .63<.60$. For the two remaining indices
$j,k$ the sum of the corresponding lengths is at least
\[
  2(c_jG_jc_kG_k)^{1/4}>2\sqrt{.29}>\sqrt{.95}.
\]
Choose three points in the plane with these side lengths, numbering
the side opposite point $i$ by $i$. Apply \eqref{rad:psd} to their
two coordinate vectors and add. This gives
\[
 0\le \sum_i\ell_i K_i G_iP_{im}=\sum_i\ell_i J_{im}.
\]
Equality would put both coordinate vectors in the kernel of the
form. Together with the constant vector they span $\mathbb R^3$,
so the form would vanish and its mixed terms would give $\ell_i=0$
for every $i$.

If all $\ell_i$ vanish then by \eqref{rad:stationary} so
do all $\alpha_m$, and variation of the $a_i$ forces all $b_i=0$.
Otherwise \eqref{rad:stationary} makes every $\alpha_m$ negative. Along the variation in
Lemma~\ref{rad:curve} the logarithmic terms are affine in $s$, so
$H''=\sum_i\alpha_i\theta_i''<0$. This contradicts minimality.
\end{proof}

\section*{Acknowledgements}
The author used OpenAI Codex extensively to develop and review
mathematical arguments, write formal proofs and verification programs,
perform and check computations, and prepare the manuscript.
OpenAI's Astra model assisted with extensive mathematical review
and formal proof development and drafted most of the manuscript.
The author also used other AI models to help understand the
mathematical arguments.

\medskip
\noindent\textit{Licensing.}
\copyright\ 2027 Lan Light. The preprint, figures and non-code
supplements are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The Lean proofs and programs in Section~\ref{sec:verification}
are distributed under the MIT licence.

\clearpage
\bibliographystyle{amsplain}
\bibliography{references}
\end{document}